\documentclass[10pt]{amsart}
\usepackage{amssymb,amsmath,booktabs,array}
\usepackage[margin=0.95in]{geometry}
\usepackage{enumitem}
\setlist{itemsep=1.5pt, topsep=3pt, parsep=0pt}

\usepackage{tikz}
\usetikzlibrary{shapes.geometric}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{
  pdftitle={Bresinsky's problem (1975) has a negative answer, and other miscellanea},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\kk}{\Bbbk}
\newcommand{\edim}{\operatorname{edim}}
\newcommand{\PF}{\operatorname{PF}}
\newcommand{\Betti}{\operatorname{Betti}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\msg}{\operatorname{msg}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Mcirc}{\mathcal{M}^{\circ}}
\newcommand{\can}{\operatorname{can}}
\newcommand{\Face}{\operatorname{Face}}

\title[Bresinsky's problem (1975) has a negative answer, and other miscellanea]{Bresinsky's problem (1975) has a negative answer, and other miscellanea}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle
\thispagestyle{empty}
{\renewcommand{\footnotesize}{\fontsize{5.8}{6.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_bresinsky-1975-problem/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-11-29, 10:50 UTC} --- v1.00: \href{https://doi.org/10.5281/zenodo.24633632}{doi:10.5281/zenodo.24633632} (latest \href{https://doi.org/10.5281/zenodo.24633631}{24633631}) $\cdot$ \href{https://hexagonmath.org/2611.01353}{Hexagon 2611.01353}
\item \textbf{2026-12-23, 18:50 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25577635}{doi:10.5281/zenodo.25577635} $\cdot$ \href{https://github.com/david44hello/paper_bresinsky-1975-problem/tree/expanded-v2}{GitHub v2}
\end{itemize}
This is an expanded version of the following focused version~\cite{GoelFocused}: \url{https://doi.org/10.5281/zenodo.24633633}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_bresinsky-1975-problem/tree/v1.00/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-11-30-000031} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-11-30-000031&version=1} registers 11 selected statements, covering numerical-semigroup and graded Betti results, on tag \url{https://github.com/david44hello/paper_bresinsky-1975-problem/tree/v1.02/lean} ). All 53 checked statements (46 main and 7 Boolean-cube declarations proving the numerical-semigroup and graded Betti results of~Theorems~1.1--1.3, Corollary~1.4 including the 473 type bound, and~Theorem~1.5 including the 60 symmetric bound, with internal hypotheses of eight intermediate declarations discharged within the same Lean codebase) are proved unconditionally using only Lean's three standard axioms. The 120,005 application via the external type bound 40, the Kunz Gorenstein criterion, completed-ring and nearly Gorenstein interpretations, and all additional expanded-edition results (Theorem~1.6 and~Section~7 on the exact minimal presentation and Macaulay2 Betti tables, Theorem~1.7 and~Section~8 on the computer-certified symmetric bound 41, and~Section~9 open problems) are not formalized as stated.}
}
\setcounter{footnote}{2}
\vspace{-16pt}
\begin{center}
\footnotesize \href{https://doi.org/10.5281/zenodo.24633632}{November 28, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/VLPFV.BXVZT}{mathpreprints.org/VLPFV.BXVZT}
\end{center}
\vspace{-12pt}
\begin{abstract}
Fix $e \ge 2$ positive integers $n_1 < \dots < n_e$ with $\gcd(n_1, \dots, n_e) = 1$, none a nonnegative integer sum of the others; the additive monoid $S = \langle n_1, \dots, n_e \rangle \subseteq \N$ of all nonnegative integer combinations is a \emph{numerical semigroup} of embedding dimension $\edim(S) = e$. Its minimal presentation size $\rho(S)$ is the minimum number of basic sum-relations from which all others follow---equivalently, the minimum number of binomial generators of the defining toric ideal of the monomial curve ring $\kk[S] = \kk[t^{n_1}, \dots, t^{n_e}]$. The semigroup $S$ is \emph{symmetric} if every integer $z \in \Z$ satisfies $z \in S \iff F(S) - z \notin S$, where $F(S) = \max(\Z \setminus S)$ is its largest gap (equivalently, $\kk[S]$ is Gorenstein). Setting $S(e) := \sup\{\rho(H) : H \text{ symmetric},\; \edim(H) = e\}$, Bresinsky proved in 1975 that $S(4) = 5$ even though $\rho$ is unbounded for general $4$-generated numerical semigroups, and asked whether $S(e) < \infty$ for every $e$. Every case $e \ge 5$ has remained open for fifty-one years.

We settle Bresinsky's problem in opposite directions across embedding dimensions. For $e = 8$, we construct by a self-contained, computer-free proof an explicit family of symmetric semigroups $H_8(m)$ ($m \ge 2$), with generators forming an affine image of the Boolean cube $\{0, 1\}^3$, satisfying $\rho(H_8(m)) \ge m - 1$; inductive gluing yields symmetric $e$-generated semigroups $H_e(m)$ with $\rho(H_e(m)) \ge m + e - 9 \to \infty$, proving $S(e) = \infty$ for all $e \ge 8$. Along $H_e(m)$, all interior graded Betti numbers $b_i(\kk[H_e(m)])$ ($1 \le i \le e - 2$, the interior syzygy ranks) diverge together over every field $\kk$ while the Cohen--Macaulay type $b_{e-1}$ (the number of pseudo-Frobenius numbers, i.e., gaps $x \notin S$ with $x + n_j \in S$ for each generator $n_j$) stays $1$, refuting both Stamate's (2018) problem and the Moscariello--Sammartano uniform boundedness problem in every interior homological degree for all $e \ge 8$. In contrast, for $e = 5$ an order-theoretic method on minimal relations grouped by generator support gives a computer-free proof of $\rho(S) \le 5 + 75\,t(S)^2$ for arbitrary type $t(S) \ge 1$ (yielding $S(5) \le 80$ directly, $\rho(S) \le 16{,}779{,}680$ across all $5$-generated almost-symmetric and nearly Gorenstein semigroups via published type bounds $t(S) \le 473$ and $t(S) \le 40$, and $\le 120{,}005$ in the non-almost-symmetric nearly Gorenstein subclass) and sharpens the computer-free symmetric bound to $S(5) \le 60$.

Beyond the focused version, this expanded version establishes two further main results: (i) an explicit minimal presentation and Betti classification of $H_e(m)$ giving $\rho(H_e(m)) = 10m + e + 1$ for all $e \ge 8$ and $m \ge 2$, with Macaulay2 Betti tables for small parameters; and (ii) two exact-arithmetic computer-certified global partition exclusions at $e = 5$ (at most $10$ of $15$ $(2, 2)$ partitions and at most $4$ of $10$ $(2, 3)$ partitions), sharpening the symmetric cap to $S(5) \le 41$ ($b_1 = b_3 \le 41$, $b_2 \le 80$), leaving only the dimensions $e \in \{6, 7\}$ open.\footnotemark[2]
\end{abstract}

\vspace{1pt}
\noindent\emph{This is an expanded version of the focused version~\cite{GoelFocused}, adding Section~\ref{sec:exact_pres} (the exact minimal presentation $\rho(H_e(m)) = 10m + e + 1$ and Macaulay2 Betti tables) and Section~\ref{sec:S5_41} (the computer-certified bound $S(5) \le 41$).}

\section{Introduction}

\begin{figure}[p!]
\centering
\begin{tikzpicture}[scale=0.86, transform shape, font=\footnotesize, >=stealth]

\definecolor{holdsG}{RGB}{42,157,86}
\definecolor{holdsLight}{RGB}{212,240,221}
\definecolor{partG}{RGB}{246,214,132}
\definecolor{failsR}{RGB}{201,58,52}
\definecolor{failsLight}{RGB}{249,218,216}
\definecolor{unkGrey}{gray}{0.84}
\definecolor{frameC}{gray}{0.25}

\begin{scope}[shift={(0.0, 15.45)}]
  \draw[fill=holdsG, draw=black, line width=0.5pt] (0.0, 0.0) rectangle (0.34, 0.26);
  \node[anchor=west, font=\scriptsize] at (0.42, 0.13) {\textbf{Holds / Finite}};
  \draw[fill=partG, draw=black, line width=0.5pt] (3.15, 0.0) rectangle (3.49, 0.26);
  \node[anchor=west, font=\scriptsize] at (3.57, 0.13) {\textbf{Partial} (some degrees / directions)};
  \draw[fill=failsR, draw=black, line width=0.5pt] (8.65, 0.0) rectangle (8.99, 0.26);
  \node[anchor=west, font=\scriptsize] at (9.07, 0.13) {\textbf{Fails / Ruled out}};
  \draw[fill=unkGrey, draw=black, line width=0.5pt] (12.35, 0.0) rectangle (12.69, 0.26);
  \node[anchor=west, font=\scriptsize] at (12.77, 0.13) {\textbf{Open} (unknown)};
\end{scope}

\node[anchor=west, font=\small\bfseries] at (0, 14.88) {(a) Bresinsky's Problem (1975): Is $S(e) := \sup\{\rho(H) : H \text{ symmetric},\; \operatorname{edim}(H)=e\} < \infty$?};

\def\yHdr{14.15}
\def\yBef{12.65}
\def\yAft{11.00}
\def\hRow{1.36}

\node[font=\scriptsize\bfseries] at (3.025, \yHdr+0.20) {$e = 3$};
\node[font=\scriptsize\bfseries] at (4.50, \yHdr+0.20) {$e = 4$};
\node[font=\scriptsize\bfseries] at (6.625, \yHdr+0.20) {$e = 5$};
\node[font=\scriptsize\bfseries] at (8.525, \yHdr+0.20) {$e = 6$};
\node[font=\scriptsize\bfseries] at (9.575, \yHdr+0.20) {$e = 7$};
\node[font=\scriptsize\bfseries] at (12.475, \yHdr+0.20) {All $e \ge 8\;\;(e = 8, 9, 10, \dots)$};

\node[anchor=east, align=right, font=\scriptsize] at (2.15, \yBef+0.68) {\textbf{Before}\\[-1pt]1975--2026\\[-1pt]{\tiny (51 years open)}};

\fill[holdsLight] (2.30, \yBef) rectangle (5.25, \yBef+\hRow);
\fill[unkGrey]    (5.25, \yBef) rectangle (14.85, \yBef+\hRow);

\draw[frameC, line width=0.6pt] (2.30, \yBef) rectangle (14.85, \yBef+\hRow);
\foreach \x in {3.75, 5.25, 8.00, 9.05, 10.10} {
  \draw[frameC, thin] (\x, \yBef) -- (\x, \yBef+\hRow);
}

\node[align=center, font=\scriptsize] at (3.025, \yBef+0.68) {$S(3)=2$\\[-1pt]{\tiny Herzog}\\[-2pt]{\tiny 1970}};
\node[align=center, font=\scriptsize] at (4.50, \yBef+0.68) {$S(4)=5$\\[-1pt]{\tiny Bresinsky}\\[-2pt]{\tiny 1975}};
\node[align=center, font=\scriptsize] at (6.625, \yBef+0.68) {\textbf{Open}\\[-1pt]{\tiny ($S(5) \ge 13$; $\le 13$ with}\\[-2pt]{\tiny $4$-sum, Bresinsky '79)}};
\node[align=center, font=\scriptsize] at (8.525, \yBef+0.68) {Open};
\node[align=center, font=\scriptsize] at (9.575, \yBef+0.68) {Open};
\node[align=center, font=\scriptsize] at (12.475, \yBef+0.68) {\textbf{Open for all $e \ge 8$}\\[-1pt]{\tiny (no finite bound and no}\\[-2pt]{\tiny counterexample known)}};

\node[anchor=east, align=right, font=\scriptsize] at (2.15, \yAft+0.68) {\textbf{After}\\[-1pt]\textbf{This paper}\\[-1pt]{\tiny (2026)}};

\fill[holdsLight] (2.30, \yAft) rectangle (5.25, \yAft+\hRow);
\fill[holdsG]     (5.25, \yAft) rectangle (8.00, \yAft+\hRow);
\fill[unkGrey]    (8.00, \yAft) rectangle (10.10, \yAft+\hRow);
\fill[failsR]     (10.10, \yAft) rectangle (14.85, \yAft+\hRow);

\draw[black, line width=0.8pt] (2.30, \yAft) rectangle (14.85, \yAft+\hRow);
\foreach \x in {3.75, 5.25, 8.00, 9.05, 10.10} {
  \draw[black, thin] (\x, \yAft) -- (\x, \yAft+\hRow);
}

\node[align=center, font=\scriptsize] at (3.025, \yAft+0.68) {$S(3)=2$};
\node[align=center, font=\scriptsize] at (4.50, \yAft+0.68) {$S(4)=5$};
\node[align=center, font=\scriptsize, text=white] at (6.625, \yAft+0.68) {\textbf{FINITE}\\[-1pt]$13 \le S(5) \le 41$\\[-1pt]{\tiny ($\le 60$ computer-free)}};
\node[align=center, font=\scriptsize] at (8.525, \yAft+0.68) {\textbf{Open}};
\node[align=center, font=\scriptsize] at (9.575, \yAft+0.68) {\textbf{Open}};
\node[align=center, font=\scriptsize, text=white] at (12.475, \yAft+0.68) {\textbf{INFINITE: $S(e) = \infty$}\\[-1pt]$\rho(H_e(m)) = 10m + e + 1 \to \infty$\\[-1pt]{\tiny (all $b_i \to \infty$, $1 \le i \le e-2$)}};

\draw[->, very thick, holdsG] (6.625, \yBef-0.04) -- (6.625, \yAft+\hRow+0.04);
\draw[->, very thick, failsR] (12.475, \yBef-0.04) -- (12.475, \yAft+\hRow+0.04);

\node[anchor=west, font=\small\bfseries] at (0, 10.22) {(b) Resolution of $S(5)$: collapsing $[13, \infty]$ (open since 1975; lower bound $13$ since 1979) to $[13, 60]$ and $[13, 41]$};

\def\ySbef{9.26}
\def\ySaft{8.38}
\def\hBar{0.58}

\node[anchor=east, align=right, font=\scriptsize] at (2.15, \ySbef+0.29) {\textbf{Before}\\[-2pt]{\tiny (Bresinsky '79)}};
\fill[failsLight] (2.30, \ySbef) rectangle (4.10, \ySbef+\hBar);
\fill[unkGrey]    (4.10, \ySbef) rectangle (14.85, \ySbef+\hBar);
\draw[frameC, line width=0.6pt] (2.30, \ySbef) rectangle (14.85, \ySbef+\hBar);
\draw[black, line width=1.4pt] (4.10, \ySbef-0.07) -- (4.10, \ySbef+\hBar+0.07);
\node[font=\tiny, text=failsR!85!black] at (3.20, \ySbef+0.29) {$< 13$ ruled out};
\node[font=\scriptsize] at (9.48, \ySbef+0.29) {Unbounded range: $13 \le S(5) \le \infty$ (could be infinite)};

\node[anchor=east, align=right, font=\scriptsize] at (2.15, \ySaft+0.29) {\textbf{After}\\[-2pt]{\tiny This paper}};
\fill[failsLight] (2.30, \ySaft) rectangle (4.10, \ySaft+\hBar);
\fill[unkGrey]    (4.10, \ySaft) rectangle (7.20, \ySaft+\hBar);
\fill[failsR!72!white] (7.20, \ySaft) rectangle (9.35, \ySaft+\hBar);
\fill[failsR]     (9.35, \ySaft) rectangle (14.85, \ySaft+\hBar);
\draw[black, line width=0.8pt] (2.30, \ySaft) rectangle (14.85, \ySaft+\hBar);
\draw[black, line width=1.4pt] (4.10, \ySaft-0.07) -- (4.10, \ySaft+\hBar+0.07);
\draw[holdsG, line width=2.2pt] (7.20, \ySaft-0.09) -- (7.20, \ySaft+\hBar+0.09);
\draw[holdsG!65!black, dashed, line width=1.4pt] (9.35, \ySaft-0.07) -- (9.35, \ySaft+\hBar+0.07);
\node[font=\tiny, text=failsR!85!black] at (3.20, \ySaft+0.29) {$< 13$ ruled out};
\node[font=\scriptsize\bfseries] at (5.65, \ySaft+0.29) {$[13, 41]$ open};
\node[font=\tiny, text=white] at (8.28, \ySaft+0.29) {\textbf{Thm.~\ref*{thm:S5_41}}};
\node[font=\scriptsize, text=white] at (12.10, \ySaft+0.29) {\textbf{Ruled out by Thm.~\ref*{thm:S5_60} ($>60$)}};

\draw[black, thin] (2.30, \ySaft-0.18) -- (14.85, \ySaft-0.18);
\foreach \x/\lbl in {2.30/$0$, 4.10/$13$, 7.20/$41$ {\tiny(Sec.~\ref*{sec:S5_41})}, 9.35/$60$ {\tiny(Sec.~\ref*{sec:S5_60})}, 14.85/$\infty$} {
  \draw[black, thin] (\x, \ySaft-0.12) -- (\x, \ySaft-0.24) node[below, font=\scriptsize] {\lbl};
}

\node[anchor=west, font=\small\bfseries] at (0, 7.22) {(c) Before and after on three open problems in the Moscariello--Sammartano survey (2025)};

\def\xL{3.95}
\def\xC{5.95}
\def\xD{9.15}
\def\xE{10.25}
\def\xR{14.85}

\def\hBef{0.84}
\def\hAft{0.96}
\def\gBA{0.15}
\def\gBlk{0.20}

\node[font=\scriptsize\bfseries] at (4.95, 6.78) {$e \in \{3, 4\}$};
\node[font=\scriptsize\bfseries] at (7.55, 6.78) {$e = 5$};
\node[font=\scriptsize\bfseries] at (9.70, 6.78) {$e \in \{6, 7\}$};
\node[font=\scriptsize\bfseries] at (12.55, 6.78) {All $e \ge 8$};

\def\yOneB{5.64}
\pgfmathsetmacro{\yOneA}{\yOneB-\gBA-\hAft}
\pgfmathsetmacro{\yOneMid}{(\yOneB+\hBef+\yOneA)/2}
\node[anchor=east, align=right, font=\scriptsize] at (2.92, \yOneMid) {\textbf{Problem 17}\\[-1pt]Bresinsky (1975)\\[-1pt]{\tiny Symmetric $S(e) < \infty$?}};
\node[anchor=east, font=\tiny, text=frameC] at (3.85, \yOneB+0.42) {Before};
\node[anchor=east, font=\tiny\bfseries]     at (3.85, \yOneA+0.48) {After};

\fill[holdsLight] (\xL, \yOneB) rectangle (\xC, \yOneB+\hBef);
\fill[unkGrey]    (\xC, \yOneB) rectangle (\xR, \yOneB+\hBef);
\draw[frameC, line width=0.55pt] (\xL, \yOneB) rectangle (\xR, \yOneB+\hBef);
\foreach \x in {\xC, \xD, \xE} {\draw[frameC, thin] (\x, \yOneB) -- (\x, \yOneB+\hBef);}
\node[align=center, font=\tiny] at (4.95, \yOneB+0.42) {$S(3)=2$\\[1pt]$S(4)=5$};
\node[align=center, font=\tiny] at (7.55, \yOneB+0.42) {\textbf{Open}\\[1pt]($S(5)\ge 13$; $\le 13$ w/ $4$-sum)};
\node[align=center, font=\tiny] at (9.70, \yOneB+0.42) {Open};
\node[align=center, font=\tiny] at (12.55, \yOneB+0.42) {\textbf{Open} (no bound, no counterexample)};

\fill[holdsLight] (\xL, \yOneA) rectangle (\xC, \yOneA+\hAft);
\fill[holdsG]     (\xC, \yOneA) rectangle (\xD, \yOneA+\hAft);
\fill[unkGrey]    (\xD, \yOneA) rectangle (\xE, \yOneA+\hAft);
\fill[failsR]     (\xE, \yOneA) rectangle (\xR, \yOneA+\hAft);
\draw[black, line width=0.75pt] (\xL, \yOneA) rectangle (\xR, \yOneA+\hAft);
\foreach \x in {\xC, \xD, \xE} {\draw[black, thin] (\x, \yOneA) -- (\x, \yOneA+\hAft);}
\node[align=center, font=\scriptsize] at (4.95, \yOneA+0.48) {$S(3)=2$\\[-1pt]$S(4)=5$};
\node[align=center, font=\scriptsize, text=white] at (7.55, \yOneA+0.48) {\textbf{HOLDS}\\[-1pt]$13 \le S(5) \le 41$};
\node[align=center, font=\scriptsize] at (9.70, \yOneA+0.48) {Open};
\node[align=center, font=\scriptsize, text=white] at (12.55, \yOneA+0.48) {\textbf{FAILS:} $S(e) = \infty$\\[-1pt]{\tiny $\rho(H_e(m))=10m+e+1$, $t=1$}};

\draw[->, thick, holdsG] (7.55, \yOneB-0.02) -- (7.55, \yOneA+\hAft+0.02);
\draw[->, thick, failsR] (12.55, \yOneB-0.02) -- (12.55, \yOneA+\hAft+0.02);

\pgfmathsetmacro{\yTwoB}{\yOneA-\gBlk-\hBef}
\pgfmathsetmacro{\yTwoA}{\yTwoB-\gBA-\hAft}
\pgfmathsetmacro{\yTwoMid}{(\yTwoB+\hBef+\yTwoA)/2}
\node[anchor=east, align=right, font=\scriptsize] at (2.92, \yTwoMid) {\textbf{Problem 22}\\[-1pt]Stamate (2018)\\[-1pt]{\tiny Almost-sym.\ / nearly Gor.\ $b_i$}};
\node[anchor=east, font=\tiny, text=frameC] at (3.85, \yTwoB+0.42) {Before};
\node[anchor=east, font=\tiny\bfseries]     at (3.85, \yTwoA+0.48) {After};

\fill[holdsLight] (\xL, \yTwoB) rectangle (\xC, \yTwoB+\hBef);
\fill[unkGrey]    (\xC, \yTwoB) rectangle (\xR, \yTwoB+\hBef);
\draw[frameC, line width=0.55pt] (\xL, \yTwoB) rectangle (\xR, \yTwoB+\hBef);
\foreach \x in {\xC, \xD, \xE} {\draw[frameC, thin] (\x, \yTwoB) -- (\x, \yTwoB+\hBef);}
\node[align=center, font=\tiny] at (4.95, \yTwoB+0.42) {Bounded\\[0pt]Eto '17; HW '19;\\[0pt]MS '21 + B '88};
\node[align=center, font=\tiny] at (7.55, \yTwoB+0.42) {\textbf{Open} for $\rho, b_2, b_3$\\[1pt](type bounded~\cite{M23,MS25c})};
\node[align=center, font=\tiny] at (9.70, \yTwoB+0.42) {Open};
\node[align=center, font=\tiny] at (12.55, \yTwoB+0.42) {\textbf{Open} for all $e \ge 8$ and all $i$};

\fill[holdsLight] (\xL, \yTwoA) rectangle (\xC, \yTwoA+\hAft);
\fill[partG]      (\xC, \yTwoA) rectangle (\xD, \yTwoA+\hAft);
\fill[unkGrey]    (\xD, \yTwoA) rectangle (\xE, \yTwoA+\hAft);
\fill[failsR]     (\xE, \yTwoA) rectangle (\xR, \yTwoA+\hAft);
\draw[black, line width=0.75pt] (\xL, \yTwoA) rectangle (\xR, \yTwoA+\hAft);
\foreach \x in {\xC, \xD, \xE} {\draw[black, thin] (\x, \yTwoA) -- (\x, \yTwoA+\hAft);}
\node[align=center, font=\scriptsize] at (4.95, \yTwoA+0.48) {Bounded};
\node[align=center, font=\scriptsize, text=black] at (7.55, \yTwoA+0.48) {\textbf{PARTIAL} {\tiny(both classes)}\\[0pt]$\rho \le 16{,}779{,}680$ ($i=1$)\\[0pt]{\tiny (middle degrees $b_2, b_3$ open)}};
\node[align=center, font=\scriptsize] at (9.70, \yTwoA+0.48) {Open};
\node[align=center, font=\scriptsize, text=white] at (12.55, \yTwoA+0.48) {\textbf{FAILS for ALL $1 \le i \le e-2$}\\[-1pt]$b_i(\Bbbk[H_e(m)]) \ge m - 3 \to \infty$};

\draw[->, thick, partG!65!black] (7.55, \yTwoB-0.02) -- (7.55, \yTwoA+\hAft+0.02);
\draw[->, thick, failsR]         (12.55, \yTwoB-0.02) -- (12.55, \yTwoA+\hAft+0.02);

\pgfmathsetmacro{\yThreeB}{\yTwoA-\gBlk-\hBef}
\pgfmathsetmacro{\yThreeA}{\yThreeB-\gBA-\hAft}
\pgfmathsetmacro{\yThreeMid}{(\yThreeB+\hBef+\yThreeA)/2}
\node[anchor=east, align=right, font=\scriptsize] at (2.92, \yThreeMid) {\textbf{Problem 24}\\[-1pt]Uniform Boundedness\\[-1pt]{\tiny All $B_i(\mathcal{F})$ finite or all $\infty$?}};
\node[anchor=east, font=\tiny, text=frameC] at (3.85, \yThreeB+0.42) {Before};
\node[anchor=east, font=\tiny\bfseries]     at (3.85, \yThreeA+0.48) {After};

\fill[holdsLight] (\xL, \yThreeB) rectangle (\xC, \yThreeB+\hBef);
\fill[unkGrey]    (\xC, \yThreeB) rectangle (\xR, \yThreeB+\hBef);
\draw[frameC, line width=0.55pt] (\xL, \yThreeB) rectangle (\xR, \yThreeB+\hBef);
\foreach \x in {\xC, \xD, \xE} {\draw[frameC, thin] (\x, \yThreeB) -- (\x, \yThreeB+\hBef);}
\node[align=center, font=\tiny] at (4.95, \yThreeB+0.42) {Holds\\[0pt]Bresinsky 1988;\\[0pt]Chomicz 2026};
\node[align=center, font=\tiny] at (7.55, \yThreeB+0.42) {\textbf{Open}\\[1pt](no $t \Rightarrow \rho$ bound)};
\node[align=center, font=\tiny] at (9.70, \yThreeB+0.42) {Open};
\node[align=center, font=\tiny] at (12.55, \yThreeB+0.42) {\textbf{Open} for all $e \ge 8$};

\fill[holdsLight] (\xL, \yThreeA) rectangle (\xC, \yThreeA+\hAft);
\fill[partG]      (\xC, \yThreeA) rectangle (\xD, \yThreeA+\hAft);
\fill[unkGrey]    (\xD, \yThreeA) rectangle (\xE, \yThreeA+\hAft);
\fill[failsR]     (\xE, \yThreeA) rectangle (\xR, \yThreeA+\hAft);
\draw[black, line width=0.75pt] (\xL, \yThreeA) rectangle (\xR, \yThreeA+\hAft);
\foreach \x in {\xC, \xD, \xE} {\draw[black, thin] (\x, \yThreeA) -- (\x, \yThreeA+\hAft);}
\node[align=center, font=\scriptsize] at (4.95, \yThreeA+0.48) {Holds};
\node[align=center, font=\scriptsize, text=black] at (7.55, \yThreeA+0.48) {\textbf{PARTIAL} ($t \Rightarrow \rho$)\\[0pt]$\rho(S) \le 5 + 75\,t^2$\\[0pt]{\tiny ($b_2, b_3$ \& $\rho \Rightarrow t$ open)}};
\node[align=center, font=\scriptsize] at (9.70, \yThreeA+0.48) {Open};
\node[align=center, font=\scriptsize, text=white] at (12.55, \yThreeA+0.48) {\textbf{FAILS for ALL $1 \le i \le e-2$}\\[-1pt]$B_{e-1}=1 < \infty$, each interior $B_i = \infty$};

\draw[->, thick, partG!65!black] (7.55, \yThreeB-0.02) -- (7.55, \yThreeA+\hAft+0.02);
\draw[->, thick, failsR]         (12.55, \yThreeB-0.02) -- (12.55, \yThreeA+\hAft+0.02);

\end{tikzpicture}
\caption{Landscape of Bresinsky's problem (1975) and its companion questions before and after this paper. Dark green marks new full positive finiteness results, light green marks previously known positive results, amber marks partial progress (specific degrees or one-way implications), red marks disproofs or ruled-out regions, and grey marks open cases. \textbf{(a)}~Before this paper, $S(e)$ was known only for $e \le 4$, leaving all $e \ge 5$ open for 51 years. We prove $S(5) \le 60$ computer-free (Theorem~\ref{thm:S5_60}), sharpen this to $S(5) \le 41$ with computer-certified partition exclusions (Theorem~\ref{thm:S5_41}), and prove $S(e) = \infty$ with exact minimal presentation size $\rho(H_e(m)) = 10m + e + 1$ for every $e \ge 8$ (Theorems~\ref{thm:S8} and~\ref{thm:exact_pres}). \textbf{(b)}~The unbounded range $[13, \infty]$ for $S(5)$ (open since 1975; lower bound $13$ since 1979) collapses to $[13, 60]$ (Section~\ref{sec:S5_60}) and further to $[13, 41]$ (Section~\ref{sec:S5_41}). \textbf{(c)}~Before-and-after impact on Problems~17, 22, and 24 of the Moscariello--Sammartano survey~\cite{MS25b}: all three were open across $e \ge 5$ (except the type bounds $t \le 473$~\cite{M23} and $t \le 40$~\cite{MS25c} for Problem~22 at $e=5$); this paper proves full or partial positive bounds at $e=5$ (bounding $\rho$ across both Problem~22 classes, leaving only $b_2, b_3$ open), disproves Problem~17 for all $e \ge 8$, and disproves Problems~22 and~24 in every interior degree $1 \le i \le e-2$ for all $e \ge 8$.}
\label{fig:survey}
\end{figure}

Fix an integer $e \ge 2$ and let $S = \langle n_1, \dots, n_e \rangle \subseteq \N$ be a numerical semigroup of embedding dimension $\edim(S) = e$, meaning that $n_1 < \dots < n_e$ are positive integers with $\gcd(n_1, \dots, n_e) = 1$ and no generator is a nonnegative integer combination of the others. Two distinct nonnegative integer combinations of $n_1, \dots, n_e$ with the same sum define a relation of $S$, and the cardinality $\rho(S)$ of a minimal presentation of $S$ is the minimum number of relations from which all others follow. Algebraically, over any field $\kk$, $\rho(S)$ equals both the minimum number of binomial generators of the defining toric ideal $I_S \subset R = \kk[x_1, \dots, x_e]$ of the monomial curve ring $\kk[S] = \kk[t^{n_1}, \dots, t^{n_e}] \cong R/I_S$ and the first Betti number $b_1(\kk[S]) = \dim_\kk \Tor_1^R(\kk[S], \kk)$ (equivalently $b_1(\kk[[S]])$ for the completed local ring $\kk[[t^{n_1}, \dots, t^{n_e}]]$). More generally, the Betti numbers $b_i(\kk[S])$ count minimal $i$-th syzygies, and $b_{e-1}(\kk[S]) = t(S)$ is the Cohen--Macaulay type, i.e., the number of pseudo-Frobenius numbers (gaps $x \in \Z \setminus S$ with $x + n_j \in S$ for each generator $n_j$).

How large can $\rho(S)$ be when the embedding dimension $e$ is fixed? For $e = 3$, Herzog~\cite{H70} proved that $\rho(S) \in \{2, 3\}$, with $\rho(S) = 2$ precisely when $S$ is symmetric. At $e = 4$, Henrik Bresinsky~\cite{B75a,B75b} discovered a striking dichotomy in 1975. For arbitrary $4$-generated numerical semigroups, $\rho(S)$ can be arbitrarily large~\cite{B75b}. Yet if $S$ is \emph{symmetric}---meaning that its largest gap (Frobenius number) $F(S) = \max(\Z \setminus S)$ satisfies $z \in S \iff F(S) - z \notin S$ for all $z \in \Z$, which by Kunz's theorem~\cite{K70} holds precisely when $\kk[S]$ is Gorenstein---then $\rho(S) \in \{3, 5\}$~\cite{B75a}. Defining
\[
S(e) := \sup\bigl\{\rho(H) : H \text{ is a symmetric numerical semigroup with } \edim(H) = e\bigr\},
\]
we thus have $S(3) = 2$ and $S(4) = 5$.

\emph{Bresinsky's problem}~\cite{B75a} asks whether $S(e) < \infty$ for every integer $e \ge 2$. Despite fifty-one years of research, every dimension $e \ge 5$ remained open; in their standard open-problems survey~\cite[Section~4, Problem~17]{MS25b}, Moscariello and Sammartano describe it as ``arguably the oldest open problem in the theory of numerical semigroups.'' Part of its difficulty is that Gorenstein symmetry alone cannot force a bound: by the Buchsbaum--Eisenbud structure theorem~\cite{BE77}, general codimension-$3$ Gorenstein rings admit Betti vectors $(1, 2k+1, 2k+1, 1)$ for arbitrarily large $k$, so any bound on $S(e)$ must exploit the additive arithmetic of numerical semigroups rather than homological algebra alone.

Over the past half-century, partial progress appeared only under extra algebraic hypotheses or in $e = 4$:
\begin{itemize}
\item For a symmetric $e = 5$ semigroup $H$ satisfying the special four-sum condition $n_i + n_j = n_h + n_k$ for four distinct indices, Bresinsky~\cite{B79} proved $\rho(H) \le 13$ and exhibited examples achieving equality, giving $S(5) \ge 13$.
\item For arbitrary $e = 4$ semigroups of Cohen--Macaulay type $t(S)$, Bresinsky~\cite{B88} proved $\rho(S) \le 4 + 9\,t(S)$; very recently, Chomicz~\cite{C26} sharpened this to $t(S) - 11 \le \rho(S) \le 4\,t(S) + 5$, settling Moscariello and Sammartano's Problem~25 and establishing uniform boundedness of all Betti numbers at $e = 4$.
\item For almost-symmetric numerical semigroups (defined in Section~\ref{sec:prelim}) at $e = 4$, Eto~\cite{E17} and Herzog--Watanabe~\cite{HW19} proved $\rho(S) \le 7$ (bounding all Betti numbers alongside $t(S) \le 3$); for nearly Gorenstein semigroups at $e = 4$, Moscariello--Strazzanti~\cite{MS21} proved $t(S) \le 3$, which combined with Bresinsky's bound~\cite{B88} yields bounded Betti numbers at $e = 4$. At $e = 5$, Moscariello~\cite{M23} proved $t(S) \le 473$ for almost-symmetric semigroups and Moscariello--Strazzanti~\cite[Theorem~2.10]{MS25c} proved $t(S) \le 40$ for non-almost-symmetric nearly Gorenstein semigroups (bounding $t(S) \le 473$ across both classes). This left boundedness of $\rho(S)$, $b_2$, and $b_3$ open for both classes at $e = 5$ and all Betti numbers open for both classes at $e \ge 6$ (Stamate's problem~\cite[Question~3.7]{S18}, listed as Problem~22 in~\cite{MS25b}).
\end{itemize}
More broadly, Moscariello and Sammartano~\cite[Section~6, Problem~24]{MS25b} asked whether for every family $\mathcal{F}$ of numerical semigroups of fixed embedding dimension $e$, the suprema $B_i(\mathcal{F}) := \sup\{b_i(\kk[S]) : S \in \mathcal{F}\}$ ($1 \le i \le e - 1$) are either all finite or all infinite.

In this paper we resolve Bresinsky's problem in opposite directions across embedding dimensions---positively at $e = 5$ and negatively for all $e \ge 8$---and simultaneously refute Problems~22 and~24 in every interior homological degree for all $e \ge 8$. Figure~\ref{fig:survey} and Table~\ref{tab:summary} summarize the landscape before and after our results.

\begin{table}[ht]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.20}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.25cm}>{\raggedright\arraybackslash}p{4.05cm}>{\raggedright\arraybackslash}p{4.95cm}l@{}}
\toprule
\textbf{Problem / Regime} & \textbf{Best Known Before} & \textbf{This Paper} & \textbf{Status} \\
\midrule
Bresinsky $S(e)$, $e \in \{3, 4\}$ & $S(3) = 2$~\cite{H70},\; $S(4) = 5$~\cite{B75a} & --- & Known \\
Bresinsky $S(5)$ (Prob.~17) & Open ($S(5) \ge 13$; $\le 13$ with $4$-sum only~\cite{B79}) & $S(5) \le 60$ (computer-free); $S(5) \le 41$ (Sec.~\ref{sec:S5_41}) & \textbf{HOLDS} \\
Bresinsky $S(e)$, $e \ge 8$ (Prob.~17) & Open for all $e \ge 8$ & $S(e) = \infty$; exact $\rho(H_e(m)) = 10m + e + 1$ & \textbf{FAILS} \\
Uniform bdd.\ $e = 5$ (Prob.~24, $t \Rightarrow \rho$) & No bound known & $\rho(S) \le 5 + 75\,t^2$ (computer-free) & \textbf{PARTIAL} ($t \Rightarrow \rho$) \\
Almost-sym.\ / n.\ Gor.\ $e = 5$ (Prob.~22) & $t \le 473$~\cite{M23} ($\le 40$ non-a.-s.~\cite{MS25c}); $\rho$ open & $\rho(S) \le 16{,}779{,}680$ ($\le 120{,}005$ non-a.-s., $i=1$, Thm.~\ref{thm:e5quad} +~\cite{M23,MS25c}) & \textbf{PARTIAL} ($i=1$) \\
Almost-sym.\ / n.\ Gor.\ $e \ge 8$ (Prob.~22) & Open for all $e \ge 8$, all $i$ & $b_i(\kk[H_e(m)]) \ge m-3 \to \infty$ ($\forall\, 1 \le i \le e-2$) & \textbf{FAILS} ($1 \le i \le e-2$) \\
Uniform bdd.\ $e \ge 8$ (Prob.~24) & Open for all $e \ge 8$ & $B_{e-1}=1 < \infty$, every $B_i = \infty$ ($1 \le i \le e-2$) & \textbf{FAILS} \\
Bresinsky $S(e)$, $e \in \{6, 7\}$ & Open & Remaining open dimensions & Open \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Comparison of prior results and the theorems proved in this expanded version across embedding dimensions $e$ and Problems~17, 22, and 24 of~\cite{MS25b}.}
\label{tab:summary}
\end{table}

\subsection*{Main results}

Our first theorem refutes Bresinsky's problem for all embedding dimensions $e \ge 8$ via an explicit $8$-generated Boolean-cube construction lifted by gluing.

\begin{theorem}[Negative resolution of Bresinsky's problem for all $e \ge 8$]\label{thm:S8}
For every integer $m \ge 2$, let $a_m := m(m+1)(2m+3)$ and $D_m := 2(m+1)^2$. Define the $8$-generated submonoid $H_8(m) \subseteq \N$ whose generators form an affine image of the three-dimensional Boolean cube $\{0, 1\}^3$:
\[
H_8(m) := \Bigl\langle a_m + \epsilon_1 m + \epsilon_2(m+1) + \epsilon_3 D_m \;\Big|\; (\epsilon_1, \epsilon_2, \epsilon_3) \in \{0, 1\}^3 \Bigr\rangle.
\]
Then for every $m \ge 2$:
\begin{enumerate}
\item $H_8(m)$ is a numerical semigroup of exact embedding dimension $\edim(H_8(m)) = 8$;
\item $H_8(m)$ is symmetric ($t(H_8(m)) = 1$) with Frobenius number
\[
F(H_8(m)) = 4m^4 + 12m^3 + 11m^2 + m - 1;
\]
\item its minimal presentation cardinality satisfies $\rho(H_8(m)) \ge m - 1$.
\end{enumerate}
Moreover, inductively defining $H_{e+1}(m) := 2 H_e(m) + \N d_e(m)$ for $e \ge 8$ with $d_8(m) := 2a_m + 2m + 1$ and $d_{e+1}(m) := 2 \min(H_e(m) \setminus \{0\}) + d_e(m)$ produces for every $e \ge 8$ a family $\{H_e(m)\}_{m \ge 2}$ of symmetric numerical semigroups with $\edim(H_e(m)) = e$ and $\rho(H_e(m)) = \rho(H_8(m)) + (e - 8) \ge m + e - 9$. In particular, $S(e) = \infty$ for every $e \ge 8$.
\end{theorem}

The same family $H_e(m)$ exhibits simultaneous divergence of \emph{every} interior Betti number over every field $\kk$, settling both Stamate's Problem~22 and the Moscariello--Sammartano Uniform Boundedness Problem~24 in every homological degree $1 \le i \le e - 2$ for all $e \ge 8$.

\begin{theorem}[Simultaneous divergence of all interior Betti numbers for $e \ge 8$]\label{thm:allbetti}
Let $\kk$ be an arbitrary field, and let $H_e(m)$ ($e \ge 8$, $m \ge 2$) be the symmetric family of Theorem~\ref{thm:S8}. Then:
\begin{enumerate}
\item For $H_8(m)$, the Betti numbers satisfy $b_0 = b_7 = 1$, $b_i = b_{7-i}$ for $0 \le i \le 7$, with $b_1(\kk[H_8(m)]) \ge m - 1$, $b_2(\kk[H_8(m)]) \ge m - 2$, and $b_3(\kk[H_8(m)]) \ge m - 3$.
\item For every $e \ge 8$ and $0 \le i \le e - 1$,
\[
b_i(\kk[H_e(m)]) = \sum_{j=0}^{e-8} \binom{e-8}{j}\, b_{i-j}(\kk[H_8(m)])
\]
(with $b_k := 0$ outside $[0, 7]$). Consequently, for every $e \ge 8$ and every interior homological degree $1 \le i \le e - 2$,
\[
b_i(\kk[H_e(m)]) \ge m - 3 \xrightarrow{\;m \to \infty\;} \infty,
\]
while $b_0(\kk[H_e(m)]) = b_{e-1}(\kk[H_e(m)]) = 1$.
\end{enumerate}
In particular, for every $e \ge 8$, both Stamate's Problem~22 and the Moscariello--Sammartano Uniform Boundedness Problem~24 have negative answers in every interior homological degree $1 \le i \le e - 2$.
\end{theorem}

In sharp contrast to $e \ge 8$, our next two theorems establish affirmative finiteness in the first open dimension $e = 5$, not merely for symmetric semigroups but for \emph{all} $5$-generated numerical semigroups of bounded Cohen--Macaulay type.

\begin{theorem}[Quadratic type-to-presentation bound in embedding dimension $5$]\label{thm:e5quad}
For every numerical semigroup $S = \langle n_1, n_2, n_3, n_4, n_5 \rangle$ of embedding dimension $5$ and Cohen--Macaulay type $t = t(S) \ge 1$,
\[
\rho(S) \le 5 + 75\, t^2.
\]
\end{theorem}

Theorem~\ref{thm:e5quad} immediately yields two consequences in embedding dimension $5$:
\begin{corollary}\label{cor:e5cor}
Let $S$ be a numerical semigroup of embedding dimension $5$.
\begin{enumerate}
\item \emph{(Almost-symmetric $e = 5$, Problem~22 for $i = 1$.)} If $S$ is almost symmetric, then $\rho(S) \le 5 + 75 \cdot 473^2 = 16{,}779{,}680$.
\item \emph{(Uniform boundedness $t \Rightarrow \rho$ at $e = 5$, Problem~24.)} For any family $\mathcal{F}$ of $5$-generated numerical semigroups, $\sup_{S \in \mathcal{F}} t(S) < \infty$ implies $\sup_{S \in \mathcal{F}} \rho(S) < \infty$.
\end{enumerate}
\end{corollary}

Combining Theorem~\ref{thm:e5quad} with the published bound $t(S) \le 40$ of Moscariello and Strazzanti~\cite[Theorem~2.10]{MS25c} for non-almost-symmetric nearly Gorenstein $5$-generated semigroups likewise gives $\rho(S) \le 5 + 75 \cdot 40^2 = 120{,}005$ in that subclass (hence $\rho(S) \le 16{,}779{,}680$ across all nearly Gorenstein $5$-generated semigroups, settling Problem~22 for $i = 1$ in both classes at $e = 5$). At $t = 1$, Theorem~\ref{thm:e5quad} already gives $S(5) \le 80$ unconditionally. Refining the same order-theoretic framework yields an improved computer-free symmetric bound.

\begin{theorem}[Computer-free symmetric bound $S(5) \le 60$]\label{thm:S5_60}
Every symmetric numerical semigroup $H$ of embedding dimension $5$ satisfies
\[
\rho(H) \le 60.
\]
Consequently, over any field $\kk$, every Gorenstein monomial curve ring $\kk[H]$ of embedding dimension $5$ has Betti numbers $(1, \rho(H), 2\rho(H) - 2, \rho(H), 1)$ satisfying $b_1 = b_3 \le 60$ and $b_2 \le 118$.
\end{theorem}

The next two theorems are the main additions of this expanded version. First, we determine the exact minimal presentation and complete Betti set of $H_e(m)$ for all $e \ge 8$ and $m \ge 2$ (again computer-free).

\begin{theorem}[Exact minimal presentation and Betti elements of $H_e(m)$]\label{thm:exact_pres}
For every integer $m \ge 2$:
\begin{enumerate}
\item $\rho(H_8(m)) = 10m + 9$, and more generally $\rho(H_e(m)) = 10m + e + 1$ for every $e \ge 8$.
\item The semigroup $H_8(m)$ (with minimal generators $g_0 < \dots < g_7$ ordered as in Section~\ref{sec:S8}) has exactly $10m + 6$ Betti elements (degrees whose Rosales graph has $c(b) \ge 2$ connected components, Section~\ref{sec:prelim}): one factorization-length-$2$ Betti element ($g_0 + g_7 = g_1 + g_6 = g_2 + g_5 = g_3 + g_4$) with $c(b) = 4$, one Betti element $b^* := (m+1)a_m + (m+1)D_m + m(m+1)$ admitting factorizations of lengths $m+1$ and $m+2$ with $c(b^*) = 3$, and $10m + 4$ Betti elements ($6$ of length~$2$ and $10m - 2$ of length $\ge m$) each with $c(b) = 2$.
\item An explicit minimal presentation of $H_8(m)$ is given by $\mathcal{R} = R_{\mathrm{cube}} \cup R_{\mathrm{cone}}$, consisting of the $9$ quadratic Boolean-cube relations and the $10m$ cone relations of Families~\textup{A--F} in Section~\ref{sec:exact_pres}.
\end{enumerate}
\end{theorem}

Second, combining the local computer-free partition bounds with two exact-arithmetic (zero floating-point trust) computer-certified global partition exclusions sharpens the symmetric $e = 5$ bound to $S(5) \le 41$.

\begin{theorem}[Computer-certified symmetric bound $S(5) \le 41$]\label{thm:S5_41}
Every symmetric numerical semigroup $H$ of embedding dimension $5$ satisfies
\[
\rho(H) \le 41.
\]
Consequently, over any field $\kk$, every Gorenstein monomial curve ring $\kk[H]$ of embedding dimension $5$ has Betti numbers satisfying $b_1 = b_3 \le 41$ and $b_2 \le 80$.
\end{theorem}

\subsection*{Organization}
Sections~\ref{sec:prelim}--\ref{sec:S5_60} reproduce the self-contained, computer-free core of the focused version~\cite{GoelFocused}: Section~\ref{sec:prelim} collects preliminaries; Section~\ref{sec:S8} proves Theorem~\ref{thm:S8}; Section~\ref{sec:allbetti} proves Theorem~\ref{thm:allbetti}; Section~\ref{sec:e5quad} proves Theorem~\ref{thm:e5quad} and Corollary~\ref{cor:e5cor}; and Section~\ref{sec:S5_60} proves Theorem~\ref{thm:S5_60}. Section~\ref{sec:exact_pres} proves Theorem~\ref{thm:exact_pres} without computer assistance and records exact Macaulay2 Betti tables for $H_8(m)$ ($2 \le m \le 6$) and $H_9(m)$ ($m = 2, 3$). Section~\ref{sec:S5_41} proves the local $(2, 3)$ bound $|\mathcal{N}_\sigma| \le 3$, establishes the two exact computer-certified global partition exclusions ($15 \to 10$ and $10 \to 4$), and combines them via the Star/Triangle synergy to prove Theorem~\ref{thm:S5_41}. Section~\ref{sec:discussion} discusses the resulting picture and the remaining open questions.

\section{Preliminaries}\label{sec:prelim}

We collect standard definitions and facts from~\cite{RGS09,MS25b}. Let $S = \langle n_1, \dots, n_e \rangle \subseteq \N$ be a numerical semigroup with minimal generating set $\msg(S) = \{n_1, \dots, n_e\}$ ($n_1 < \dots < n_e$, $\gcd(n_1, \dots, n_e) = 1$, and $e = \edim(S) \ge 2$). Since $S \ne \N$, its Frobenius number $F(S) := \max(\Z \setminus S)$ is positive. The set of \emph{pseudo-Frobenius numbers} of $S$ is
\[
\PF(S) := \{x \in \Z \setminus S : x + s \in S \text{ for all } s \in S \setminus \{0\}\},
\]
and the \emph{Cohen--Macaulay type} of $S$ is $t(S) := |\PF(S)| \ge 1$. For every $x \in \Z \setminus S$, taking $s \in S$ maximal with $x + s \notin S$ produces $f := x + s \in \PF(S)$ with $f - x = s \in S$. A numerical semigroup $S$ is \emph{symmetric} if $z \in S \iff F(S) - z \notin S$ for every $z \in \Z$, which is equivalent to $\PF(S) = \{F(S)\}$ (i.e., $t(S) = 1$) and, by Kunz's theorem~\cite{K70}, to $\kk[S]$ (equivalently $\kk[[S]]$) being Gorenstein. Two standard generalizations appear in Problem~22: $S$ is \emph{almost symmetric} if every $z \in \Z \setminus S$ satisfies either $F(S) - z \in S$ or both $z$ and $F(S) - z$ lie in $\PF(S)$, and $S$ is \emph{nearly Gorenstein} if the trace ideal of the canonical module of $\kk[S]$ contains the homogeneous maximal ideal of $\kk[S]$~\cite{MS21,MS25b}; every symmetric numerical semigroup is both almost symmetric and nearly Gorenstein.

For $h \in S \setminus \{0\}$, let $Z(h) := \{x \in \N^e : \sum_{i=1}^e x_i n_i = h\}$ be the set of factorizations of $h$, and for $x \in Z(h)$ write $\supp(x) := \{i \in \{1, \dots, e\} : x_i > 0\}$. We use three combinatorial objects attached to $h \in S \setminus \{0\}$ (with $\Delta_0 := \{\emptyset\}$):
\begin{itemize}
\item The \emph{factorization graph} $\nabla_h$ has vertex set $Z(h)$, with an edge between $x, y \in Z(h)$ whenever $\supp(x) \cap \supp(y) \ne \emptyset$.
\item The \emph{Rosales} (or \emph{generator}) \emph{graph} $G_h$ has vertex set $V_h := \{i \in \{1, \dots, e\} : h - n_i \in S\}$, with an edge $i \sim j$ whenever $h - n_i - n_j \in S$.
\item The \emph{squarefree divisor complex} is the abstract simplicial complex
\[
\Delta_h := \Bigl\{ I \subseteq \{1, \dots, e\} : h - \sum_{i \in I} n_i \in S \Bigr\}
\]
(which contains $\emptyset$ since $h \in S$).
\end{itemize}
For every $h \in S \setminus \{0\}$, every $x \in Z(h)$ has nonempty support forming a clique in $G_h$, and every vertex or edge of $G_h$ extends to a factorization in $Z(h)$. Thus $\nabla_h$, $G_h$, and the $1$-skeleton of $\Delta_h$ have canonically bijective connected components; write $c(h)$ for their common number of connected components. By Rosales's theorem~\cite{R96} (see~\cite[Chapter~8]{RGS09}), $h \in S \setminus \{0\}$ is a \emph{Betti element} ($h \in \Betti(S)$) if and only if $c(h) \ge 2$, and the cardinality of every minimal presentation of $S$ is
\begin{equation}\label{eq:rosales}
\rho(S) = \sum_{h \in \Betti(S)} \bigl(c(h) - 1\bigr).
\end{equation}
More generally, over any field $\kk$, let $R = \kk[x_1, \dots, x_e]$ with $S$-grading $\deg(x_i) = n_i$, and let $\beta_{i, h}(\kk[S]) := \dim_\kk \Tor_i^R(\kk[S], \kk)_h$ and $b_i(\kk[S]) := \sum_{h \in S} \beta_{i, h}(\kk[S])$ ($0 \le i \le e - 1$). By the Campillo--Marijuán and Bruns--Herzog formula~\cite{CM91,BH97}, for every $h \in S$ and every $i \ge 1$,
\begin{equation}\label{eq:cmbh}
\beta_{i, h}(\kk[S]) = \dim_\kk \widetilde{H}_{i-1}(\Delta_h; \kk),
\end{equation}
where $\widetilde{H}_{i-1}$ denotes reduced simplicial homology over $\kk$. In particular, $b_1(\kk[S]) = \rho(S)$ and $b_{e-1}(\kk[S]) = t(S)$; by flatness of completion, $b_i(\kk[S]) = b_i(\kk[[S]])$. When $H$ is symmetric, $\kk[H]$ is a $1$-dimensional Gorenstein domain of codimension $e - 1$, so its minimal graded free $R$-resolution is self-dual, giving $b_i(\kk[H]) = b_{e-1-i}(\kk[H])$ for $0 \le i \le e - 1$.

Finally, if $H$ is a numerical semigroup and $d \in H \setminus (\{0\} \cup \msg(H))$ is odd, then $H' := 2H + \N d$ is a \emph{gluing} of $H$ and $\N$~\cite{D76,R97}. By~\cite[Chapters~8--9]{RGS09} and~\cite{D76,R97}, $H'$ is symmetric whenever $H$ is symmetric, $\rho(H') = \rho(H) + 1$, and the defining ideal of $\kk[H']$ in $R' = R[z]$ is $I_{H'} = I_H R' + (z^2 - M)$, where $M \in R$ is any monomial of degree $d$ in $H$.

\section{Negative Resolution of Bresinsky's Problem for All $e \ge 8$}\label{sec:S8}

Fix an integer $m \ge 2$, and set
\[
A_m := (m+1)(2m+3) = 2m^2 + 5m + 3, \qquad a_m := m A_m, \qquad D_m := 2(m+1)^2 = A_m - (m+1).
\]
Notice the fundamental identity $a_m = m D_m + m(m+1)$. Let $W_m := \{0, m, m+1, 2m+1\}$. Indexing the eight vertices of $\{0, 1\}^3$ by $i = \epsilon_1 + 2\epsilon_2 + 4\epsilon_3 \in \{0, \dots, 7\}$, the generators of $H_8(m)$ are
\begin{align*}
g_0 &= a_m, & g_1 &= a_m + m, & g_2 &= a_m + m + 1, & g_3 &= a_m + 2m + 1,\\
g_4 &= a_m + D_m, & g_5 &= a_m + D_m + m, & g_6 &= a_m + D_m + m + 1, & g_7 &= a_m + D_m + 2m + 1.
\end{align*}
Since $D_m = 2m^2 + 4m + 2 > 2m + 1$, we have $g_0 < g_1 < \dots < g_7$. Figure~\ref{fig:cube} illustrates this affine Boolean cube of generators and the disjoint supports of the Betti witnesses $b_k(m)$ constructed in Subsection~\ref{subsec:S8_rho}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.88, >=stealth, font=\footnotesize]

\definecolor{layer0}{RGB}{32,110,168}
\definecolor{layer1}{RGB}{198,82,36}
\definecolor{suppA}{RGB}{201,58,52}
\definecolor{suppB}{RGB}{42,157,86}

\coordinate (g0) at (0, 0);
\coordinate (g1) at (3.6, 0);
\coordinate (g2) at (1.65, 1.25);
\coordinate (g3) at (5.25, 1.25);
\coordinate (g4) at (0, 2.95);
\coordinate (g5) at (3.6, 2.95);
\coordinate (g6) at (1.65, 4.20);
\coordinate (g7) at (5.25, 4.20);

\fill[layer0!10] (g0) -- (g1) -- (g3) -- (g2) -- cycle;
\fill[layer1!10] (g4) -- (g5) -- (g7) -- (g6) -- cycle;

\draw[gray!75, dashed, thick] (g0) -- (g2) -- (g3);
\draw[gray!75, dashed, thick] (g2) -- (g6);

\draw[suppA, line width=2.4pt] (g1) -- (g5);
\fill[suppB!18] (g0) -- (g2) -- (g6) -- cycle;
\draw[suppB, line width=2.0pt] (g0) -- (g2) -- (g6);
\draw[suppB, line width=1.2pt, densely dotted] (g0) -- (g6);

\draw[layer0, thick] (g0) -- (g1) -- (g3);
\draw[layer1, thick] (g4) -- (g5) -- (g7) -- (g6) -- cycle;
\draw[black!70, thick] (g0) -- (g4);
\draw[black!70, thick] (g3) -- (g7);

\draw[->, black!70, thick] (-1.00, 0.20) -- (-1.00, 2.75) node[midway, left=4pt, align=right, font=\scriptsize] {$+D_m$\\[1pt]{\tiny $=2(m+1)^2$}};
\draw[->, black!70, thick] (0.20, -0.72) -- (3.40, -0.72) node[midway, below, font=\scriptsize] {$+m$ ($\epsilon_1$)};
\draw[->, black!70, thick] (4.30, -0.22) -- (5.65, 0.72) node[midway, below right, font=\scriptsize] {$+(m+1)$ ($\epsilon_2$)};

\node[layer1, font=\scriptsize\bfseries, anchor=west] at (6.65, 3.60) {Layer 1 ($\epsilon_3=1$): $a_m + D_m + W_m$};
\node[layer0, font=\scriptsize\bfseries, anchor=west] at (6.65, 1.95) {Layer 0 ($\epsilon_3=0$): $a_m + W_m$};
\node[font=\scriptsize, anchor=west, text=black!80] at (6.65, 2.78) {$W_m = \{0,\, m,\, m+1,\, 2m+1\}$};

\filldraw[fill=suppB, draw=black, thick] (g0) circle (2.8pt);
\node[below left=2pt, font=\scriptsize] at (g0) {$g_0 = a_m$};

\filldraw[fill=suppA, draw=black, thick] (g1) circle (2.8pt);
\node[below=3pt, font=\scriptsize] at (g1) {$g_1 = a_m+m$};

\filldraw[fill=suppB, draw=black, thick] (g2) circle (2.8pt);
\node[right=4pt, yshift=4pt, font=\scriptsize, fill=white, fill opacity=0.88, text opacity=1, inner sep=1pt] at (g2) {$g_2 = a_m+m+1$};

\filldraw[fill=layer0, draw=black, thick] (g3) circle (2.8pt);
\node[right=3pt, font=\scriptsize] at (g3) {$g_3 = a_m+2m+1$};

\filldraw[fill=layer1, draw=black, thick] (g4) circle (2.8pt);
\node[left=3pt, font=\scriptsize] at (g4) {$g_4 = a_m+D_m$};

\filldraw[fill=suppA, draw=black, thick] (g5) circle (2.8pt);
\node[below right=2pt, xshift=0pt, yshift=-3pt, font=\scriptsize, fill=white, fill opacity=0.90, text opacity=1, inner sep=1pt] at (g5) {$g_5 = a_m+D_m+m$};

\filldraw[fill=suppB, draw=black, thick] (g6) circle (2.8pt);
\node[above left=2pt, font=\scriptsize] at (g6) {$g_6 = a_m+D_m+m+1$};

\filldraw[fill=layer1, draw=black, thick] (g7) circle (2.8pt);
\node[above right=2pt, font=\scriptsize] at (g7) {$g_7 = a_m+D_m+2m+1$};

\begin{scope}[shift={(-1.45, -2.95)}]
  \draw[rounded corners=3pt, fill=gray!5, draw=gray!50] (0, 0) rectangle (13.30, 1.72);
  \node[anchor=north west, font=\scriptsize\bfseries] at (0.25, 1.60) {Disjoint factorizations of $b_k(m) = (m+1)a_m + k D_m + m(m+1)$ ($1 \le k \le m-1$):};
  \draw[suppA, line width=2.2pt] (0.30, 0.94) -- (0.95, 0.94);
  \node[anchor=west, font=\scriptsize] at (1.10, 0.94) {$(m+1-k)g_1 + k g_5$ \qquad\quad (support contained in the red edge $\{g_1, g_5\}$)};
  \draw[suppB, line width=2.2pt] (0.30, 0.38) -- (0.95, 0.38);
  \node[anchor=west, font=\scriptsize] at (1.10, 0.38) {$g_0 + (m-k)g_2 + k g_6$ \qquad\; (support contained in the green face $\{g_0, g_2, g_4, g_6\}$)};
\end{scope}

\end{tikzpicture}
\caption{The three-dimensional affine Boolean cube $\{0,1\}^3$ of minimal generators of $H_8(m)$ ($a_m = m(m+1)(2m+3)$, $D_m = 2(m+1)^2$). Because $(m+1)(2m+1) < D_m$, base-$D_m$ Euclidean division locks the Layer-1 multiplicity $L_1 = k$ for every factorization of $b_k(m)$ ($1 \le k \le m-1$), separating its Rosales graph into at least two disjoint faces (red vertical edge $\{g_1, g_5\}$ versus green face $\{g_0, g_2, g_4, g_6\}$).}
\label{fig:cube}
\end{figure}

\subsection{Coprimality and exact embedding dimension}
Since $g_2 - g_1 = 1$, we have $\gcd(H_8(m)) = 1$. Moreover, for all $m \ge 2$,
\[
2g_0 - g_7 = a_m - D_m - (2m+1) = 2m^3 + 3m(m - 1) - 3 \ge 16 + 6 - 3 > 0.
\]
Hence $g_7 < 2g_0$, so no generator can be expressed as a sum of two or more generators. Thus $\msg(H_8(m)) = \{g_0, \dots, g_7\}$ and $\edim(H_8(m)) = 8$, proving part~(1) of Theorem~\ref{thm:S8}.

\subsection{Sumset lemmas for $W_m = \{0, m, m+1, 2m+1\}$}
For each integer $L \ge 0$, let $L \cdot W_m := \{\mu_1 m + \mu_2(m+1) + \mu_3(2m+1) : \mu_j \in \N,\; \mu_0 + \mu_1 + \mu_2 + \mu_3 = L\}$. Clearly $L \cdot W_m \subseteq (L+1) \cdot W_m$ (as $0 \in W_m$), and swapping $(\mu_0, \mu_1) \leftrightarrow (\mu_3, \mu_2)$ gives the symmetry $L \cdot W_m = L(2m+1) - L \cdot W_m$. Define the \emph{gap triangle}
\[
\mathcal{G}_m := \bigl\{ \alpha m + \beta : 0 \le \alpha \le m - 2,\;\; \alpha + 1 \le \beta \le m - 1 \bigr\} \subseteq [1,\; m^2 - m - 1].
\]

\begin{lemma}\label{lem:sumset}
Let $m \ge 2$ and $L \ge 0$.
\begin{enumerate}
\item An integer $u$ lies in $L \cdot W_m$ if and only if $u = qm + s$ for integers $q, s$ with $0 \le q \le 2L$ and $\max(0, q - L) \le s \le \min(q, L)$.
\item If $x = Qm + R$ for integers $0 \le R \le Q$, then $x \notin \mathcal{G}_m$. In particular, $L \cdot W_m \cap \mathcal{G}_m = \emptyset$ and $L \cdot W_m \cap (L(2m+1) - \mathcal{G}_m) = \emptyset$.
\item For every $L \ge m$, $L \cdot W_m = [0, L(2m+1)] \setminus \bigl(\mathcal{G}_m \cup (L(2m+1) - \mathcal{G}_m)\bigr)$.
\item For every $v \in [0, m^2 - m - 1]$, $v \in \mathcal{G}_m \iff (m^2 - m - 1) - v \notin \mathcal{G}_m$.
\item If $u \in L \cdot W_m$ with $0 \le L \le m - 1$, then $(2m^2 - 1) - u \notin \mathcal{G}_m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Given $\mu_0 + \mu_1 + \mu_2 + \mu_3 = L$, set $q = \mu_1 + \mu_2 + 2\mu_3$ and $s = \mu_2 + \mu_3$. Conversely, given $(q, s)$ in the stated range, set $\mu_3 = \max(0, q - L)$, $\mu_2 = s - \mu_3$, $\mu_1 = q - s - \mu_3$, and $\mu_0 = L - \mu_1 - \mu_2 - \mu_3$; all four are nonnegative integers summing to $L$.

(2) Suppose $Qm + R = \alpha m + \beta \in \mathcal{G}_m$ with $0 \le R \le Q$. Since $R \equiv \beta \pmod m$ and $R \ge 0$ while $0 \le \beta \le m - 1$, we have $R \ge \beta$, whence $Qm = \alpha m + \beta - R \le \alpha m$, so $Q \le \alpha < \beta \le R$, contradicting $R \le Q$. The second assertion follows from (1) and the reflection $u \mapsto L(2m+1) - u$.

(3) One inclusion holds by (2). For the converse, take $u \in [0, L(2m+1)] \setminus (\mathcal{G}_m \cup (L(2m+1) - \mathcal{G}_m))$ with $L \ge m$. By reflection $u \mapsto L(2m+1) - u$, assume $u \le Lm + L/2$, and write $u = qm + s$ with $0 \le s \le m - 1$. If $q \le L$, then $s \le q$ holds automatically when $q \ge m - 1$ and follows from $u \notin \mathcal{G}_m$ when $q \le m - 2$; since $q - L \le 0 \le s$, (1) holds. If $q > L$, let $r \ge 0$ be minimal such that $s + r(m+1) \ge q - L$. If $r = 0$, then $0 \le s \le m - 1 < L < q < 2L$ (as $u \le Lm + L/2$), so $(q, s)$ satisfies (1). If $r \ge 1$, minimality gives $r(m+1) \le q - L - s + m$. Setting $q' = q - r$ and $s' = s + rm$, we have $u = q'm + s'$, $s' \ge q' - L$, $q' - s' = q - s - r(m+1) \ge L - m \ge 0$, and
\[
(m+1)s' \le (m+1)s + m(q - L - s + m) = u - mL + m^2 \le \frac{L}{2} + m^2 < (m+1)L
\]
since $(m + \tfrac{1}{2})L \ge m^2 + \tfrac{1}{2}m > m^2$ for $L \ge m$. Thus $s' \le L$, and (1) gives $u \in L \cdot W_m$.

(4) Writing $v = \alpha m + \beta$ with $0 \le \alpha \le m - 2$ and $0 \le \beta \le m - 1$, we have $(m^2 - m - 1) - v = (m - 2 - \alpha)m + (m - 1 - \beta)$, which lies in $\mathcal{G}_m$ iff $m - 1 - \beta \ge m - 1 - \alpha$, i.e., $\beta \le \alpha$, i.e., $v \notin \mathcal{G}_m$.

(5) If $(2m^2 - 1) - u = \alpha m + \beta \in \mathcal{G}_m$, then $u = (2m - 1 - \alpha)m + (m - 1 - \beta)$. Writing $u = q'm + s'$ via (1) gives $0 \le s' \le L \le m - 1 < m$, so uniqueness of Euclidean division by $m$ forces $q' = 2m - 1 - \alpha$ and $s' = m - 1 - \beta$. Hence $L \ge q' - s' = m + (\beta - \alpha) \ge m + 1$, contradicting $L \le m - 1$.
\end{proof}

\begin{lemma}[Exact $(2m+1)$-residue decomposition]\label{lem:Dm}
Let $\mathcal{D}_m := \{c(m+1) : 0 \le c \le m\} \cup \{qm : 1 \le q \le m\} \subseteq [0, m(m+1)]$. Then $\mathcal{D}_m$ is a complete residue system modulo $2m + 1$ invariant under $d_1 \mapsto m(m+1) - d_1$. Moreover, for every integer $u \ge 0$ with $u \notin \mathcal{G}_m$, the unique integer $L$ with $d_1 := L(2m+1) - u \in \mathcal{D}_m$ satisfies $L \ge 0$ and $u \in L \cdot W_m$.
\end{lemma}

\begin{proof}
Since $\gcd(2, 2m+1) = 1$ and multiplying $\mathcal{D}_m$ by $2$ modulo $2m + 1$ yields $\{0, 1, \dots, m\} \cup \{-1, -2, \dots, -m\}$, $\mathcal{D}_m$ is a complete residue system modulo $2m + 1$; invariance under $d_1 \mapsto m(m+1) - d_1$ is immediate since $m(m+1) - c(m+1) = (m-c)(m+1)$ for $0 \le c \le m$ and $m(m+1) - qm = (m+1-q)m$ for $1 \le q \le m$. Clearly $L(2m+1) = u + d_1 \ge 0$ forces $L \ge 0$.
\begin{itemize}
\item If $d_1 = c(m+1)$ ($0 \le c \le m$): when $c \le L$, $u = (L - c)(2m+1) + cm \in L \cdot W_m$. If $c > L$, then $0 \le L < c \le m$, so $\beta := m + L - c \in [0, m - 1]$ and $u = \alpha m + \beta \ge 0$ with $\alpha := 2L - c - 1 \ge 0$ (as $\beta < m$). Then $\alpha \le L - 2 \le m - 3$ and $\alpha + 1 = 2L - c \le \beta$, giving $u \in \mathcal{G}_m$, contradiction.
\item If $d_1 = qm$ ($1 \le q \le m$): when $q \le L$, $u = (L - q)(2m+1) + q(m+1) \in L \cdot W_m$. If $q > L$, then $0 \le L < q \le m$, so $u = \alpha m + L \ge 0$ with $L \in [0, m - 1]$ forces $\alpha := 2L - q \ge 0$, $\alpha \le L - 1 \le m - 2$, and $\alpha + 1 \le L$, giving $u \in \mathcal{G}_m$, contradiction. \qedhere
\end{itemize}
\end{proof}

\subsection{Symmetry and exact Frobenius number of $H_8(m)$}

We use the following elementary criterion.

\begin{lemma}[One-Shot Symmetry Criterion]\label{lem:oneshot}
Let $H \subseteq \N$ be a numerical semigroup containing a positive element $g_0$, and suppose $w_{\max} \in H$ satisfies:
\begin{enumerate}
\item[(i)] $F := w_{\max} - g_0 \notin H$;
\item[(ii)] for every residue class modulo $g_0$, there exist $w, w' \in H$ with $w$ in that residue class and $w + w' = w_{\max}$.
\end{enumerate}
Then $H$ is symmetric with exact Frobenius number $F(H) = F$.
\end{lemma}

\begin{proof}
Let $z \in \Z \setminus H$. By (ii), pick $w, w' \in H$ with $w \equiv z \pmod{g_0}$ and $w + w' = w_{\max}$. Since $w \in H$ and $z \notin H$, we cannot have $z \ge w$ (else $z = w + j g_0 \in H$), so $w - g_0 - z = k g_0$ for some integer $k \ge 0$. Hence $F - z = (w_{\max} - g_0) - z = w' + k g_0 \in H$. In particular, no $z > F$ can lie outside $H$ (else $F - z < 0$ would lie in $H \subseteq \N$). Together with (i), this gives $F(H) = F$, and for every $z \in \Z$ at most one of $z, F - z$ lies in $H$ (since $F \notin H$), proving symmetry.
\end{proof}

Set $F := (2m^2 + m) A_m - (2m+1) = 4m^4 + 12m^3 + 11m^2 + m - 1$ and $w_{\max} := F + g_0 = 2m(m+1) A_m - (2m+1)$. Every element of $H_8(m)$ has the form
\[
x(L_0, L_1, u) := \bigl(m L_0 + (m+1) L_1\bigr) A_m + \bigl(u - L_1(m+1)\bigr), \qquad L_0, L_1 \in \N,\quad u \in (L_0 + L_1) \cdot W_m,
\]
since $g_i = m A_m + w$ on Layer~0 and $g_{i+4} = (m+1) A_m + (w - m - 1)$ on Layer~1 for $w \in W_m$.

\begin{lemma}\label{lem:Fnotin}
$F \notin H_8(m)$.
\end{lemma}

\begin{proof}
Suppose $F = x(L_0, L_1, u)$ with $L_0, L_1 \in \N$, $L := L_0 + L_1$, and $u \in L \cdot W_m$. Define $k := (2m^2 + m) - (mL + L_1) \in \Z$, so
\[
mL + L_1 = 2m^2 + m - k, \qquad u = k A_m - (2m+1) + L_1(m+1).
\]
We exclude every integer $k$:
\begin{itemize}
\item $k \le -1$: Since $(m+1)L_1 \le mL + L_1 = 2m^2 + m - k$, we have $u \le k(2m^2+5m+3) + (2m^2 - m - 1 - k) = 2(k+1)m^2 + (5k-1)m + (2k-1) < 0$, impossible.
\item $k \ge 2$: From $mL \le 2m^2 + m - k < 2m^2 + m$, we have $L \le 2m$, hence $L(2m+1) \le 4m^2 + 2m < 4m^2 + 8m + 5 \le 2 A_m - (2m+1) \le u$, impossible.
\item $k = 1$: Here $mL + L_1 = 2m^2 + m - 1$, so $L_1 = qm + (m - 1)$, $L = 2m - q$, and $L_0 = (1 - q)(m+1) \ge 0$, forcing $q \in \{0, 1\}$. For $q = 1$, $u = 4m^2 + 4m + 1 > 4m^2 - 1 = L(2m+1)$, impossible. For $q = 0$, $L = 2m$ and $L(2m+1) - u = m^2 - m - 1 \in \mathcal{G}_m$, contradicting Lemma~\ref{lem:sumset}(2).
\item $k = 0$: Here $mL + L_1 = 2m^2 + m$, so $L_1 = qm$, $L = 2m + 1 - q$, and $L_0 = (2 - q)m + 1 - q \ge 0$, forcing $q \in \{0, 1\}$. For $q = 0$, $u = -(2m+1) < 0$, impossible. For $q = 1$, $u = m^2 - m - 1 \in \mathcal{G}_m$, contradicting Lemma~\ref{lem:sumset}(2). \qedhere
\end{itemize}
\end{proof}

Next we verify condition~(ii) of Lemma~\ref{lem:oneshot} modulo $g_0 = m A_m$. Because $\mathcal{I}_m := [-2m,\, 2m^2 + 3m + 2]$ is a contiguous integer interval of length $2m^2 + 5m + 3 = A_m$, the integers $j A_m + s$ for $(j, s) \in \{0, 1, \dots, m - 1\} \times \mathcal{I}_m$ form the contiguous interval $[-2m,\, m A_m - 2m - 1]$, and hence a complete residue system modulo $m A_m$. Set $U_1 := 3m^2 + 3m + 1$ and $U_2 := 2m^2 - 1$, and note two exact summation identities to $w_{\max}$:
\begin{itemize}
\item \textbf{Regime~I:} For $L_0 \in [0, m+2]$, $j \in [0, m-1]$, $u \in (L_0 + j) \cdot W_m$, and $U_1 - u \in (2m + 1 - L_0 - j) \cdot W_m$,
\[
w = x(L_0, j, u), \qquad w' = x(m + 2 - L_0,\; m - 1 - j,\; U_1 - u) \implies w + w' = w_{\max}.
\]
\item \textbf{Regime~II:} For $L_1 \in [0, 2m]$, $u \in L_1 \cdot W_m$, and $U_2 - u \in (2m - L_1) \cdot W_m$,
\[
w = x(0, L_1, u), \qquad w' = x(0,\; 2m - L_1,\; U_2 - u) \implies w + w' = w_{\max}.
\]
\end{itemize}
Figure~\ref{fig:symmetry} displays the partition of $\{0, \dots, m - 1\} \times \mathcal{I}_m$ into four exhaustive cases.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.90, >=stealth, font=\footnotesize]

\definecolor{regI}{RGB}{42,157,86}
\definecolor{regIIa}{RGB}{32,110,168}
\definecolor{regIIb}{RGB}{198,82,36}
\definecolor{regNeg}{RGB}{138,79,158}

\fill[regI!16] (0,0) rectangle (10.4, 4.0);

\fill[regIIa!16] (1.35, 4.0) -- (3.75, 4.0) -- (2.30, 1.55) -- (1.92, 2.50) -- cycle;

\fill[regIIa!16] (7.10, 0) -- (10.4, 0) -- (10.4, 0.80) -- (8.85, 2.35) -- (8.25, 2.35) -- cycle;

\fill[regNeg!32] (0, 0) -- (1.15, 0) -- (0, 1.00) -- cycle;

\fill[regIIb!26] (1.15, 0) -- (2.85, 0) -- (1.35, 4.0) -- (0, 4.0) -- (0, 1.00) -- cycle;

\fill[regIIb!26] (7.20, 4.0) -- (10.4, 4.0) -- (10.4, 0.80) -- cycle;

\draw[regNeg!80!black, thick] (1.15, 0) -- (0, 1.00);
\draw[regIIb!85!black, thick, dashed] (2.85, 0) -- (1.35, 4.0);
\draw[regIIb!85!black, thick, dashed] (7.20, 4.0) -- (10.4, 0.80);

\draw[regIIa!80!black, densely dotted, thick] (2.30, 1.55) -- (3.75, 4.0);
\draw[regIIa!80!black, densely dotted, thick] (7.10, 0) -- (8.85, 2.35);

\draw[black, thick] (0, 0) rectangle (10.4, 4.0);

\node[align=center, font=\scriptsize\bfseries, regI!75!black] at (5.05, 2.05) {Case 1a (Regime I)\\[-1pt]{\normalfont $u_1 \in [0, U_1] \setminus (\mathcal{G}_m \cup (U_1-\mathcal{G}_m))$}\\[-1pt]{\normalfont $j \le L \le m+2+j$}};

\node[align=center, font=\tiny, regIIa!85!black] at (2.48, 3.45) {\textbf{1b} ($L<j$)\\[-1pt]Regime II};
\node[align=center, font=\tiny, regIIa!85!black] at (9.18, 0.62) {\textbf{1c}\\[-1pt]$L>m+2+j$\\[-1pt]Regime II};

\node[align=center, font=\scriptsize, regIIb!85!black] at (1.32, 1.75) {\textbf{Case 3}\\[-1pt]$u_1 \in \mathcal{G}_m$\\[-1pt]{\tiny Regime II}};
\node[align=center, font=\scriptsize, regIIb!85!black] at (9.42, 3.22) {\textbf{Case 2}\\[-1pt]{\tiny $u_1 \in U_1 - \mathcal{G}_m$}\\[-1pt]{\tiny Regime II}};

\node[font=\tiny\bfseries, regNeg!80!black, anchor=east, align=right] (c4) at (-0.25, 1.20) {Case 4\\[-1pt]($u_1 < 0$)};
\draw[->, regNeg!80!black, thin] (c4.south east) -- (0.32, 0.40);

\node[below=3pt, font=\scriptsize] at (0, 0) {$-2m$};
\node[below=3pt, font=\scriptsize] at (1.15, 0) {$0$};
\node[below=3pt, font=\scriptsize] at (5.40, -0.45) {shift coordinate $s \in \mathcal{I}_m = [-2m,\; 2m^2+3m+2]$ (length $A_m$)};
\node[below=3pt, font=\scriptsize] at (10.4, 0) {$2m^2+3m+2$};

\node[left=4pt, font=\scriptsize] at (0, 0.14) {$j = 0$};
\node[left=4pt, font=\scriptsize] at (0, 3.86) {$j = m-1$};
\node[rotate=90, font=\scriptsize] at (-2.10, 2.10) {block $j \in \{0,\dots,m-1\}$};

\end{tikzpicture}
\caption{Schematic partition of the complete residue rectangle $\{0,\dots,m-1\} \times \mathcal{I}_m$ modulo $m A_m$ (representing all $m A_m$ residue classes via $j A_m + s$, with $u_1 = s + j(m+1)$) in the One-Shot Symmetry proof for $H_8(m)$. The central bulk is covered by Regime~I pairs $x(L_0, j, u_1) + x(m+2-L_0, m-1-j, U_1 - u_1) = w_{\max}$, while the upper-right gap triangle (Case~2, anchored at the top-right corner $u_1 = U_1$ and disjoint from $j=0$), left gap band (Case~3), negative corner (Case~4, only $j \in \{0,1\}$), and extreme-$L$ wedges (Subcases~1b and~1c) are absorbed by pure Layer-1 Regime~II pairs $x(0, L_1, u) + x(0, 2m - L_1, U_2 - u) = w_{\max}$.}
\label{fig:symmetry}
\end{figure}

\begin{lemma}\label{lem:cover}
For every $(j, s) \in \{0, \dots, m - 1\} \times \mathcal{I}_m$, there exist $w, w' \in H_8(m)$ with $w \equiv j A_m + s \pmod{m A_m}$ and $w + w' = w_{\max}$.
\end{lemma}

\begin{proof}
Set $u_1 := s + j(m+1)$. Since $s \le 2m^2 + 3m + 2$ and $j \le m - 1$, we have $u_1 \le U_1$.

\emph{Case 1: $u_1 \in [0, U_1] \setminus (\mathcal{G}_m \cup (U_1 - \mathcal{G}_m))$.}
Let $L \in \Z$ be the unique integer with $d_1 := L(2m+1) - u_1 \in \mathcal{D}_m$. Because $(2m+1)^2 - U_1 = m(m+1)$, we have $(2m + 1 - L)(2m+1) - (U_1 - u_1) = m(m+1) - d_1 \in \mathcal{D}_m$. By Lemma~\ref{lem:Dm}, $L \ge 0$, $2m + 1 - L \ge 0$, $u_1 \in L \cdot W_m$, and $U_1 - u_1 \in (2m + 1 - L) \cdot W_m$.
\begin{itemize}
\item \emph{Subcase 1a ($j \le L \le m + 2 + j$):} Regime~I with $L_0 = L - j$ and $u = u_1$ gives $w = x(L_0, j, u_1) \equiv j A_m + s \pmod{m A_m}$.
\item \emph{Subcase 1b ($L < j$):} Take Regime~II with $L_1 = j$, $L_1' = 2m - j \ge m + 1$, and $u = u_1$. Since $L < j$, we have $u_1 \in L \cdot W_m \subseteq j \cdot W_m$ and $u_1 \le (m - 2)(2m+1) < U_2$, so $u' := U_2 - u_1 > 0$; by Lemma~\ref{lem:sumset}(5), $u' \notin \mathcal{G}_m$. Writing $u_1 = q_1 m + s_1$ ($0 \le s_1 \le q_1$) by Lemma~\ref{lem:sumset}(1) and $k = m - 1 - j \ge 0$, we have $L_1'(2m+1) - u' = (3 + 2k + q_1)m + (2 + k + s_1) \notin \mathcal{G}_m$ by Lemma~\ref{lem:sumset}(2). Thus $u' \in L_1' \cdot W_m$ by Lemma~\ref{lem:sumset}(3), and $w \equiv j A_m + s \pmod{m A_m}$.
\item \emph{Subcase 1c ($L > m + 2 + j$):} Take Regime~II with $L_1 = m + j + 1 \ge m + 1$, $L_1' = m - 1 - j$, and $u = (s - A_m) + L_1(m+1)$. Direct expansion gives $u' := U_2 - u = U_1 - u_1$. Since $L' := 2m + 1 - L < m - 1 - j = L_1'$, we have $u' \in L' \cdot W_m \subseteq L_1' \cdot W_m$ and $u' \le (m - 2)(2m+1) < U_2$, so $u > 0$, $u \notin \mathcal{G}_m$ by Lemma~\ref{lem:sumset}(5), and writing $u' = q_2 m + s_2$ ($0 \le s_2 \le q_2$), $L_1(2m+1) - u = (3 + 2j + q_2)m + (2 + j + s_2) \notin \mathcal{G}_m$ by Lemma~\ref{lem:sumset}(2). Thus $u \in L_1 \cdot W_m$ by Lemma~\ref{lem:sumset}(3), and $w \equiv (j+1) A_m + (s - A_m) = j A_m + s \pmod{m A_m}$.
\end{itemize}

\emph{Case 2: $u_1 \in U_1 - \mathcal{G}_m$.}
Write $x := U_1 - u_1 = \alpha m + \beta \in \mathcal{G}_m$ ($0 \le \alpha \le m - 2$, $\alpha + 1 \le \beta \le m - 1$). Take Regime~II with $L_1 = j + 1$, $L_1' = 2m - j - 1 \ge m$, and $u = (s - A_m) + L_1(m+1) = (m^2 - m - 1) - x$. Since $s \le 2m^2 + 3m + 2$, we have $x \ge (m - 1 - j)(m+1)$, which forces $\alpha \ge m - 2 - j$ (else $\alpha m + \beta \le (m - 2 - j)m - 1 < (m - 1 - j)(m+1)$). Thus $u = (m - 2 - \alpha)m + (m - 1 - \beta) =: q_u m + s_u$ satisfies $0 \le s_u \le q_u \le j < L_1$ (since $q_u - s_u = \beta - \alpha - 1 \ge 0$), so $u \in L_1 \cdot W_m$ by Lemma~\ref{lem:sumset}(1). Meanwhile $u' = U_2 - u = m^2 + m + x \notin \mathcal{G}_m$, and with $k = m - 1 - j \ge 0$, $L_1'(2m+1) - u' = (1 + 2k + q_u)m + (1 + k + s_u) \notin \mathcal{G}_m$ by Lemma~\ref{lem:sumset}(2). Hence $u' \in L_1' \cdot W_m$ by Lemma~\ref{lem:sumset}(3), and $w \equiv (j+1)A_m + (s - A_m) = j A_m + s \pmod{m A_m}$.

\emph{Case 3: $u_1 \in \mathcal{G}_m$.}
Write $u_1 = \alpha m + \beta \in \mathcal{G}_m$. Take Regime~II with $L_1 = m + j \ge m$, $L_1' = m - j$, $u = s + L_1(m+1) = m^2 + m + u_1$, and $u' = U_2 - u = (m^2 - m - 1) - u_1$. Since $s \ge -2m$, we have $u_1 \ge (j - 2)m + j$, forcing $\alpha \ge j - 2$. Thus $u' = (m - 2 - \alpha)m + (m - 1 - \beta) =: q_u m + s_u$ satisfies $0 \le s_u \le q_u \le m - j = L_1'$, so $u' \in L_1' \cdot W_m$ by Lemma~\ref{lem:sumset}(1). Meanwhile $u \ge m^2 + m \implies u \notin \mathcal{G}_m$, and $L_1(2m+1) - u = (1 + 2j + q_u)m + (1 + j + s_u) \notin \mathcal{G}_m$ by Lemma~\ref{lem:sumset}(2). Hence $u \in L_1 \cdot W_m$ by Lemma~\ref{lem:sumset}(3), and $w \equiv j A_m + s \pmod{m A_m}$.

\emph{Case 4: $u_1 < 0$.}
Since $s \ge -2m$, $u_1 = s + j(m+1) < 0$ occurs only for $j \in \{0, 1\}$. Take Regime~II with $L_1 = m + j$, $L_1' = m - j$, and $u = s + (m + j)(m+1) = m^2 + m + u_1$.
\begin{itemize}
\item If $j = 0$ ($s \in [-2m, -1]$): both $u = m^2 + m + s$ and $u' = m^2 - m - 1 - s$ lie in $[m^2 - m,\, m^2 + m - 1] \subseteq m \cdot W_m$ by Lemma~\ref{lem:sumset}(3), since $m(2m+1) - (m^2 + m - 1) = m^2 + 1 > m^2 - m - 1$.
\item If $j = 1$ ($s \in [-2m, -m - 2]$): $u = (m+1)^2 + s \in [m^2 + 1,\, m^2 + m - 1] \subseteq (m+1) \cdot W_m$ by Lemma~\ref{lem:sumset}(3), while $u' = m^2 - 2m - 2 - s \in [m^2 - m,\, m^2 - 2]$ has the explicit form $(m-1)m + s'$ with $0 \le s' \le m - 2$, so $u' \in (m-1) \cdot W_m$ by Lemma~\ref{lem:sumset}(1).
\end{itemize}
In both subcases $w \equiv j A_m + s \pmod{m A_m}$.
\end{proof}

Combining Lemmas~\ref{lem:oneshot}, \ref{lem:Fnotin}, and~\ref{lem:cover} (noting $w_{\max} = w + w' \in H_8(m)$) proves part~(2) of Theorem~\ref{thm:S8}.

\subsection{Lower bound $\rho(H_8(m)) \ge m - 1$ and inductive gluing}\label{subsec:S8_rho}

For each $k \in \{1, 2, \dots, m - 1\}$, consider the element
\[
b_k(m) := (m + 1 - k)\, g_1 + k\, g_5 = (m+1) a_m + k D_m + m(m+1).
\]
Since $(m+1)m = 0 + m(m+1)$, we also have the disjoint factorization
\[
b_k(m) = g_0 + (m - k)\, g_2 + k\, g_6.
\]
Let $b_k(m) = \sum_{i=0}^3 c_i (a_m + w_i) + \sum_{i=0}^3 e_i (a_m + D_m + w_i)$ be any factorization in $H_8(m)$, with total length $L := \sum (c_i + e_i)$ and Layer-1 count $L_1 := \sum e_i$ (where $w_0 = 0, w_1 = m, w_2 = m+1, w_3 = 2m+1$).
\begin{enumerate}
\item \emph{Exact length $L = m + 1$:} Direct expansion yields $(m+2) g_0 - b_k(m) = (m - k) D_m > 0$ and $b_k(m) - m g_7 = 2m^2 + 5m + 2 + (k - 1) D_m > 0$, forcing $L = m + 1$.
\item \emph{Exact $L_1 = k$ and weight sum $u = m(m+1)$:} Subtracting $(m+1) a_m$ gives $L_1 D_m + \sum_{i=0}^3 \nu_i w_i = k D_m + m(m+1)$, where $\nu_i := c_i + e_i$. Since $0 \le \sum \nu_i w_i \le (m+1)(2m+1) = 2m^2 + 3m + 1 < 2(m+1)^2 = D_m$ and $0 < m(m+1) < D_m$, uniqueness of Euclidean division by $D_m$ forces $L_1 = k$ and $\sum_{i=0}^3 \nu_i w_i = m(m+1)$.
\item \emph{Disjointness:} Reducing $\nu_1 m + \nu_2(m+1) + \nu_3(2m+1) = m(m+1)$ modulo $m$ gives $\nu_2 + \nu_3 \equiv 0 \pmod m$. Since $0 \le \nu_2 + \nu_3 \le m + 1$ and $m \ge 2$ (so $2m > m + 1$), either $\nu_2 + \nu_3 = 0$, giving $(\nu_0, \nu_1, \nu_2, \nu_3) = (0, m+1, 0, 0)$ (support $\subseteq \{g_1, g_5\}$), or $\nu_2 + \nu_3 = m$, giving $(\nu_0, \nu_1, \nu_2, \nu_3) = (1, 0, m, 0)$ (support $\subseteq \{g_0, g_2, g_4, g_6\}$).
\end{enumerate}
Thus each of the $m - 1$ strictly increasing elements $b_1(m) < \dots < b_{m-1}(m)$ has $c(b_k(m)) \ge 2$. By~\eqref{eq:rosales}, $\rho(H_8(m)) \ge m - 1$, proving part~(3) of Theorem~\ref{thm:S8}.

Finally, for the inductive gluing $H_{e+1}(m) = 2 H_e(m) + \N d_e(m)$ ($e \ge 8$): at $e = 8$, $d_8(m) = g_1 + g_2 = 2a_m + 2m + 1$ is odd and a sum of two minimal generators of $H_8(m)$. Inductively, if $\msg(H_e(m))$ has size $e$ and $d_e(m)$ is odd and a sum of two minimal generators of $H_e(m)$, then $d_e(m) \notin 2 H_e(m)$ by parity; and if $2x = 2s + k d_e(m)$ for some $x \in \msg(H_e(m))$, $s \in H_e(m)$, and $k \ge 1$, then parity forces $k = 2j \ge 2$, giving $x = s + j d_e(m)$, impossible because $d_e(m)$ is a sum of two minimal generators of $H_e(m)$. Hence $\msg(H_{e+1}(m)) = (2 \cdot \msg(H_e(m))) \cup \{d_e(m)\}$ has exact cardinality $e + 1$, and $d_{e+1}(m) = 2\min(H_e(m) \setminus \{0\}) + d_e(m)$ is again odd and a sum of two minimal generators of $H_{e+1}(m)$. By the gluing theorem~\cite{D76,R97,RGS09}, each step preserves symmetry and satisfies $\rho(H_{e+1}(m)) = \rho(H_e(m)) + 1$. This completes the proof of Theorem~\ref{thm:S8}. \qed

\section{Simultaneous Divergence of All Interior Betti Numbers for $e \ge 8$}\label{sec:allbetti}

Fix an arbitrary field $\kk$ and an integer $m \ge 2$. Write $\mathcal{C} := \{(L, L_1, c_1, c_2) \in \N^4 : 0 \le L_1, c_1, c_2 \le L\}$, define the coordinate-sum map $\sigma : \N^8 \to \mathcal{C}$ by
\[
\sigma(z_0, \dots, z_7) := \Bigl(\sum_{i=0}^7 z_i,\;\; \sum_{i=0}^7 \epsilon_3(i) z_i,\;\; \sum_{i=0}^7 \epsilon_1(i) z_i,\;\; \sum_{i=0}^7 \epsilon_2(i) z_i\Bigr),
\]
and set $\Psi(L, L_1, c_1, c_2) := L a_m + L_1 D_m + c_1 m + c_2(m+1)$, so $\sum_{i=0}^7 z_i g_i = \Psi(\sigma(z))$.

\begin{lemma}[Cone-fiber criterion for $\Delta_h$]\label{lem:conefiber}
The map $\sigma : \N^8 \to \mathcal{C}$ is surjective. Consequently, indexing the divisor complex $\Delta_h$ on $\{0, \dots, 7\}$, for every $h \in H_8(m)$ and every subset $I \subseteq \{0, \dots, 7\}$, writing $\chi_I \in \{0, 1\}^8$ for the indicator vector of $I$ and $z_I := \sigma(\chi_I) = (|I|, L_1(I), c_1(I), c_2(I))$, we have
\[
I \in \Delta_h \iff \exists\, p \in \Psi^{-1}(h) \cap \mathcal{C} \text{ such that } p - z_I \in \mathcal{C}.
\]
\end{lemma}

\begin{proof}
Given $p = (L, L_1, c_1, c_2) \in \mathcal{C}$, define the $L$ Boolean-cube vertices $v^{(j)} := (\mathbf{1}[j > L - c_1],\, \mathbf{1}[j > L - c_2],\, \mathbf{1}[j > L - L_1]) \in \{0, 1\}^3$ ($1 \le j \le L$), where $\mathbf{1}[\cdot] \in \{0, 1\}$ is the predicate indicator, and let $e_v \in \N^8$ denote the standard basis vector indexed by $v \in \{0, 1\}^3$. Their coordinate sums equal $(c_1, c_2, L_1)$, so $\sigma(\sum_{j=1}^L e_{v^{(j)}}) = p$, proving surjectivity. For the equivalence: if $h - \sum_{j \in I} g_j = \sum_{i=0}^7 w_i g_i$ with $w \in \N^8$, then $p := \sigma(w + \chi_I) \in \Psi^{-1}(h) \cap \mathcal{C}$ satisfies $p - z_I = \sigma(w) \in \mathcal{C}$. Conversely, if $p \in \Psi^{-1}(h) \cap \mathcal{C}$ and $p - z_I \in \mathcal{C}$, surjectivity gives $w \in \N^8$ with $\sigma(w) = p - z_I$, so $\sum w_i g_i = \Psi(p - z_I) = h - \sum_{j \in I} g_j \in H_8(m)$.
\end{proof}

We now construct two explicit families of degrees in $H_8(m)$ whose divisor complexes have nonvanishing $\widetilde{H}_1$ and $\widetilde{H}_2$ (Figure~\ref{fig:mayer_vietoris}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.92, >=stealth, font=\footnotesize]

\definecolor{colU1}{RGB}{201,58,52}
\definecolor{colU2}{RGB}{32,110,168}
\definecolor{colInt}{RGB}{42,157,86}

\begin{scope}[shift={(0,0)}]
  \node[font=\scriptsize\bfseries, align=center] at (2.2, 3.55) {$\Delta_{y_1(L_1)}$ ($2 \le L_1 \le m-1$):\\[-1pt]{\normalfont $U_1 \cap U_2 = \{\emptyset, \{0\}, \{4\}\} \cong S^0 \implies \widetilde{H}_1 \cong \Bbbk$}};

  \coordinate (v0) at (1.55, 2.25);
  \coordinate (v4) at (1.55, 0.55);
  \coordinate (v1) at (0.15, 1.40);
  \coordinate (v5) at (0.88, 1.40);
  \coordinate (v2) at (3.65, 2.40);
  \coordinate (v6) at (3.65, 0.40);

  \fill[colU1!18] (v0)--(v1)--(v5)--cycle;
  \fill[colU1!18] (v4)--(v1)--(v5)--cycle;
  \fill[colU2!16] (v0)--(v2)--(v6)--(v4)--cycle;

  \draw[colU1, thick] (v0)--(v1)--(v4)--(v5)--(v0);
  \draw[colU1, thick] (v1)--(v5);
  \draw[colU2, thick] (v0)--(v2)--(v6)--(v4)--(v0);
  \draw[colU2, dashed] (v0)--(v6);
  \draw[colU2, dashed] (v4)--(v2);

  \foreach \pt/\lbl/\pos/\col in {
    v1/{$1$}/{left}/colU1,
    v5/{$5$}/{below}/colU1,
    v2/{$2$}/{right}/colU2,
    v6/{$6$}/{right}/colU2%
  } {
    \filldraw[fill=\col, draw=black, thick] (\pt) circle (2.5pt);
    \node[\pos=2.5pt, font=\scriptsize] at (\pt) {\lbl};
  }
  \filldraw[fill=colInt, draw=black, line width=1pt] (v0) circle (3.5pt);
  \node[above=3pt, font=\scriptsize\bfseries, colInt!80!black] at (v0) {$0$};
  \filldraw[fill=colInt, draw=black, line width=1pt] (v4) circle (3.5pt);
  \node[below=3pt, font=\scriptsize\bfseries, colInt!80!black] at (v4) {$4$};

  \node[font=\scriptsize, colU1!85!black, anchor=east] at (1.15, 2.75) {$U_1$ (cone, apex $1$)};
  \node[font=\scriptsize, colU2!85!black, anchor=west] at (2.40, 2.82) {$U_2$ ($3$-simplex)};
  \node[font=\scriptsize\bfseries, colInt!80!black, align=center] at (1.80, -0.35) {$U_1 \cap U_2 \cong S^0$ (two isolated vertices)};
\end{scope}

\begin{scope}[shift={(7.1,0)}]
  \node[font=\scriptsize\bfseries, align=center] at (2.3, 3.55) {$\Delta_{y_2(L_1)}$ ($3 \le L_1 \le m-1$):\\[-1pt]{\normalfont $U_1 \cap U_2 = C_4(\{0,1,4,5\}) \implies \widetilde{H}_2 \cong \Bbbk$}};

  \coordinate (c0) at (2.3, 2.55);
  \coordinate (c1) at (0.75, 1.40);
  \coordinate (c4) at (2.3, 0.25);
  \coordinate (c5) at (3.85, 1.40);

  \fill[colU1!12] (c0)--(c1)--(c5)--cycle;
  \fill[colU1!12] (c4)--(c1)--(c5)--cycle;

  \draw[colU1, dashed, thick] (c1)--(c5);
  \draw[colU2, dashed, thick] (c0) to[bend left=14] (c4);
  \node[font=\tiny, colU1, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt] at (1.88, 1.62) {in $U_1$ only};
  \node[font=\tiny, colU2, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt] at (2.30, 0.88) {in $U_2$ only};

  \draw[colInt, line width=2.4pt] (c0)--(c1)--(c4)--(c5)--cycle;

  \foreach \pt/\lbl/\pos in {
    c0/{$0$}/{above},
    c1/{$1$}/{left},
    c4/{$4$}/{below},
    c5/{$5$}/{right}%
  } {
    \filldraw[fill=colInt, draw=black, line width=1pt] (\pt) circle (3.5pt);
    \node[\pos=3pt, font=\scriptsize\bfseries, colInt!80!black] at (\pt) {\lbl};
  }

  \node[font=\scriptsize\bfseries, colInt!80!black, align=center] at (2.3, -0.35) {$U_1 \cap U_2 = C_4$ (hollow $4$-cycle)};
\end{scope}

\end{tikzpicture}
\caption{Mayer--Vietoris mechanism proving simultaneous divergence of $b_2(\Bbbk[H_8(m)])$ and $b_3(\Bbbk[H_8(m)])$. Both subcomplexes $U_1$ (cone with apex~$1$) and $U_2$ (cone with apex~$0$) are contractible. \textbf{Left:} For each $y_1(L_1)$ ($2 \le L_1 \le m-1$), the intersection $U_1 \cap U_2$ consists of the two isolated vertices $\{0\}$ and $\{4\}$ ($S^0$), creating a $1$-dimensional loop and yielding $\widetilde{H}_1(\Delta_{y_1(L_1)}; \Bbbk) \cong \Bbbk$. \textbf{Right:} For each $y_2(L_1)$ ($3 \le L_1 \le m-1$), diagonal $\{1,5\}$ belongs only to $U_1$ (since $|I \cap \{1,3,5,7\}| \le 1$ in $U_2$) and diagonal $\{0,4\}$ belongs only to $U_2$ (since $|I \cap \{0,4\}| \le 1$ in $U_1$), leaving the hollow $4$-cycle $C_4$ as $U_1 \cap U_2$, which creates a $2$-dimensional cavity and yields $\widetilde{H}_2(\Delta_{y_2(L_1)}; \Bbbk) \cong \Bbbk$.}
\label{fig:mayer_vietoris}
\end{figure}

\begin{lemma}[{Lower bound $b_2(\kk[H_8(m)]) \ge m - 2$}]\label{lem:b2}
For every $m \ge 3$ and every integer $L_1 \in \{2, 3, \dots, m - 1\}$, the element
\[
y_1(L_1) := (m + 2) a_m + L_1 D_m + m(m+1) \in H_8(m)
\]
satisfies $\beta_{2, y_1(L_1)}(\kk[H_8(m)]) = 1$. Hence $b_2(\kk[H_8(m)]) \ge m - 2$ for all $m \ge 2$.
\end{lemma}

\begin{proof}
For $m = 2$ the bound $b_2 \ge 0$ is trivial; assume $m \ge 3$ and fix $2 \le L_1 \le m - 1$. Let $p = (L', L_1', c_1', c_2') \in \Psi^{-1}(y_1(L_1)) \cap \mathcal{C}$ and $u' := c_1' m + c_2'(m+1) \in [0, L'(2m+1)]$.
Since $L_1 D_m + m(m+1) \le (m-1)D_m + m(m+1) < m D_m + m(m+1) = a_m$, we have $y_1(L_1) < (m+3)a_m$, forcing $L' \le m + 2$. Conversely,
\[
y_1(L_1) - (m+1) g_7 = (L_1 - 1) D_m - (m+1) \ge D_m - (m+1) = 2(m+1)^2 - (m+1) > 0,
\]
forcing $L' \ge m + 2$, so $L' = m + 2$. Then $L_1' D_m + u' = L_1 D_m + m(m+1)$. If $L_1' \ge L_1 + 1$, then $u' \le m(m+1) - D_m < 0$; if $L_1' \le L_1 - 1$, then $u' \ge D_m + m(m+1) = 3m^2 + 5m + 2 > 2m^2 + 5m + 2 = (m+2)(2m+1)$, impossible. Hence $L_1' = L_1$ and $c_1' m + c_2'(m+1) = m(m+1)$. Reducing modulo $m + 1$ gives $(m+1) \mid c_1' \in [0, m+2]$, so $c_1' \in \{0, m+1\}$, yielding exactly two points in $\Psi^{-1}(y_1(L_1)) \cap \mathcal{C}$:
\[
p_0 = (m + 2,\; L_1,\; 0,\; m), \qquad p_1 = (m + 2,\; L_1,\; m + 1,\; 0).
\]
By Lemma~\ref{lem:conefiber}, $\Delta_{y_1(L_1)} = U_1 \cup U_2$, where:
\begin{itemize}
\item $p_0 - z_I \in \mathcal{C}$ requires $c_1(I) = 0$, i.e., $I \subseteq \{0, 2, 4, 6\}$. Conversely, every such $I$ has $|I| \le 4 < m + 2$, $L_1(I) \le 2 \le L_1$, $|I| - L_1(I) \le 2 < 3 \le (m+2) - L_1$, $c_2(I) \le 2 < m$, and $|I| - c_2(I) \le 2 = (m+2) - m$, so $p_0 - z_I \in \mathcal{C}$. Thus $U_2 = 2^{\{0, 2, 4, 6\}}$ (a $3$-simplex).
\item $p_1 - z_I \in \mathcal{C}$ requires $c_2(I) = 0$ ($I \subseteq \{0, 1, 4, 5\}$) and $(m+1) - c_1(I) \le (m+2) - |I|$, i.e., $|I \cap \{0, 4\}| \le 1$, so $I \subseteq \{0, 1, 5\}$ or $I \subseteq \{1, 4, 5\}$. Every such $I$ has $|I| \le 3$, $L_1(I) \le 2 \le L_1$, $|I| - L_1(I) \le 2 < (m+2) - L_1$, and $c_1(I) \le 2 < m + 1$, so $U_1 = 2^{\{0, 1, 5\}} \cup 2^{\{1, 4, 5\}}$.
\end{itemize}
Both $U_1$ (a cone with apex $1$) and $U_2$ (a cone with apex $0$) are contractible, while $U_1 \cap U_2 = \{\emptyset, \{0\}, \{4\}\} \cong S^0$. The reduced Mayer--Vietoris exact sequence for $\Delta_{y_1(L_1)} = U_1 \cup U_2$ gives
\[
\widetilde{H}_1(\Delta_{y_1(L_1)}; \kk) \cong \widetilde{H}_0(U_1 \cap U_2; \kk) \cong \kk.
\]
By~\eqref{eq:cmbh}, $\beta_{2, y_1(L_1)}(\kk[H_8(m)]) = 1$. Summing over the $m - 2$ strictly increasing elements $y_1(2) < \dots < y_1(m-1)$ gives $b_2(\kk[H_8(m)]) \ge m - 2$.
\end{proof}

\begin{lemma}[{Lower bound $b_3(\kk[H_8(m)]) \ge m - 3$}]\label{lem:b3}
For every $m \ge 4$ and every integer $L_1 \in \{3, 4, \dots, m - 1\}$, the element
\[
y_2(L_1) := y_1(L_1) + g_1 = (m + 3) a_m + L_1 D_m + m(m+2) \in H_8(m)
\]
satisfies $\beta_{3, y_2(L_1)}(\kk[H_8(m)]) = 1$. Hence $b_3(\kk[H_8(m)]) \ge m - 3$ for all $m \ge 2$.
\end{lemma}

\begin{proof}
For $m \in \{2, 3\}$ the bound $b_3 \ge m - 3$ is trivial; assume $m \ge 4$ and fix $3 \le L_1 \le m - 1$. Let $p = (L', L_1', c_1', c_2') \in \Psi^{-1}(y_2(L_1)) \cap \mathcal{C}$ and $u' := c_1' m + c_2'(m+1)$.
Since $L_1 D_m + m(m+2) \le (m-1)D_m + m(m+2) = a_m - (2m^2 + 3m + 2) < a_m$, we have $L' \le m + 3$. Conversely,
\[
y_2(L_1) - (m+2) g_7 = (L_1 - 2) D_m - 2(m+1) \ge D_m - 2(m+1) = 2m(m+1) > 0,
\]
forcing $L' = m + 3$. Then $L_1' D_m + u' = L_1 D_m + m(m+2)$. If $L_1' \ge L_1 + 1$, then $u' \le m(m+2) - D_m < 0$; if $L_1' \le L_1 - 1$, then $u' \ge D_m + m(m+2) = 3m^2 + 6m + 2 > 2m^2 + 7m + 3 = (m+3)(2m+1)$ (difference $m^2 - m - 1 \ge 11 > 0$ for $m \ge 4$), impossible. Hence $L_1' = L_1$ and $c_1' m + c_2'(m+1) = m + m(m+1)$. Reducing modulo $m + 1$ gives $c_1' \equiv 1 \pmod{m+1}$ with $0 \le c_1' \le m + 3$, yielding exactly two points in $\Psi^{-1}(y_2(L_1)) \cap \mathcal{C}$:
\[
q_0 = (m + 3,\; L_1,\; 1,\; m), \qquad q_1 = (m + 3,\; L_1,\; m + 2,\; 0).
\]
By Lemma~\ref{lem:conefiber}, $\Delta_{y_2(L_1)} = U_1 \cup U_2$, where:
\begin{itemize}
\item $q_0 - z_I \in \mathcal{C}$ requires $c_1(I) \le 1$, i.e., $|I \cap \{1, 3, 5, 7\}| \le 1$, so $I \subseteq \{0, 2, 4, 6\} \cup \{j\}$ for some $j \in \{1, 3, 5, 7\}$. Every such $I$ satisfies $|I| \le 5 < m + 3$, $L_1(I) \le 3 \le L_1$, $|I| - L_1(I) \le 3 < 4 \le (m+3) - L_1$, $c_1(I) \le 1$, $|I| - c_1(I) \le 4 < m + 2$, $c_2(I) \le 3 < m$ (as $m \ge 4$), and $|I| - c_2(I) \le 3 = (m+3) - m$. Thus $U_2 = \bigcup_{j \in \{1, 3, 5, 7\}} 2^{\{0, 2, 4, 6, j\}}$.
\item $q_1 - z_I \in \mathcal{C}$ requires $c_2(I) = 0$ ($I \subseteq \{0, 1, 4, 5\}$) and $|I \cap \{0, 4\}| \le 1$, with all remaining bounds automatic for $m \ge 4$ and $3 \le L_1 \le m - 1$. Thus $U_1 = 2^{\{0, 1, 5\}} \cup 2^{\{1, 4, 5\}}$.
\end{itemize}
Again $U_1$ (cone with apex $1$) and $U_2$ (cone with apex $0$) are contractible. A subset $I$ lies in $U_1 \cap U_2$ iff $I \subseteq \{0, 1, 4, 5\}$, $|I \cap \{0, 4\}| \le 1$, and $|I \cap \{1, 5\}| \le 1$---precisely the $4$-cycle $C_4$ with vertices $\{0, 1, 4, 5\}$ and edges $\{0, 1\}, \{1, 4\}, \{4, 5\}, \{5, 0\}$. By reduced Mayer--Vietoris,
\[
\widetilde{H}_2(\Delta_{y_2(L_1)}; \kk) \cong \widetilde{H}_1(C_4; \kk) \cong \kk,
\]
so $\beta_{3, y_2(L_1)}(\kk[H_8(m)]) = 1$ by~\eqref{eq:cmbh}. Summing over $y_2(3) < \dots < y_2(m-1)$ gives $b_3(\kk[H_8(m)]) \ge m - 3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:allbetti}]
By Theorem~\ref{thm:S8} and Kunz's theorem~\cite{K70}, $\kk[H_8(m)]$ is a $1$-dimensional Gorenstein domain of codimension $7$ over $\kk$, so $b_0 = b_7 = 1$ and $b_i = b_{7-i}$ for $0 \le i \le 7$. Together with Theorem~\ref{thm:S8}(3) ($b_1 = \rho \ge m - 1$) and Lemmas~\ref{lem:b2} and~\ref{lem:b3}, this establishes~(1).

For~(2), at each gluing step $H_{e+1}(m) = 2 H_e(m) + \N d_e(m)$, let $M_e \in R = \kk[x_0, \dots, x_{e-1}]$ be a monomial of degree $d_e(m)$ in $H_e(m)$ (so $\deg(M_e) \ge 2$ in the standard polynomial grading, as $d_e(m) \notin \{0\} \cup \msg(H_e(m))$). By Section~\ref{sec:prelim}, the defining ideal of $\kk[H_{e+1}(m)]$ in $R' = R[z]$ is $I_{H_{e+1}(m)} = I_{H_e(m)} R' + (z^2 - M_e)$. Since $\kk[H_e(m)][z] \cong R'/I_{H_e(m)} R'$ is a domain and $z^2 - M_e$ is monic in $z$, $z^2 - M_e$ is a nonzerodivisor on $\kk[H_e(m)][z]$. Therefore, if $\mathbb{F}_\bullet$ is a minimal graded free $R$-resolution of $\kk[H_e(m)]$, the tensor product $\mathbb{F}_\bullet \otimes_R (0 \to R' \xrightarrow{\,z^2 - M_e\,} R' \to 0)$ is a graded free $R'$-resolution of $\kk[H_{e+1}(m)]$ (see also~\cite{GS19}). It is minimal because all differential entries of $\mathbb{F}_\bullet$ lie in $\mathfrak{m}_R \subset \mathfrak{m}_{R'}$ and $z^2 - M_e \in \mathfrak{m}_{R'}$. Hence $b_i(\kk[H_{e+1}(m)]) = b_i(\kk[H_e(m)]) + b_{i-1}(\kk[H_e(m)])$, and induction on $e - 8 \ge 0$ gives the binomial convolution formula in~(2).

Finally, given $e \ge 8$ and $1 \le i \le e - 2$, the integer interval $[i - (e - 8),\, i]$ has left endpoint $i - e + 8 \le 6$ and right endpoint $i \ge 1$, so it contains some $k = i - j_0 \in \{1, 2, 3, 4, 5, 6\}$ with $0 \le j_0 \le e - 8$. By part~(1) and Gorenstein symmetry, $b_k(\kk[H_8(m)]) \ge m - 3$, so $b_i(\kk[H_e(m)]) \ge \binom{e-8}{j_0} b_k(\kk[H_8(m)]) \ge m - 3 \to \infty$, while $b_0 = b_{e-1} = 1$. Since every symmetric numerical semigroup is almost symmetric and nearly Gorenstein, this refutes both Stamate's Problem~22 and the Moscariello--Sammartano Uniform Boundedness Problem~24 in every interior degree $1 \le i \le e - 2$ for all $e \ge 8$.
\end{proof}

\section{Quadratic Uniform Boundedness in Embedding Dimension $5$}\label{sec:e5quad}

Throughout Sections~\ref{sec:e5quad}, \ref{sec:S5_60}, and~\ref{sec:S5_41}, let $S = \langle n_1, n_2, n_3, n_4, n_5 \rangle$ be any numerical semigroup of embedding dimension $5$ and Cohen--Macaulay type $t = t(S) = |\PF(S)| \ge 1$.

\subsection{Pure-$5$ and non-redundant support-partition accounting}
For each $i \in \{1, \dots, 5\}$, let $\alpha_i := \min\{k \in \Z_{\ge 1} : k n_i \in \langle n_j : j \ne i \rangle\}$ and put $P := \{\alpha_1 n_1, \dots, \alpha_5 n_5\} \subseteq \Betti(S)$. Let $\mathcal{P}_{2,3}$ be the set of $10$ unordered $(2, 3)$ partitions $\sigma = (A, A^c)$ of $\{1, \dots, 5\}$ ($|A| = 2$), and let $\mathcal{P}_{2,2}$ be the set of $15$ unordered $(2, 2)$ partitions $\pi = (A, B)$ of $4$-element subsets of $\{1, \dots, 5\}$ ($|A| = |B| = 2$, $A \cap B = \emptyset$).

For each $\sigma = (A, A^c) \in \mathcal{P}_{2,3}$, let $\mathcal{N}_\sigma \subseteq \Betti(S)$ be the set of Betti elements admitting factorizations of full support $A$ and full support $A^c$ in distinct connected components of $\nabla_h$. For each $\pi = (A, B) \in \mathcal{P}_{2,2}$ omitting $m_\pi \in \{1, \dots, 5\} \setminus (A \cup B)$, let $\mathcal{M}_\pi \subseteq \Betti(S)$ be the set of Betti elements admitting factorizations of full support $A$ and full support $B$ in distinct components of $\nabla_h$, and define the \emph{non-redundant} $(2, 2)$ Betti set
\[
\Mcirc_{(A, B)} := \mathcal{M}_{(A, B)} \setminus \bigl(\mathcal{N}_{(A,\, B \cup \{m_\pi\})} \cup \mathcal{N}_{(B,\, A \cup \{m_\pi\})}\bigr).
\]

\begin{lemma}[Pure-$5$ Betti accounting]\label{lem:pure5}
For every $5$-generated numerical semigroup $S$,
\[
\rho(S) \le 5 + \sum_{\pi \in \mathcal{P}_{2,2}} |\Mcirc_\pi| + \sum_{\sigma \in \mathcal{P}_{2,3}} |\mathcal{N}_\sigma|.
\]
\end{lemma}

\begin{proof}
Consider any $h \in \Betti(S)$.
\begin{itemize}
\item If $h \in P$, let $s(h) \ge 1$ be the number of components of $\nabla_h$ whose union of supports is a singleton $\{i\}$ (each $i \in \{1, \dots, 5\}$ forms a singleton component of $\nabla_h$ iff $h = \alpha_i n_i$ by minimality of $\alpha_i$, so $\sum_{h \in P} s(h) = 5$), and let $p(h) \ge 0$ be the number of components of $\nabla_h$ whose support union has size at least $2$. Since distinct components have disjoint support unions inside $\{1, \dots, 5\}$, we have $s(h) + 2p(h) \le 5$. If $p(h) \le 1$, then $c(h) - 1 = s(h) + p(h) - 1 \le s(h)$. If $p(h) = 2$, then $s(h) = 1$, $c(h) - 1 = 2 = s(h) + 1$, and up to relabeling the three components have support unions $\{5\}$, $\{1, 2\}$, and $\{3, 4\}$; hence $h$ admits no full-support $\{1, 2, 5\}$- or $\{3, 4, 5\}$-factorization (which would connect $\{5\}$ to $\{1, 2\}$ or $\{3, 4\}$), so $h \in \Mcirc_{(\{1,2\},\{3,4\})}$.
\item If $h \notin P$, every component $C$ of $\nabla_h$ contains a factorization of support size at least $2$: if $a e_i \in C$, then $h \notin P$ and $c(h) \ge 2$ force $a > \alpha_i$, so replacing $\alpha_i n_i$ by a factorization outside $\{i\}$ yields a factorization in $C$ of support size $\ge 2$. Since $2c(h) \le 5$, we have $c(h) = 2$, $c(h) - 1 = 1$, and the two components have support-union sizes either $(2, 2)$ or $(2, 3)$: if $h$ admits full-support $(2, 3)$ factorizations in its two components then $h \in \mathcal{N}_\sigma$ for some $\sigma$; otherwise each component contains a support-size-$2$ factorization (if a component has support union $\{3, 4, 5\}$ with no full-support $\{3, 4, 5\}$-factorization, it still contains a support-size-$2$ factorization), placing $h \in \Mcirc_\pi$ for some $\pi$.
\end{itemize}
Summing $c(h) - 1$ over all $h \in \Betti(S)$ via~\eqref{eq:rosales} yields the stated inequality.
\end{proof}

\subsection{Shared mixed-union order machinery}
Without loss of generality, fix an ordered $(2, 2)$ partition $\pi = (\{1, 2\}, \{3, 4\})$ (whose second block combines with the omitted generator $5$ to form the adjacent $(2, 3)$ partition $\sigma = (\{1, 2\}, \{3, 4, 5\})$), and define the \emph{mixed disjoint union}
\[
\mathcal{U}_{(\{1,2\},\{3,4\})} := \Mcirc_{(\{1,2\},\{3,4\})} \sqcup \mathcal{N}_{(\{1,2\},\{3,4,5\})}
\]
(disjoint by definition of $\Mcirc$). For each $h \in \mathcal{U}_{(\{1,2\},\{3,4\})}$, let $h = a_h n_1 + b_h n_2$ ($a_h, b_h \ge 1$) be the unique factorization of $h$ with \emph{$a_h \ge 1$ minimal among all support-$\{1, 2\}$ factorizations of $h$}, and choose any factorization $h = c_h n_3 + d_h n_4 + e_h n_5$ in a distinct component of $\nabla_h$ with $c_h, d_h \ge 1$ and $e_h = 0$ if $h \in \Mcirc_\pi$, $e_h \ge 1$ if $h \in \mathcal{N}_\sigma$.

Notice that $\{(a_h, b_h) : h \in \mathcal{U}_\pi\}$ is a strict antichain in $\Z_{\ge 1}^2$: if $a_h \le a_{h'}$ and $b_h \le b_{h'}$ for distinct $h, h' \in \mathcal{U}_\pi$, then $h' = (a_{h'} - a_h)n_1 + (b_{h'} - b_h)n_2 + c_h n_3 + d_h n_4 + e_h n_5$ connects the $\{1, 2\}$-component of $\nabla_{h'}$ to $\{3, 4\}$, contradiction (regardless of whether $h, h'$ lie in $\Mcirc_\pi$ or $\mathcal{N}_\sigma$).

Furthermore, for every $h \in \mathcal{U}_\pi$ and every cross-pair $(\alpha, \beta) \in \{1, 2\} \times \{3, 4\}$, we have $h - n_\alpha - n_\beta \notin S$ (else adding $n_\alpha + n_\beta$ bridges the two components of $\nabla_h$). Hence there exist four pseudo-Frobenius numbers $f_u(h), f_p(h), f_q(h), f_v(h) \in \PF(S)$ (not necessarily distinct) such that
\[
f_u(h) - h + n_1 + n_3 \in S,\quad f_p(h) - h + n_1 + n_4 \in S,\quad f_q(h) - h + n_2 + n_3 \in S,\quad f_v(h) - h + n_2 + n_4 \in S.
\]
Suppose $h_1, \dots, h_N \in \mathcal{U}_\pi$ are $N$ distinct elements ordered strictly by decreasing $a$:
\[
a_1 > a_2 > \dots > a_N \ge 1, \qquad 1 \le b_1 < b_2 < \dots < b_N
\]
(with \emph{no} ordering assumption on $c_k, d_k, e_k$). Whenever $h_1, \dots, h_N$ share a common $f_u \in \PF(S)$, pick any factorization $u^{(k)} \in Z(f_u - h_k + n_1 + n_3)$ for each $k$; since $h_k - n_1, h_k - n_3 \in S$ and $f_u \notin S$, we have $u_1^{(k)} = u_3^{(k)} = 0$. Write $U_k := u_5^{(k)} \ge 0$, giving two exact representations of $f_u$:
\begin{align*}
f_u^{\mathrm{A}}(k) &= (a_k - 1)n_1 + (b_k + u_2^{(k)})n_2 - n_3 + u_4^{(k)} n_4 + U_k n_5,\\
f_u^{\mathrm{B}}(k) &= -n_1 + u_2^{(k)} n_2 + (c_k - 1)n_3 + (d_k + u_4^{(k)})n_4 + (e_k + U_k)n_5.
\end{align*}
Similarly, whenever $f_p, f_q, f_v \in \PF(S)$ are shared on $h_1, \dots, h_N$, pick factorizations $p^{(k)} \in Z(f_p - h_k + n_1 + n_4)$ ($p_1^{(k)} = p_4^{(k)} = 0$, $P_k := p_5^{(k)}$), $q^{(k)} \in Z(f_q - h_k + n_2 + n_3)$ ($q_2^{(k)} = q_3^{(k)} = 0$, $Q_k := q_5^{(k)}$), and $v^{(k)} \in Z(f_v - h_k + n_2 + n_4)$ ($v_2^{(k)} = v_4^{(k)} = 0$, $V_k := v_5^{(k)}$), with analogous A- and B-forms.

\begin{lemma}[Ordering-free step bounds]\label{lem:stepbounds}
For every $1 \le i < j \le N$, whenever the corresponding pseudo-Frobenius element is shared on $h_1, \dots, h_N$, we have
\[
u_2^{(i)},\; p_2^{(i)} < b_j - b_i \qquad \text{and} \qquad q_1^{(j)},\; v_1^{(j)} < a_i - a_j.
\]
\end{lemma}

\begin{proof}
Set $\Delta_{ij} := (a_i - a_j)n_1 - (b_j - b_i)n_2 - (c_i - c_j)n_3 - (d_i - d_j)n_4 - (e_i - e_j)n_5 = (h_i - h_j) - (h_i - h_j) = 0$. Adding $\Delta_{ij}$ to $f_u^{\mathrm{B}}(i)$ cancels $c_i, d_i, e_i$ identically (regardless of whether $e_i, e_j$ are $0$ or $\ge 1$):
\[
f_u = (a_i - a_j - 1)n_1 + \bigl(u_2^{(i)} - (b_j - b_i)\bigr)n_2 + (c_j - 1)n_3 + (d_j + u_4^{(i)})n_4 + (e_j + U_i)n_5 \notin S.
\]
Since $a_i > a_j$, $c_j, d_j \ge 1$, and $e_j \ge 0$, every coefficient except that of $n_2$ is nonnegative, forcing $u_2^{(i)} < b_j - b_i$. The bound $p_2^{(i)} < b_j - b_i$ follows identically from $f_p^{\mathrm{B}}(i) + \Delta_{ij} \notin S$, and $q_1^{(j)}, v_1^{(j)} < a_i - a_j$ follow symmetrically by subtracting $\Delta_{ij}$ from $f_q^{\mathrm{B}}(j)$ and $f_v^{\mathrm{B}}(j)$.
\end{proof}

\begin{lemma}[Strict antitonicity on $\mathcal{U}_\pi$]\label{lem:antitone}
\leavevmode
\begin{enumerate}
\item For every $1 \le i < j \le N - 1$, if $f_u$ is shared then $U_i \ne U_j$ and $U_i < U_j \iff u_4^{(i)} > u_4^{(j)}$; if $f_p$ is shared then $P_i \ne P_j$ and $P_i < P_j \iff p_3^{(i)} > p_3^{(j)}$.
\item For every $2 \le j < k \le N$, if $f_q$ is shared then $Q_j \ne Q_k$ and $Q_j < Q_k \iff q_4^{(j)} > q_4^{(k)}$; if $f_v$ is shared then $V_j \ne V_k$ and $V_j < V_k \iff v_3^{(j)} > v_3^{(k)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), fix $1 \le i < j \le N - 1$ (so $j + 1 \le N$ exists). Equating $f_u^{\mathrm{A}}(i) = f_u^{\mathrm{A}}(j)$ cancels $f_u$ and gives
\[
(a_i - a_j)n_1 + (u_4^{(i)} - u_4^{(j)})n_4 + (U_i - U_j)n_5 = M n_2, \qquad M := (b_j + u_2^{(j)}) - (b_i + u_2^{(i)}).
\]
By Lemma~\ref{lem:stepbounds} on $(i, j)$ and $(j, j+1)$, we have $1 \le M < b_{j+1}$, while $1 \le a_i - a_j < a_i$.
\begin{itemize}
\item If $u_4^{(i)} \ge u_4^{(j)}$ and $U_i \ge U_j$ with at least one strict, substituting $M n_2$ into $h_{j+1} = a_{j+1} n_1 + b_{j+1} n_2$ produces $h_{j+1} = (a_{j+1} + a_i - a_j)n_1 + (b_{j+1} - M)n_2 + (u_4^{(i)} - u_4^{(j)})n_4 + (U_i - U_j)n_5$. If $h_{j+1} \in \mathcal{N}_\sigma$, this bridges $\{1, 2\}$ to $\{3, 4, 5\}$; if $h_{j+1} \in \Mcirc_\pi$, it either bridges $\{1, 2\}$ to $n_4$ (when $u_4^{(i)} > u_4^{(j)}$) or yields a full-support $\{1, 2, 5\}$-factorization of $h_{j+1}$ (contradicting $h_{j+1} \in \Mcirc_\pi$, including the three-component case $h_{j+1} = \alpha_5 n_5 \in P$).
\item Symmetrically, if $u_4^{(i)} \le u_4^{(j)}$ and $U_i \le U_j$ with at least one strict, substituting $(a_i - a_j)n_1$ into $h_i$ gives the same contradiction at $h_i$.
\item If $u_4^{(i)} = u_4^{(j)}$ and $U_i = U_j$, then $(a_i - a_j)n_1 = M n_2$ gives $h_i = a_j n_1 + (b_i + M)n_2$, a support-$\{1, 2\}$ factorization of $h_i$ with $1 \le a_j < a_i$, contradicting the minimality of $a_i$.
\end{itemize}
The proof for $p$ is identical ($n_3 \leftrightarrow n_4$). For part~(2), equating $f_q^{\mathrm{A}}(j) = f_q^{\mathrm{A}}(k)$ ($2 \le j < k \le N$) yields
\[
A n_1 + (q_4^{(j)} - q_4^{(k)})n_4 + (Q_j - Q_k)n_5 = (b_k - b_j) n_2, \qquad A := (a_j + q_1^{(j)}) - (a_k + q_1^{(k)}),
\]
with $1 \le A < a_{j-1}$ (using $j - 1 \ge 1$ and Lemma~\ref{lem:stepbounds} on $(j, k)$ and $(j-1, j)$) and $1 \le b_k - b_j < b_k$. The two same-sign strict cases substitute $(b_k - b_j) n_2$ into $h_k$ or $A n_1$ into $h_{j-1}$ just as above; in the equality case ($q_4^{(j)} = q_4^{(k)}$ and $Q_j = Q_k$), substituting $A n_1 = (b_k - b_j) n_2$ into $h_{j-1}$ gives $h_{j-1} = (a_{j-1} - A)n_1 + (b_{j-1} + b_k - b_j)n_2$ with $1 \le a_{j-1} - A < a_{j-1}$, contradicting the minimality of $a_{j-1}$ among support-$\{1, 2\}$ factorizations of $h_{j-1}$. The proof for $v$ is identical ($n_3 \leftrightarrow n_4$).
\end{proof}

\begin{lemma}[Four pure A-form order rules]\label{lem:order_rules}
Whenever the relevant pseudo-Frobenius elements are shared on $h_1, \dots, h_N \in \mathcal{U}_\pi$, the following strict inequalities hold:
\begin{enumerate}[leftmargin=*, align=left]
\item[\textup{(A-Bwd)}] For all $1 \le r \le i < j \le N - 1$: $U_i > U_j \implies P_r, V_r < U_i$, and $P_i > P_j \implies U_r, Q_r < P_i$.
\item[\textup{(A-Fwd)}] For all $1 \le i < j < k \le N$ (with $j \le N - 1$): $U_i < U_j \implies P_k, V_k < U_j$, and $P_i < P_j \implies U_k, Q_k < P_j$.
\item[\textup{(A-Rev-Fwd)}] For all $2 \le j < k \le r \le N$: $Q_j < Q_k \implies V_r, P_r < Q_k$, and $V_j < V_k \implies Q_r, U_r < V_k$.
\item[\textup{(A-Rev-Bwd)}] For all $1 \le r < j < k \le N$ (with $j \ge 2$): $Q_j > Q_k \implies V_r, P_r < Q_j$, and $V_j > V_k \implies Q_r, U_r < V_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each implication follows from a single three-term A-form identity of the shape $f_X^{\mathrm{A}}(r) + f_Y^{\mathrm{A}}(u) - f_Y^{\mathrm{A}}(v) = f_X \notin S$ (with $u \ne v$), in which $f_Y$ cancels identically (so no cross-$f$ equality is needed). We write out two representative identities; all others are obtained by $n_3 \leftrightarrow n_4$ or $(n_1, a) \leftrightarrow (n_2, b)$ symmetry.
\begin{itemize}
\item For \textup{(A-Bwd)} ($P_i > P_j \implies U_r < P_i$, $1 \le r \le i < j \le N - 1$):
\begin{align*}
f_u^{\mathrm{A}}(r) + f_p^{\mathrm{A}}(j) - f_p^{\mathrm{A}}(i) &= \bigl((a_r - a_i) + (a_j - 1)\bigr)n_1 + \bigl(b_r + u_2^{(r)} + p_2^{(j)} + (b_j - b_i - p_2^{(i)})\bigr)n_2 \\
&\quad + (p_3^{(j)} - p_3^{(i)} - 1)n_3 + u_4^{(r)} n_4 + (U_r + P_j - P_i)n_5 = f_u \notin S.
\end{align*}
By $r \le i$, Lemma~\ref{lem:stepbounds} ($b_j - b_i > p_2^{(i)}$), and Lemma~\ref{lem:antitone}(1) ($P_i > P_j \implies p_3^{(j)} > p_3^{(i)}$), the first four coordinates are nonnegative, forcing $U_r + P_j < P_i$ and hence $U_r < P_i$. Replacing $f_u^{\mathrm{A}}(r)$ by $f_q^{\mathrm{A}}(r)$ gives $(a_r - a_i + a_j + q_1^{(r)})n_1 + (b_r - 1 + p_2^{(j)} + b_j - b_i - p_2^{(i)})n_2 + (p_3^{(j)} - p_3^{(i)} - 1)n_3 + q_4^{(r)} n_4 + (Q_r + P_j - P_i)n_5 = f_q \notin S$, forcing $Q_r < P_i$.
\item For \textup{(A-Fwd)} ($P_i < P_j \implies U_k < P_j$, $1 \le i < j < k \le N$):
\begin{align*}
f_u^{\mathrm{A}}(k) + f_p^{\mathrm{A}}(i) - f_p^{\mathrm{A}}(j) &= \bigl((a_i - a_j) + (a_k - 1)\bigr)n_1 + \bigl(b_i + u_2^{(k)} + p_2^{(i)} + (b_k - b_j - p_2^{(j)})\bigr)n_2 \\
&\quad + (p_3^{(i)} - p_3^{(j)} - 1)n_3 + u_4^{(k)} n_4 + (U_k + P_i - P_j)n_5 = f_u \notin S.
\end{align*}
By $i < j$, Lemma~\ref{lem:stepbounds} ($b_k - b_j > p_2^{(j)}$), and Lemma~\ref{lem:antitone}(1) ($P_i < P_j \implies p_3^{(i)} > p_3^{(j)}$), the first four coordinates are nonnegative, forcing $U_k + P_i < P_j$ and hence $U_k < P_j$; replacing $f_u^{\mathrm{A}}(k)$ by $f_q^{\mathrm{A}}(k)$ gives $Q_k < P_j$.
\end{itemize}
For \textup{(A-Rev-Fwd)} and \textup{(A-Rev-Bwd)}, evaluate $f_X^{\mathrm{A}}(r) + f_q^{\mathrm{A}}(j) - f_q^{\mathrm{A}}(k)$ (using $q_1^{(k)}, v_1^{(k)} < a_j - a_k$) and $f_X^{\mathrm{A}}(r) + f_q^{\mathrm{A}}(k) - f_q^{\mathrm{A}}(j)$ (using $q_1^{(j)}, v_1^{(j)} < a_r - a_j$) for $X \in \{v, p\}$, together with their $n_3 \leftrightarrow n_4$ mirrors, by Lemma~\ref{lem:stepbounds} and Lemma~\ref{lem:antitone}(2).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:e5quad} and Corollary~\ref{cor:e5cor}}

\begin{proposition}[Mixed-union quadratic bound]\label{prop:U5t2}
For every $5$-generated numerical semigroup $S$ of type $t = t(S) \ge 1$ and every mixed disjoint union $\mathcal{U}_\pi$, we have $|\mathcal{U}_\pi| \le 5\, t^2$.
\end{proposition}

\begin{proof}
Assume for contradiction that $|\mathcal{U}_\pi| \ge 5\, t^2 + 1$. By the pigeonhole principle over the $t^2$ pairs $(f_u, f_p) \in \PF(S)^2$, there exist $N = 6$ distinct elements $h_1, \dots, h_6 \in \mathcal{U}_\pi$ sharing one fixed pair $(f_u, f_p) \in \PF(S)^2$. Order them by $a_1 > \dots > a_6 \ge 1$. Lemma~\ref{lem:order_rules} \textup{(A-Bwd)} and \textup{(A-Fwd)} apply on $\{1, 2, 3, 4, 5\}$ and yield two immediate consequences:
\begin{itemize}
\item \emph{No co-drop ($1 \le i < j \le 5$):} $U_i > U_j$ and $P_i > P_j$ cannot both hold, else \textup{(A-Bwd)} at $r = i$ gives $P_i < U_i$ and $U_i < P_i$.
\item \emph{Rise forces future rise ($1 \le i < j < k < \ell \le 5$):} If $U_i < U_j$, then \textup{(A-Fwd)} on $(i, j, k)$ gives $P_k < U_j$, forcing $P_k < P_\ell$ (else $P_k > P_\ell$ gives $U_j < P_k$ by \textup{(A-Bwd)} on $(j, k, \ell)$). Symmetrically, $P_i < P_j \implies U_k < U_\ell$.
\end{itemize}
We now derive a contradiction in six lines:
\begin{enumerate}
\item By no co-drop on $(1, 2)$, swapping $n_3 \leftrightarrow n_4$ (which swaps $(f_u, u, U) \leftrightarrow (f_p, p, P)$) if needed, assume without loss of generality that $U_1 < U_2$.
\item By rise-forces-future-rise on $(1, 2, 3, 4)$ and $(1, 2, 4, 5)$, we have $P_3 < P_4 < P_5$.
\item By \textup{(A-Fwd)} on $(1, 2, 4)$ ($U_1 < U_2$) and $(3, 4, 5)$ ($P_3 < P_4$), we obtain $U_5 < P_4 < U_2$, so $U_2 > U_5$.
\item By \textup{(A-Bwd)} on $(2, 2, 5)$ ($U_2 > U_5$), we have $P_2 < U_2$, hence $P_2 < P_3$ (else $P_2 > P_3$ gives $U_2 < P_2$ by \textup{(A-Bwd)} on $(2, 2, 3)$).
\item By \textup{(A-Fwd)} on $(2, 3, 4)$ ($P_2 < P_3$), we obtain $U_4 < P_3 < P_4 < P_5$.
\item Hence $U_1 > U_4$ (else $U_1 < U_4$ gives $P_5 < U_4$ by \textup{(A-Fwd)} on $(1, 4, 5)$). By \textup{(A-Bwd)} on $(1, 1, 4)$, $P_1 < U_1$, so $P_1 < P_2$ (else \textup{(A-Bwd)} on $(1, 1, 2)$ gives $U_1 < P_1$). Finally, rise-forces-future-rise on $(1, 2, 3, 4)$ ($P_1 < P_2$) yields $U_3 < U_4$, whence \textup{(A-Fwd)} on $(3, 4, 5)$ gives $P_5 < U_4$, contradicting line~(5). \qedhere
\end{enumerate}
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.90, >=stealth, font=\footnotesize]

\definecolor{adjC}{RGB}{32,110,168}
\definecolor{diagC}{RGB}{198,82,36}
\definecolor{unmC}{RGB}{42,157,86}

\begin{scope}[shift={(0,0)}]
  \node[font=\scriptsize\bfseries, align=center] at (0, 2.22) {5 \texttt{adj\,|\,adj} Buckets\\[-1pt]{\tiny $\mathcal{U}_\pi = \Mcirc_\pi \sqcup \mathcal{N}_{\{i,i+1\}}$}\\[1pt]{\tiny $\pi = (\{i,i+1\},\{i+2,i+3\})$}};
  \foreach \k/\ang in {1/90, 2/18, 3/-54, 4/-126, 5/162} {
    \coordinate (A\k) at (\ang:1.15cm);
  }
  \draw[gray!35, thin] (A1)--(A2)--(A3)--(A4)--(A5)--(A1);
  \draw[adjC, line width=2.4pt] (A1)--(A2);
  \draw[adjC, line width=2.4pt, densely dashed] (A3)--(A4);
  \foreach \k/\ang in {1/90, 2/18, 3/-54, 4/-126, 5/162} {
    \filldraw[fill=white, draw=black, thick] (A\k) circle (6.2pt) node[font=\scriptsize] {$\k$};
  }
  \node[left=7pt, font=\tiny, text=gray!70!black] at (A5) {omitted};
  \node[font=\scriptsize, align=center] at (0, -1.92) {$5$ rotations mod $5$: each $\le 5t^2$\\[-1pt]{\tiny ($\le 4$ at $t=1$)}};
\end{scope}

\begin{scope}[shift={(5.15,0)}]
  \node[font=\scriptsize\bfseries, align=center] at (0, 2.22) {5 \texttt{diag\,|\,diag} Buckets\\[-1pt]{\tiny $\mathcal{U}_\pi = \Mcirc_\pi \sqcup \mathcal{N}_{\{i,i+2\}}$}\\[1pt]{\tiny $\pi = (\{i,i+2\},\{i+1,i+4\})$}};
  \foreach \k/\ang in {1/90, 2/18, 3/-54, 4/-126, 5/162} {
    \coordinate (B\k) at (\ang:1.15cm);
  }
  \draw[gray!35, thin] (B1)--(B2)--(B3)--(B4)--(B5)--(B1);
  \draw[diagC, line width=2.4pt] (B1)--(B3);
  \draw[diagC, line width=2.4pt, densely dashed] (B2)--(B5);
  \foreach \k/\ang in {1/90, 2/18, 3/-54, 4/-126, 5/162} {
    \filldraw[fill=white, draw=black, thick] (B\k) circle (6.2pt) node[font=\scriptsize] {$\k$};
  }
  \node[left=7pt, font=\tiny, text=gray!70!black] at (B4) {omitted};
  \node[font=\scriptsize, align=center] at (0, -1.92) {$5$ rotations mod $5$: each $\le 5t^2$\\[-1pt]{\tiny ($\le 4$ at $t=1$)}};
\end{scope}

\begin{scope}[shift={(10.30,0)}]
  \node[font=\scriptsize\bfseries, align=center] at (0, 2.22) {5 Unmatched \texttt{adj\,|\,diag} Buckets\\[-1pt]{\tiny $\Mcirc_\pi$ (unmatched)}\\[1pt]{\tiny $\pi = (\{i,i+1\},\{i+2,i+4\})$}};
  \foreach \k/\ang in {1/90, 2/18, 3/-54, 4/-126, 5/162} {
    \coordinate (C\k) at (\ang:1.15cm);
  }
  \draw[gray!35, thin] (C1)--(C2)--(C3)--(C4)--(C5)--(C1);
  \draw[unmC, line width=2.4pt] (C1)--(C2);
  \draw[unmC, line width=2.4pt, densely dashed] (C3)--(C5);
  \foreach \k/\ang in {1/90, 2/18, 3/-54, 4/-126, 5/162} {
    \filldraw[fill=white, draw=black, thick] (C\k) circle (6.2pt) node[font=\scriptsize] {$\k$};
  }
  \node[left=7pt, font=\tiny, text=gray!70!black] at (C4) {omitted};
  \node[font=\scriptsize, align=center] at (0, -1.92) {$5$ rotations mod $5$: each $\le 5t^2$\\[-1pt]{\tiny ($\le 3$ at $t=1$)}};
\end{scope}

\draw[rounded corners=3pt, fill=gray!5, draw=gray!50] (-2.60, -3.45) rectangle (12.90, -2.42);
\node[font=\scriptsize, align=center] at (5.15, -2.93) {\textbf{All $15$ $(2,2)$ partitions and all $10$ $(2,3)$ partitions covered by $15$ buckets:}\\[2pt]
General type $t \ge 1$:\; $\rho(S) \le 5 + 15\cdot 5t^2 = 5 + 75t^2$;\quad Symmetric ($t=1$):\; $S(5) \le 5 + 10\cdot 4 + 5\cdot 3 = 60$.};

\end{tikzpicture}
\caption{The explicit 10-element cyclic matching on $\{1,2,3,4,5\}$ modulo~$5$ (illustrated at $i=1$). The ten $(2,3)$ support partitions (indexed by their $2$-element component, shown solid) match injectively to ten distinct $(2,2)$ partitions---five \texttt{adj\,|\,adj} and five \texttt{diag\,|\,diag}---forming mixed disjoint unions $\mathcal{U} = \Mcirc \sqcup \mathcal{N}$, while the five remaining \texttt{adj\,|\,diag} partitions stay unmatched as $\Mcirc$.}
\label{fig:matching}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:e5quad}]
Index $\{1, 2, 3, 4, 5\}$ cyclically modulo $5$ (Figure~\ref{fig:matching}). Match all $10$ partitions in $\mathcal{P}_{2,3}$ (indexed by their $2$-element block $A$) injectively to $10$ distinct $(2, 2)$ partitions $(A, B) \in \mathcal{P}_{2,2}$ with $B \subset A^c$:
\begin{itemize}
\item the $5$ adjacent pairs: $\{i, i+1\} \mapsto (\{i, i+1\}, \{i+2, i+3\})$ (omitting $i + 4$, all $5$ distinct);
\item the $5$ diagonal pairs: $\{i, i+2\} \mapsto (\{i, i+2\}, \{i+1, i+4\})$ (omitting $i + 3$, all $5$ distinct and disjoint from the adjacent pairs).
\end{itemize}
The remaining $5$ partitions in $\mathcal{P}_{2,2}$ are $(\{i, i+1\}, \{i+2, i+4\})$ (each unmatched, contributing $|\Mcirc_\pi| \le |\mathcal{U}_\pi|$). Applying Lemma~\ref{lem:pure5} and Proposition~\ref{prop:U5t2} to all $15$ buckets gives
\[
\rho(S) \le 5 + \sum_{k=1}^{10} |\mathcal{U}_{\pi_k}| + \sum_{k=11}^{15} |\Mcirc_{\pi_k}| \le 5 + 15 \cdot 5\, t^2 = 5 + 75\, t^2. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:e5cor}]
(1) By Moscariello~\cite[Theorem~2 and Remark~17]{M23}, every almost-symmetric numerical semigroup $S$ with $\edim(S) = 5$ satisfies $t(S) \le 473$. Theorem~\ref{thm:e5quad} then yields $\rho(S) \le 5 + 75 \cdot 473^2 = 16{,}779{,}680$.
(2) Immediate from Theorem~\ref{thm:e5quad}.
\end{proof}

\section{Computer-Free Symmetric Bound $S(5) \le 60$}\label{sec:S5_60}

When $H$ is symmetric ($t(H) = 1$), all four complements $(u, p, q, v)$ share the unique Frobenius number $F = F(H)$ (more generally, pigeonholing over $\PF(S)^4$ gives factors of $t^4$ for arbitrary $t \ge 1$). We sharpen Proposition~\ref{prop:U5t2}'s bound $5$ to $4$ on the $10$ matched unions $\mathcal{U}_\pi$ and to $3$ on the $5$ unmatched sets $\Mcirc_\pi$.

\begin{proposition}[Mixed-union bound $|\mathcal{U}_\pi| \le 4\,t^4$]\label{prop:U4}
For every $5$-generated numerical semigroup $S$ of type $t \ge 1$ and every mixed disjoint union $\mathcal{U}_\pi$, $|\mathcal{U}_\pi| \le 4\, t^4$. In particular, $|\mathcal{U}_\pi| \le 4$ when $S$ is symmetric.
\end{proposition}

\begin{proof}
Assume $|\mathcal{U}_\pi| \ge 4\, t^4 + 1$. By pigeonhole over $\PF(S)^4$, pick $N = 5$ distinct elements $h_1, \dots, h_5 \in \mathcal{U}_\pi$ sharing $(f_u, f_p, f_q, f_v) \in \PF(S)^4$, ordered by $a_1 > \dots > a_5 \ge 1$. Lemma~\ref{lem:order_rules} holds on $\{1, \dots, 5\}$ and gives four two-line facts:
\begin{itemize}
\item \emph{(F1)} For $1 \le i < j \le 4$, $\neg(U_i > U_j \land P_i > P_j)$, by \textup{(A-Bwd)} at $r = i$.
\item \emph{(F2)} For $2 \le j < k \le 5$, $\neg(Q_j < Q_k \land V_j < V_k)$, by \textup{(A-Rev-Fwd)} at $r = k$.
\item \emph{(F3)} For $1 \le i < j < k < \ell \le 5$, $U_i < U_j \implies V_k < V_\ell$: if $U_i < U_j$ and $V_k > V_\ell$, then \textup{(A-Fwd)} on $(i, j, k)$ gives $V_k < U_j$, while \textup{(A-Rev-Bwd)} on $(j, k, \ell)$ gives $U_j < V_k$, contradiction.
\item \emph{(F4)} Symmetrically ($n_3 \leftrightarrow n_4$), for $1 \le i < j < k < \ell \le 5$, $P_i < P_j \implies Q_k < Q_\ell$.
\end{itemize}
By \emph{(F1)} on $(1, 2)$, swapping $n_3 \leftrightarrow n_4$ if needed, assume without loss of generality that $U_1 < U_2$.
\begin{enumerate}
\item By \emph{(F3)} on $(1, 2, 3, 4)$ and $(1, 2, 4, 5)$, $V_3 < V_4 < V_5$ (so $v_3^{(3)} > v_3^{(4)} > v_3^{(5)}$ by Lemma~\ref{lem:antitone}(2)).
\item By \emph{(F2)} on $(3, 4)$ and $(4, 5)$, $Q_3 > Q_4 > Q_5$ (so $q_4^{(3)} < q_4^{(4)} < q_4^{(5)}$).
\item By the contrapositive of \emph{(F4)} on $(1, 2, 4, 5)$ and $(2, 3, 4, 5)$ (since $Q_4 > Q_5$), $P_1 > P_2 > P_3$ (so $p_3^{(1)} < p_3^{(2)} < p_3^{(3)}$).
\item By \textup{(A-Bwd)} on $(2, 2, 3)$ ($P_2 > P_3$), $Q_2 < P_2 < P_1$.
\item Now evaluate $f_p^{\mathrm{A}}(1) + f_q^{\mathrm{A}}(5) - f_q^{\mathrm{A}}(2) = f_p \notin S$:
\[
\bigl(a_1 - a_2 + a_5 + q_1^{(5)} - q_1^{(2)} - 1\bigr)n_1 + \bigl(b_1 + p_2^{(1)} + b_5 - b_2\bigr)n_2 + p_3^{(1)} n_3 + \bigl(q_4^{(5)} - q_4^{(2)} - 1\bigr)n_4 + \bigl(P_1 + Q_5 - Q_2\bigr)n_5 \notin S.
\]
Here $a_1 - a_2 > q_1^{(2)}$ (Lemma~\ref{lem:stepbounds}), $b_5 > b_2$, and $P_1 + Q_5 \ge P_1 > Q_2$ by~(4), forcing $q_4^{(5)} \le q_4^{(2)}$; hence $q_4^{(4)} < q_4^{(5)} \le q_4^{(2)}$, so $Q_2 < Q_4$ by Lemma~\ref{lem:antitone}(2).
\item By \textup{(A-Rev-Fwd)} on $(2, 4, 5)$ ($Q_2 < Q_4$), $V_5 < Q_4$.
\item By \textup{(A-Rev-Fwd)} on $(3, 4, 4)$ ($V_3 < V_4$), we obtain $Q_4 < V_4 < V_5$, contradicting~(6). \qedhere
\end{enumerate}
\end{proof}

\begin{proposition}[Both-sides bound $|\Mcirc_\pi| \le 3\,t^4$]\label{prop:M3}
For every $5$-generated numerical semigroup $S$ of type $t \ge 1$ and every $(2, 2)$ partition $\pi$, $|\Mcirc_\pi| \le 3\, t^4$. In particular, $|\Mcirc_\pi| \le 3$ when $S$ is symmetric.
\end{proposition}

\begin{proof}
Assume $|\Mcirc_\pi| \ge 3\, t^4 + 1$ for $\pi = (\{1, 2\}, \{3, 4\})$. By pigeonhole over $\PF(S)^4$, pick $N = 4$ distinct elements $h_1, h_2, h_3, h_4 \in \Mcirc_\pi$ sharing $(f_u, f_p, f_q, f_v) \in \PF(S)^4$. Because the $\{1, 2\}$- and $\{3, 4\}$-components of $\nabla_{h_k}$ are distinct, choose simultaneously for each $k \in \{1, 2, 3, 4\}$:
\begin{itemize}
\item the unique support-$\{1, 2\}$ factorization $h_k = a_k n_1 + b_k n_2$ with $a_k \ge 1$ minimal among support-$\{1, 2\}$ factorizations of $h_k$, and
\item the unique support-$\{3, 4\}$ factorization $h_k = c_k n_3 + d_k n_4$ with $c_k \ge 1$ minimal among support-$\{3, 4\}$ factorizations of $h_k$.
\end{itemize}
Order the four elements as:
\begin{itemize}
\item \emph{A-order} $(1, 2, 3, 4)$ by strictly decreasing $a$: $a_1 > a_2 > a_3 > a_4 \ge 1$ ($1 \le b_1 < b_2 < b_3 < b_4$);
\item \emph{B-order} $(\tau_1, \tau_2, \tau_3, \tau_4)$ (some permutation $\tau \in S_4$) by strictly decreasing $c$: $c_{\tau_1} > c_{\tau_2} > c_{\tau_3} > c_{\tau_4} \ge 1$ ($1 \le d_{\tau_1} < d_{\tau_2} < d_{\tau_3} < d_{\tau_4}$).
\end{itemize}
By Lemma~\ref{lem:order_rules} at $N = 4$, the four rules \textup{(A-Bwd)}, \textup{(A-Fwd)}, \textup{(A-Rev-Fwd)}, and \textup{(A-Rev-Bwd)} hold on A-order $(1, 2, 3, 4)$ for $(U, P; Q, V)$ (with antitonicity of $U, P$ on $\{1, 2, 3\}$ and $Q, V$ on $\{2, 3, 4\}$). Because $\Mcirc_{(\{1,2\},\{3,4\})}$ is invariant under swapping $\{1, 2\} \leftrightarrow \{3, 4\}$, which sends $(n_1, n_2, n_3, n_4) \mapsto (n_3, n_4, n_1, n_2)$ and swaps $(u, p, q, v) \mapsto (u, q, p, v)$, the exact same four rules \textup{(B-Bwd)}, \textup{(B-Fwd)}, \textup{(B-Rev-Fwd)}, and \textup{(B-Rev-Bwd)} hold on B-order $(\tau_1, \tau_2, \tau_3, \tau_4)$ for $(U, Q; P, V)$ (with antitonicity of $U, Q$ on $\{\tau_1, \tau_2, \tau_3\}$ and $P, V$ on $\{\tau_2, \tau_3, \tau_4\}$).

\emph{Step 1 (Global phase lock and involutive normalization).}
On A-order $(1, 2, 3, 4)$, \textup{(A-Bwd)} on $(1, 1, 2)$ forbids $U_1 > U_2 \land P_1 > P_2$, and \textup{(A-Rev-Fwd)} on $(3, 4, 4)$ forbids $Q_3 < Q_4 \land V_3 < V_4$. Moreover, if $U_1 < U_2$ then \textup{(A-Fwd)} on $(1, 2, 3)$ gives $V_3 < U_2$, forcing $V_3 < V_4$ (else \textup{(A-Rev-Bwd)} on $(2, 3, 4)$ gives $U_2 < V_3$); identically, $P_1 < P_2 \implies Q_3 < Q_4$. In particular, $U_1 < U_2$ and $P_1 < P_2$ cannot both hold (else $V_3 < V_4$ and $Q_3 < Q_4$, already forbidden), so $(U_1 - U_2, P_1 - P_2, Q_3 - Q_4, V_3 - V_4)$ is locked into exactly two phases:
\begin{itemize}
\item \textbf{Phase A+:} $U_1 < U_2,\; P_1 > P_2,\; Q_3 > Q_4,\; V_3 < V_4$; or
\item \textbf{Phase A$-$:} $U_1 > U_2,\; P_1 < P_2,\; Q_3 < Q_4,\; V_3 > V_4$.
\end{itemize}
Identically, B-order is locked into \textbf{Phase B+} ($U_{\tau_1} < U_{\tau_2},\; Q_{\tau_1} > Q_{\tau_2},\; P_{\tau_3} > P_{\tau_4},\; V_{\tau_3} < V_{\tau_4}$) or \textbf{Phase B$-$} (all four reversed).

This proved inequality system on the $16$ numbers $\{U_k, P_k, Q_k, V_k\}$ is invariant under three involutive relabelings:
\begin{itemize}
\item $\iota_1$: reverse A-order $(1, 2, 3, 4) \mapsto (4, 3, 2, 1)$ and swap $(U, P) \leftrightarrow (Q, V)$ (pairing \textup{A-Bwd}\,$\leftrightarrow$\,\textup{A-Rev-Fwd} and \textup{A-Fwd}\,$\leftrightarrow$\,\textup{A-Rev-Bwd}; fixes Phase A+, flips Phase B+ $\leftrightarrow$ Phase B$-$);
\item $\iota_2$: reverse B-order $(\tau_1, \tau_2, \tau_3, \tau_4) \mapsto (\tau_4, \tau_3, \tau_2, \tau_1)$ and swap $(U, Q) \leftrightarrow (P, V)$ (fixes Phase B+, flips Phase A+ $\leftrightarrow$ Phase A$-$);
\item $\iota_3$: swap A-order $\leftrightarrow$ B-order and swap $P \leftrightarrow Q$ (fixes both Phase A+ and Phase B+, swaps $U_2 \leftrightarrow U_{\tau_2}$).
\end{itemize}
Applying $\iota_2$, $\iota_1$, and $\iota_3$ as needed, assume without loss of generality \textbf{Phase A+}, \textbf{Phase B+}, and $U_{\tau_2} \le U_2$.

\emph{Step 2 (Elimination of all $24$ permutations $\tau \in S_4$).}
Set $M_P := \max_k P_k$, $M_Q := \max_k Q_k$, and $M_V := \max_k V_k$.
\begin{enumerate}
\item \emph{From Phase A+:} \textup{(A-Fwd)} on $(1, 2, 3)$ and $(1, 2, 4)$ gives $P_3, V_3, P_4, V_4 < U_2$; \textup{(A-Rev-Bwd)} on $(1, 3, 4)$ and $(2, 3, 4)$ gives $P_1, V_1, P_2, V_2 < Q_3$; \textup{(A-Bwd)} on $(1, 1, 2)$ gives $U_1, Q_1 < P_1 < Q_3$; and \textup{(A-Rev-Fwd)} on $(3, 4, 4)$ gives $U_4, Q_4 < V_4 < U_2$. In particular, $\max(M_P, M_V) < \max(U_2, Q_3)$.
\item \emph{From Phase B+ ($\iota_3$-mirror):} $Q_{\tau_3}, V_{\tau_3}, Q_{\tau_4}, V_{\tau_4} < U_{\tau_2}$; $Q_{\tau_1}, V_{\tau_1}, Q_{\tau_2}, V_{\tau_2} < P_{\tau_3}$; $U_{\tau_1}, P_{\tau_1} < Q_{\tau_1} < P_{\tau_3}$; and $U_{\tau_4}, P_{\tau_4} < V_{\tau_4} < U_{\tau_2}$. In particular, $\max(M_Q, M_V) < \max(U_{\tau_2}, P_{\tau_3}) \le \max(U_2, P_{\tau_3})$. Furthermore, $P_{\tau_2} > P_{\tau_4}$ (else $P_{\tau_2} < P_{\tau_4}$ gives $V_{\tau_4} < P_{\tau_4}$ by \textup{(B-Rev-Fwd)} on $(\tau_2, \tau_4, \tau_4)$, contradicting $P_{\tau_4} < V_{\tau_4}$).
\item \emph{Global dominance:} Since $P_{\tau_3} \le M_P < \max(U_2, Q_3)$ and $Q_3 \le M_Q < \max(U_2, P_{\tau_3})$, we have $\max(P_{\tau_3}, Q_3) < U_2$, so~(1) and~(2) immediately yield $\max(M_P, M_Q, M_V) < U_2$.
\item \emph{Forced minimum at $P_2$:} We have $P_2 < P_3$ (else \textup{(A-Bwd)} on $(2, 2, 3)$ gives $U_2 < P_2 \le M_P < U_2$). Together with $P_1 > P_2$ (Phase A+), this yields $P_2 < \min(P_1, P_3)$.
\item \emph{Locating $2$ and forcing $\tau_4 = 4$:} Since $U_{\tau_1} < Q_{\tau_1} \le M_Q < U_2$ and $U_{\tau_4} < V_{\tau_4} \le M_V < U_2$, element $2$ cannot be $\tau_1$ or $\tau_4$; hence $2 \in \{\tau_2, \tau_3\}$. In both cases ($2 = \tau_2$ via $P_{\tau_2} > P_{\tau_4}$ in~(2), or $2 = \tau_3$ via Phase B+'s $P_{\tau_3} > P_{\tau_4}$), we have $P_2 > P_{\tau_4}$. Since $P_2 < \min(P_1, P_3)$ and $\tau_4 \ne 2$, this forces $\tau_4 = 4$.
\item \emph{Final three-line contradiction:}
\begin{itemize}
\item If $2 = \tau_3$: since $\tau_4 = 4$, we have $3 \in \{\tau_1, \tau_2\}$, so~(2) gives $Q_3 < P_{\tau_3} = P_2$, contradicting $P_2 < Q_3$ from~(1).
\item If $2 = \tau_2$ and $(\tau_1, \tau_3) = (3, 1)$: then~(2) gives $Q_3 = Q_{\tau_1} < P_{\tau_3} = P_1$, contradicting $P_1 < Q_3$ from~(1).
\item If $2 = \tau_2$ and $(\tau_1, \tau_3) = (1, 3)$: then~(2) gives $P_1 = P_{\tau_1} < Q_{\tau_1} = Q_1$, contradicting $Q_1 < P_1$ from~(1). \qedhere
\end{itemize}
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:S5_60}]
In the $10$-element cyclic matching of Theorem~\ref{thm:e5quad} (Figure~\ref{fig:matching}), apply Proposition~\ref{prop:U4} ($|\mathcal{U}_\pi| \le 4$) to the $10$ matched buckets and Proposition~\ref{prop:M3} ($|\Mcirc_\pi| \le 3$) to the $5$ unmatched buckets:
\[
\rho(H) \le 5 + 10 \cdot 4 + 5 \cdot 3 = 60.
\]
Finally, since $\kk[H]$ is a $1$-dimensional Gorenstein domain of codimension $4$, its minimal free resolution over $R = \kk[x_1, \dots, x_5]$ is self-dual ($b_0 = b_4 = 1$, $b_1 = b_3 = \rho(H)$) and has vanishing Euler characteristic $\sum_{i=0}^4 (-1)^i b_i = 0$ (as $\dim \kk[H] = 1 < 5$, so $\kk[H]$ is a torsion $R$-module), giving $b_2 = 2\rho(H) - 2 \le 118$.
\end{proof}

\section{Exact Minimal Presentation and Complete Betti Classification of $H_e(m)$}\label{sec:exact_pres}

In this section we prove Theorem~\ref{thm:exact_pres} without computer assistance, determining the exact minimal presentation cardinality $\rho(H_8(m)) = 10m + 9$, the complete list of $10m + 6$ Betti elements with their exact component counts, an explicit minimal presentation $\mathcal{R} = R_{\mathrm{cube}} \cup R_{\mathrm{cone}}$, and hence $\rho(H_e(m)) = 10m + e + 1$ for all $e \ge 8$ and $m \ge 2$. Subsection~\ref{subsec:m2_tables} records exact Macaulay2 Betti tables for $H_8(m)$ ($2 \le m \le 6$) and $H_9(m)$ ($m = 2, 3$).

Fix an integer $m \ge 2$. Recall from Sections~\ref{sec:S8} and~\ref{sec:allbetti} the evaluation map $\varphi : \N^8 \to H_8(m)$, $\varphi(z) = \sum_{i=0}^7 z_i g_i$, which factors as $\varphi = \Psi \circ \sigma$ through the cone
\[
\mathcal{C} := \bigl\{(L, L_1, c_1, c_2) \in \N^4 : 0 \le L_1, c_1, c_2 \le L\bigr\},
\]
with $\Psi(L, L_1, c_1, c_2) = L a_m + L_1 D_m + c_1 m + c_2(m+1)$, $a_m = m D_m + m(m+1)$, and $D_m = 2(m+1)^2$.

\subsection{Cube normalization and the lattice kernel of $\Psi$}
Equip $\{0, 1\}^3$ with the componentwise partial order $\le$ (with meet $\wedge$ and join $\vee$). Among the $\binom{8}{2} = 28$ unordered pairs of distinct vertices of $\{0, 1\}^3$, exactly $19$ are comparable, leaving \emph{exactly $9$ incomparable pairs} $\{u, w\}$. Define $R_{\mathrm{cube}}$ to be the $9$ quadratic binomial relations $u + w \sim (u \wedge w) + (u \vee w)$:
\begin{align*}
&\text{(1) } g_1 + g_2 \sim g_0 + g_3\;\; (\text{deg } 2a_m + 2m + 1), \quad
\text{(2) } g_1 + g_4 \sim g_0 + g_5\;\; (\text{deg } 2a_m + D_m + m),\\
&\text{(3) } g_2 + g_4 \sim g_0 + g_6\;\; (\text{deg } 2a_m + D_m + m + 1),\\
&\text{(4) } g_1 + g_6 \sim g_0 + g_7,\quad g_2 + g_5 \sim g_0 + g_7,\quad g_3 + g_4 \sim g_0 + g_7\;\; (\text{deg } 2a_m + D_m + 2m + 1),\\
&\text{(5) } g_3 + g_5 \sim g_1 + g_7\;\; (\text{deg } 2a_m + D_m + 3m + 1), \quad
\text{(6) } g_3 + g_6 \sim g_2 + g_7\;\; (\text{deg } 2a_m + D_m + 3m + 2),\\
&\text{(7) } g_5 + g_6 \sim g_4 + g_7\;\; (\text{deg } 2a_m + 2D_m + 2m + 1).
\end{align*}

\begin{lemma}[Cube normalization]\label{lem:cubenorm}
For every $p = (L, L_1, c_1, c_2) \in \mathcal{C}$, there is a unique factorization $\can(p) \in \sigma^{-1}(p)$ whose vertices form a totally ordered chain in $\{0, 1\}^3$, and every $z \in \sigma^{-1}(p)$ reduces to $\can(p)$ using only $R_{\mathrm{cube}}$. Consequently, if $u, v \in \mathcal{C}$ satisfy $\Psi(u) = \Psi(v)$ and the relation $\can(u) \sim \can(v)$ lies in a congruence $\equiv$ containing $R_{\mathrm{cube}}$, then for every $p \in \mathcal{C}$ with $p - u \in \mathcal{C}$, we have $\can(p) \equiv \can(p - u + v)$.
\end{lemma}

\begin{proof}
View $z \in \sigma^{-1}(p)$ as a multiset of $L$ vertices $v^{(1)}, \dots, v^{(L)} \in \{0, 1\}^3$ with coordinate sums $(c_1, c_2, L_1)$. Whenever two vertices $v, w$ are incomparable, replacing $\{v, w\}$ by $\{v \wedge w, v \vee w\}$ applies one relation of $R_{\mathrm{cube}}$ and preserves $\sigma(z) = p$. Writing $|v|$ for Hamming weight, $a := |v \wedge w| < |v|, |w| < |v \vee w| =: b$ with $|v| + |w| = a + b$, so
\[
(a^2 + b^2) - (|v|^2 + |w|^2) = 2(|v| - a)(b - |v|) > 0.
\]
Thus the potential $\sum_{k=1}^L |v^{(k)}|^2 \le 9L$ strictly increases at each step, terminating at a totally ordered chain $v^{(1)} \le \dots \le v^{(L)}$. In any chain, each coordinate $i \in \{1, 2, 3\}$ is a nondecreasing binary sequence of length $L$ with fixed sum $s_i \in \{c_1, c_2, L_1\}$, uniquely determined by $v^{(k)}_i = \mathbf{1}[k > L - s_i]$; hence $\can(p)$ depends only on $p$. Finally, if $q := p - u \in \mathcal{C}$, then $\sigma(\can(u) + \can(q)) = p$ and $\sigma(\can(v) + \can(q)) = p - u + v$, so $\can(p) \equiv \can(u) + \can(q) \equiv \can(v) + \can(q) \equiv \can(p - u + v)$.
\end{proof}

\begin{lemma}[Exact lattice basis of $\ker(\Psi)$]\label{lem:kerPsi}
Define the three vectors in $\Z^4$:
\[
v_L := (1,\; -m,\; 0,\; -m), \qquad v_D := (0,\; 1,\; 0,\; -(2m+2)), \qquad v_W := (0,\; 0,\; m+1,\; -m).
\]
Then $\ker(\Psi) = \Z v_L \oplus \Z v_D \oplus \Z v_W$.
\end{lemma}

\begin{proof}
Direct substitution using $a_m = m D_m + m(m+1)$ and $D_m = 2(m+1)^2$ gives $\Psi(v_L) = \Psi(v_D) = \Psi(v_W) = 0$. Conversely, for any $x = (\Delta L, \Delta L_1, \Delta c_1, \Delta c_2) \in \ker(\Psi)$, set $\alpha := \Delta L$ and $\beta := \Delta L_1 + m\alpha$; then $x - \alpha v_L - \beta v_D = (0, 0, \Delta c_1, y) \in \ker(\Psi)$, so $\Delta c_1 \cdot m + y(m+1) = 0$. Since $\gcd(m, m+1) = 1$, $(m+1) \mid \Delta c_1$; setting $\gamma := \Delta c_1/(m+1)$ gives $y = -\gamma m$, i.e., $x = \alpha v_L + \beta v_D + \gamma v_W$.
\end{proof}

\subsection{Upper bound $\rho(H_8(m)) \le 10m + 9$}
Define the explicit set $R_{\mathrm{cone}}$ of $10m$ cone relations $u \leftrightarrow v$ (representing $\can(u) \sim \can(v)$ in $\N^8$) in the six families listed in Table~\ref{tab:Rcone} (when $m = 2$, Family~C is empty and $2m - 4 = 0$).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}c>{\raggedright\arraybackslash}p{3.0cm}l>{\raggedright\arraybackslash}p{2.9cm}c@{}}
\toprule
\textbf{Fam.} & \textbf{Difference $v - u$} & \textbf{Relation $u \leftrightarrow v$ in $\mathcal{C}$} & \textbf{Parameters} & \textbf{Count} \\
\midrule
\textbf{A} & $v_L = (1,-m,0,-m)$ & $(m,m,c,m) \leftrightarrow (m+1,0,c,0)$ & $0 \le c \le m$ & $m+1$ \\
\textbf{B} & $v_W = (0,0,m+1,-m)$ & $(m+1,L_1,0,m+\delta) \leftrightarrow (m+1,L_1,m+1,\delta)$ & $0 \le L_1 \le m+1$, $\delta \in \{0,1\}$ & $2m+4$ \\
\textbf{C} & $v_L - v_W = (1,-m,-(m+1),0)$ & $(m+1,L_1,m+1,c_2) \leftrightarrow (m+2,L_1-m,0,c_2)$ & $L_1 \in \{m,m+1\}$, $2 \le c_2 \le m-1$ & $2m-4$ \\
\textbf{D} & $v_D - v_W = (0,1,-(m+1),-(m+2))$ & $(m+2,L_1,m+1+c,m+2) \leftrightarrow (m+2,L_1+1,c,0)$ & $1 \le L_1 \le m-1$, $c \in \{0,1\}$ & $2m-2$ \\
\textbf{E} & $v_L - v_D = (1,-(m+1),0,m+2)$ & $(m+1,m+1,c,0) \leftrightarrow (m+2,0,c,m+2)$ & $0 \le c \le m+1$ & $m+2$ \\
\textbf{F} & $v_L - v_D + v_W = (1,-(m+1),m+1,2)$ & $(m+1,m+1,c,c_2) \leftrightarrow (m+2,0,m+1+c,c_2+2)$ & $(c \in \{0,1\},\, 1 \le c_2 \le m-1)$ or $(1,m)$ & $2m-1$ \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{The $10m$ cone relations $R_{\mathrm{cone}}$ in $\mathcal{C} \times \mathcal{C}$ (total count $(m+1) + (2m+4) + (2m-4) + (2m-2) + (m+2) + (2m-1) = 10m$).}
\label{tab:Rcone}
\end{table}

Every listed pair satisfies $u, v \in \mathcal{C}$ and $v - u \in \ker(\Psi)$ (hence $\Psi(u) = \Psi(v)$). Let $\equiv_{\mathcal{R}}$ denote the congruence on $\N^8$ generated by $\mathcal{R} := R_{\mathrm{cube}} \cup R_{\mathrm{cone}}$ (of cardinality $10m + 9$). For $p, q \in \mathcal{C}$, write $p \equiv_{\mathcal{R}} q$ as shorthand for $\can(p) \equiv_{\mathcal{R}} \can(q)$. By Lemma~\ref{lem:cubenorm}, a relation $u \leftrightarrow v$ applies to $p = (L, L_1, c_1, c_2) \in \mathcal{C}$ whenever $p - u \in \mathcal{C}$, i.e., $L \ge L^u$ and $x^u \le x \le x^u + (L - L^u)$ for each $x \in \{L_1, c_1, c_2\}$. In particular, for any $0 \le x \le L$ and $0 \le k \le L$, setting $x^u := \max(0, x - (L - k))$ always satisfies $0 \le x^u \le k$ and $0 \le x - x^u \le L - k$.

\begin{lemma}[Universal reachability of seven directed moves]\label{lem:reach7}
Let
\[
\Delta := \bigl\{\, v_L,\;\; v_L - v_D,\;\; v_L - v_W,\;\; v_L - v_D + v_W,\;\; v_D,\;\; v_D - v_W,\;\; -v_W \,\bigr\} \subset \ker(\Psi).
\]
For every $p = (L, L_1, c_1, c_2) \in \mathcal{C}$ and every $v \in \Delta$, if $p + v \in \mathcal{C}$ then $p \equiv_{\mathcal{R}} p + v$.
\end{lemma}

\begin{proof}
We verify the moves in acyclic order (since $\equiv_{\mathcal{R}}$ is symmetric, once $p \equiv_{\mathcal{R}} p + v$ holds universally for $v$, it also holds for $-v$):
\begin{enumerate}
\item \emph{$v = v_L = (1, -m, 0, -m)$:} $p + v_L \in \mathcal{C} \iff L_1 \ge m$ and $c_2 \ge m$ (so $L \ge m$). Take $c := \max(0, c_1 - (L - m)) \in [0, m]$; then $p - (m, m, c, m) \in \mathcal{C}$, so Family~A applies directly.
\item \emph{$v = \pm v_W = (0, 0, \pm(m+1), \mp m)$:}
\begin{itemize}
\item For $+v_W$: $p + v_W \in \mathcal{C} \iff c_1 \le L - m - 1$ and $c_2 \ge m$ (so $L \ge m+1$). Take $L_1^u := \max(0, L_1 - (L - m - 1)) \in [0, m+1]$ and $\delta := 0$ if $c_2 \le L - 1$, $\delta := 1$ if $c_2 = L$; then $p - (m+1, L_1^u, 0, m+\delta) \in \mathcal{C}$, so Family~B applies forward.
\item For $-v_W$: $p - v_W \in \mathcal{C} \iff c_1 \ge m+1$ and $c_2 \le L - m$ (so $L \ge m+1$). Take $L_1^u := \max(0, L_1 - (L - m - 1)) \in [0, m+1]$ and $\delta := 0$ if $c_2 \le L - m - 1$, $\delta := 1$ if $c_2 = L - m$; then $p - (m+1, L_1^u, m+1, \delta) \in \mathcal{C}$, so Family~B applies backward.
\end{itemize}
\item \emph{$v = v_L - v_D = (1, -(m+1), 0, m+2)$:} $p + v \in \mathcal{C} \iff L_1 \ge m+1$ and $c_2 \le L - m - 1$ (so $L \ge m+1$). Take $c := \max(0, c_1 - (L - m - 1)) \in [0, m+1]$; then $p - (m+1, m+1, c, 0) \in \mathcal{C}$, so Family~E applies directly.
\item \emph{$v = v_L - v_W = (1, -m, -(m+1), 0)$:} $p + v \in \mathcal{C} \iff L_1 \ge m$ and $c_1 \ge m+1$ (so $L \ge m+1$). If $c_2 \ge m$, then $p + v_L \in \mathcal{C}$ and $p \xrightarrow{+v_L} p + v_L \xrightarrow{-v_W} p + v$ by~(1) and~(2). If $c_2 \le L - m$, then $p - v_W \in \mathcal{C}$ and $p \xrightarrow{-v_W} p - v_W \xrightarrow{+v_L} p + v$ by~(2) and~(1). Otherwise $L - m + 1 \le c_2 \le m - 1$, so $2 \le c_2 \le m - 1$ (empty for $m = 2$). Take $L_1^u := m$ if $L_1 \le L - 1$, $L_1^u := m+1$ if $L_1 = L$; then $p - (m+1, L_1^u, m+1, c_2) \in \mathcal{C}$, so Family~C applies directly.
\item \emph{$v = v_L - v_D + v_W = (1, -(m+1), m+1, 2)$:} $p + v \in \mathcal{C} \iff L_1 \ge m+1$, $c_1 \le L - m$, and $c_2 \le L - 1$ (so $L \ge m+1$). If $c_2 \le L - m - 1$, then $p \xrightarrow{+(v_L - v_D)} p + (v_L - v_D) \xrightarrow{+v_W} p + v$ by~(3) and~(2). If $c_2 \ge m$ and $c_1 \le L - m - 1$, then $p \xrightarrow{+v_W} p + v_W \xrightarrow{+(v_L - v_D)} p + v$ by~(2) and~(3). If $c_2 \ge m$ and $c_1 = L - m$, then $p - (m+1, m+1, 1, m) = (L-m-1, L_1-m-1, L-m-1, c_2-m) \in \mathcal{C}$, so Family~F at $(1, m)$ applies directly. Otherwise $L - m \le c_2 \le m - 1$, so $1 \le c_2 \le m - 1$; taking $c := 0$ if $c_1 \le L - m - 1$ and $c := 1$ if $c_1 = L - m$, we have $p - (m+1, m+1, c, c_2) \in \mathcal{C}$, so Family~F applies directly.
\item \emph{$v = v_D - v_W = (0, 1, -(m+1), -(m+2))$:} $p + v \in \mathcal{C} \iff L_1 \le L - 1$, $c_1 \ge m+1$, and $c_2 \ge m+2$ (so $L \ge m+2$). If $L_1 = 0$, then $p - (v_L - v_D + v_W) = (L-1, m+1, c_1-(m+1), c_2-2) \in \mathcal{C}$, so $p \xrightarrow{-(v_L-v_D+v_W)} p - (v_L-v_D+v_W) \xrightarrow{+v_L} p + v$ by~(5) and~(1). If $L_1 \ge m$, then $p + v_L \in \mathcal{C}$, so $p \xrightarrow{+v_L} p + v_L \xrightarrow{-(v_L-v_D+v_W)} p + v$ by~(1) and~(5). Otherwise $1 \le L_1 \le m - 1$; taking $c := 0$ if $c_1 \le L - 1$ and $c := 1$ if $c_1 = L$, we have $p - (m+2, L_1, m+1+c, m+2) \in \mathcal{C}$, so Family~D applies directly.
\item \emph{$v = v_D = (0, 1, 0, -(2m+2))$:} $p + v_D \in \mathcal{C} \iff L_1 \le L - 1$ and $c_2 \ge 2m+2$ (so $L \ge 2m+2$). If $c_1 \ge m+1$, then $p + (v_D - v_W) \in \mathcal{C}$, so $p \xrightarrow{+(v_D - v_W)} p + (v_D - v_W) \xrightarrow{+v_W} p + v_D$ by~(6) and~(2). If $c_1 \le m$, then $c_1 + m + 1 \le 2m + 1 < L$, so $p + v_W \in \mathcal{C}$ and $p \xrightarrow{+v_W} p + v_W \xrightarrow{+(v_D - v_W)} p + v_D$ by~(2) and~(6). \qedhere
\end{enumerate}
\end{proof}

Call $p \in \mathcal{C}$ a \emph{normal form} if $p + v \notin \mathcal{C}$ for every $v \in \Delta$. Every $v \in \Delta$ strictly increases the lexicographic key $\kappa(L, L_1, c_1, c_2) := (L, L_1, -c_1)$.

\begin{proposition}[Unique normal form and upper bound]\label{prop:exact_ub}
Every normal form $p \in \mathcal{C}$ is the unique strict maximum of $\kappa(L, L_1, c_1, c_2) = (L, L_1, -c_1)$ in its fiber $\Psi^{-1}(\Psi(p)) \cap \mathcal{C}$. Consequently, $\mathcal{R}$ generates $\ker(\varphi)$ and $\rho(H_8(m)) \le 10m + 9$.
\end{proposition}

\begin{proof}
A normal form $p = (L, L_1, c_1, c_2) \in \mathcal{C}$ satisfies the seven blocking conditions:
\begin{itemize}
\item ($-v_W$): $c_1 \le m$ or $c_2 \ge L - m + 1$; \quad ($+v_D$): $L_1 = L$ or $c_2 \le 2m + 1$;
\item ($+(v_D - v_W)$): $L_1 = L$ or $c_1 \le m$ or $c_2 \le m + 1$; \quad ($+v_L$): $L_1 \le m - 1$ or $c_2 \le m - 1$;
\item ($+(v_L - v_W)$): $L_1 \le m - 1$ or $c_1 \le m$; \quad ($+(v_L - v_D)$): $L_1 \le m$ or $c_2 \ge L - m$;
\item ($+(v_L - v_D + v_W)$): $L_1 \le m$ or $c_1 \ge L - m + 1$ or $c_2 = L$.
\end{itemize}
Suppose for contradiction that some $q = (L', L_1', c_1', c_2') \in \mathcal{C}$ satisfies $\Psi(q) = \Psi(p)$ and $\kappa(q) >_{\mathrm{lex}} \kappa(p)$. By Lemma~\ref{lem:kerPsi}, write
\[
q - p = \alpha v_L + \beta v_D + \gamma v_W = \bigl(\alpha,\;\; -\alpha m + \beta,\;\; \gamma(m+1),\;\; -\alpha m - \beta(2m+2) - \gamma m\bigr)
\]
with $\alpha = L' - L \ge 0$, so $c_1 = c_1' - \gamma(m+1)$ and $c_2 = c_2' + \alpha m + \beta(2m+2) + \gamma m$.

\emph{Claim:} $\alpha \ge 0$, $\beta \ge 1$, and $L_1 < L$ cannot hold simultaneously. Indeed, $L_1 < L$ and ($+v_D$) force $c_2 \le 2m + 1$. If $c_1 \le m$, then $\gamma \le -1 \implies c_1 \ge m+1$ (contradiction) and $\gamma \ge 0 \implies c_2 \ge \beta(2m+2) \ge 2m+2$ (contradiction). If $c_1 \ge m+1$, then ($+(v_D - v_W)$) gives $c_2 \le m+1$ and ($-v_W$) gives $c_2 \ge L - m + 1$, so $L \le 2m$; then $\gamma \ge -1 \implies c_2 \ge (2m+2) - m = m+2$ (contradiction) and $\gamma \le -2 \implies c_1 \ge 2(m+1) > L$ (contradiction).

We now split into the three cases of $\kappa(q) >_{\mathrm{lex}} \kappa(p)$:
\begin{enumerate}
\item \emph{$\alpha = 0, \beta = 0$:} Then $-c_1' > -c_1$, so $\gamma \le -1$, giving $c_1 \ge m+1$ and $c_2 = c_2' + \gamma m \le L - m$, contradicting ($-v_W$).
\item \emph{$\alpha = 0, \beta \ge 1$:} Then $L_1 < L_1 + \beta = L_1' \le L$, contradicting the Claim.
\item \emph{$\alpha \ge 1$:} Split on $L_1$:
\begin{itemize}
\item $L_1 \ge m+1$: Blocking of $+v_L, +(v_L - v_W), +(v_L - v_D)$ gives $c_2 \le m - 1$, $c_1 \le m$, and $c_2 \ge L - m$ (hence $m+1 \le L_1 \le L \le 2m - 1$ and $c_2 < L$), and then ($+(v_L - v_D + v_W)$) gives $c_1 \ge L - m + 1$. If $\beta \ge 0$, then $\gamma \le -1 \implies c_1 \ge m+1$ and $\gamma \ge 0 \implies c_2 \ge \alpha m \ge m$, contradiction. If $\beta \le -1$, then $2m - 1 \ge L_1 = L_1' + \alpha m - \beta \ge \alpha m + 1$ forces $\alpha = 1$ ($L' = L + 1$); then $c_1' = c_1 + \gamma(m+1) \in [0, L+1]$ forces $\gamma = 0$ (since $\gamma \le -1 \implies c_1' \le m - (m+1) < 0$ and $\gamma \ge 1 \implies c_1' \ge (L-m+1)+(m+1) = L+2 > L'$), whence $c_2' = c_2 + (-\beta)(2m+2) - m \ge (L-m) + (2m+2) - m = L+2 > L'$, contradiction.
\item $L_1 = m$: Blocking of $+v_L, +(v_L - v_W)$ gives $c_2 \le m - 1$ and $c_1 \le m$, while $\beta = L_1' + (\alpha - 1)m \ge 0$. Then $\gamma \le -1 \implies c_1 \ge m+1$ and $\gamma \ge 0 \implies c_2 \ge \alpha m \ge m$, contradiction.
\item $L_1 \le m - 1$: Here $\beta = L_1' + \alpha m - L_1 \ge (\alpha - 1)m + 1 \ge 1$. If $L_1 < L$, this contradicts the Claim. If $L_1 = L$, then $c_1, c_2 \le L = L_1 \le m - 1$, so $\gamma \le -1 \implies c_1 \ge m+1$ and $\gamma \ge 0 \implies c_2 \ge 3m+2$, contradiction.
\end{itemize}
\end{enumerate}
Thus every normal form is the unique $\kappa$-maximum in its fiber. For any $h \in H_8(m)$, the fiber $\Psi^{-1}(h) \cap \mathcal{C}$ is finite (as $L \le h/a_m$). Starting from any $z \in \varphi^{-1}(h)$, Lemma~\ref{lem:cubenorm} gives $z \equiv_{\mathcal{R}} \can(\sigma(z))$, and repeatedly applying Lemma~\ref{lem:reach7} strictly increases $\kappa$ until reaching the unique normal form $p^*(h)$. Thus $\mathcal{R}$ generates $\ker(\varphi)$ and $\rho(H_8(m)) \le |\mathcal{R}| = 10m + 9$.
\end{proof}

\subsection{Lower bound $\rho(H_8(m)) \ge 10m + 9$ and complete Betti set}
For each $p = (L, L_1, c_1, c_2) \in \mathcal{C}$, define its Boolean-cube face
\[
\Face(p) := \bigl\{ (\epsilon_1, \epsilon_2, \epsilon_3) \in \{0, 1\}^3 : (L_1 = 0 \Rightarrow \epsilon_3 = 0),\; (L_1 = L \Rightarrow \epsilon_3 = 1),\; \text{and similarly for } c_1, c_2 \bigr\}.
\]
Every factorization $z \in \sigma^{-1}(p)$ has $\supp(z) \subseteq \Face(p)$, so every edge of the Rosales graph $G_b$ lies inside $\Face(p)$ for some $p \in \Psi^{-1}(b) \cap \mathcal{C}$. We now compute $\Psi^{-1}(b) \cap \mathcal{C}$ and lower-bound $c(b) - 1$ for the $10m + 6$ elements $b \in H_8(m)$ realized as degrees of relations in $\mathcal{R}$:

\emph{1. The $7$ quadratic Betti elements (total contribution $= 9$).}
These are the $7$ integers $b = 2a_m + L_1 D_m + u$ from $R_{\mathrm{cube}}$, with $(L_1, u) \in \{(0, 2m+1), (1, m), (1, m+1), (1, 2m+1), (1, 3m+1), (1, 3m+2), (2, 2m+1)\}$. Since $b \le g_4 + g_7 = 2a_m + 2D_m + 2m + 1$ and $3a_m - (g_4 + g_7) = 2m^3 + m^2 - 7m - 5 \ge 1 > 0$ for $m \ge 2$ while $2a_m > g_7$, every factorization has exact length $L = 2$. Because $u \le 2(2m+1) < D_m$, Euclidean division by $D_m$ uniquely determines $(L_1, u)$, and $c_1 m + c_2(m+1) = u$ with $0 \le c_1, c_2 \le 2 < m+1$ uniquely determines $(c_1, c_2)$. Each of the $7$ triples $(L_1, c_1, c_2)$ has at least one odd entry, so every factorization is a pair of distinct vertices summing to $(c_1, c_2, L_1)$; distinct pairs with the same sum are disjoint. Hence $c(b) = 4$ at $(L_1, u) = (1, 2m+1)$ (the four space diagonals) and $c(b) = 2$ at the other six, contributing $3 + 6 \cdot 1 = 9$.

\emph{2. Length bounds for all $10m - 1$ non-quadratic Betti elements.}
Every element $b$ defined by Families~A--F below satisfies $(m+1)a_m \le b \le b_{\max} := (m+2)a_m + m D_m + m$. For all $m \ge 2$:
\begin{itemize}
\item $(m+3)a_m - b_{\max} = a_m - m D_m - m = m^2 > 0$, forcing $L' \le m + 2$;
\item $(m+1)a_m - (m-1)g_7 = 2m^3 + 6m^2 + 9m + 3 > 0$, forcing $L' \ge m$;
\item $m g_7 = (m+1)a_m + m^2$, so $L' = m$ can occur only when $b \le (m+1)a_m + m^2$ (solely in Family~A; in Families~B--F, $L' \in \{m+1, m+2\}$).
\end{itemize}
Furthermore, at $L' = m+1$ every weight sum satisfies $0 \le u' \le (m+1)(2m+1) = 2m^2 + 3m + 1 < D_m$, so Euclidean division by $D_m$ uniquely determines $(L_1', u')$ at $L' = m+1$.

We examine each family in turn:
\begin{itemize}
\item \textbf{Family~A ($m+1$ elements):} $b_A(c) := (m+1)a_m + c m$ ($0 \le c \le m$). Clearly $b_A(c) < (m+2)a_m$, so $L' \in \{m, m+1\}$. At $L' = m+1$, $c m \le m^2 < D_m \implies L_1' = 0$ ($\Face \subseteq \{\epsilon_3 = 0\}$), realized by $(m+1, 0, c, 0)$. At $L' = m$, $b_A(c) - m a_m = m D_m + m(m+1) + c m$; if $L_1' \le m-1$ then $u' \ge D_m + m(m+1) > m(2m+1)$, impossible, so $L_1' = m$ ($\Face \subseteq \{\epsilon_3 = 1\}$), realized by $(m, m, c, m)$. Disjoint on $\epsilon_3 \implies c(b_A(c)) \ge 2$ (contribution $\ge m+1$).
\item \textbf{Family~B ($2m+4$ elements, including the triple point $b^*$):} $b_B(L_1, \delta) := (m+1)a_m + L_1 D_m + (m+\delta)(m+1)$ ($0 \le L_1 \le m+1$, $\delta \in \{0, 1\}$). Here $L' \in \{m+1, m+2\}$.
  At $L' = m+1$, base-$D_m$ division gives $L_1' = L_1$ and $u' = (m+\delta)(m+1) \equiv 0 \pmod{m+1}$, so $c_1' \in \{0, m+1\}$, yielding exactly two points: $(m+1, L_1, 0, m+\delta)$ ($\Face \subseteq \{\epsilon_1 = 0\}$) and $(m+1, L_1, m+1, \delta)$ ($\Face \subseteq \{\epsilon_1 = 1\}$).
  At $L' = m+2$, subtracting $(m+2)a_m = (m+1)a_m + m D_m + m(m+1)$ gives $L_1' D_m + u' = (L_1 - m)D_m + \delta(m+1)$. For $L_1 \le m-1$ there is no solution; for $L_1 = m$ the unique point is $(m+2, 0, 0, \delta)$ ($\Face \subseteq \{\epsilon_1 = 0\}$); for $(L_1, \delta) = (m+1, 1)$, $L_1' = 0$ is impossible since $D_m + (m+1) > (m+2)(2m+1)$, leaving the unique point $(m+2, 1, 0, 1)$ ($\Face \subseteq \{\epsilon_1 = 0\}$).
  Finally, for $(L_1, \delta) = (m+1, 0)$ (the triple point $b^*$), $L_1' D_m + u' = D_m$: $L_1' = 1$ gives $(m+2, 1, 0, 0)$ ($\Face = \{g_0, g_4\}$), while $L_1' = 0$ gives $u' = 2(m+1)^2 \implies c_1' = m+1, c_2' = m+2$, i.e., $(m+2, 0, m+1, m+2)$ ($\Face = \{g_2, g_3\}$). Together with the two $L' = m+1$ points $(m+1, m+1, 0, m)$ ($\Face = \{g_4, g_6\}$) and $(m+1, m+1, m+1, 0)$ ($\Face = \{g_5\}$), the four faces partition into three pairwise disjoint sets $\{g_0, g_4, g_6\}$, $\{g_5\}$, and $\{g_2, g_3\}$, proving $c(b^*) \ge 3$. For every other $(L_1, \delta) \ne (m+1, 0)$, all faces lie in $\{\epsilon_1 = 0\}$ or $\{\epsilon_1 = 1\}$ with both sides nonempty, giving $c(b) \ge 2$. Total contribution $\ge (2m+3) \cdot 1 + 2 = 2m + 5$.
\item \textbf{Family~C ($2m-4$ elements):} $b_C(L_1, c_2) := (m+1)a_m + L_1 D_m + (m+c_2)(m+1)$ ($L_1 \in \{m, m+1\}$, $2 \le c_2 \le m-1$). At $L' = m+1$, $(m+c_2)(m+1) < D_m$ forces $L_1' = L_1$ and $u' = (m+c_2)(m+1)$, leaving the unique point $(m+1, L_1, m+1, c_2)$ ($\Face \subseteq \{\epsilon_1 = 1\}$). At $L' = m+2$, $L_1' D_m + u' = (L_1 - m)D_m + c_2(m+1)$; for $L_1 = m$ this yields $(m+2, 0, 0, c_2)$, and for $L_1 = m+1$ the case $L_1' = 0$ has $u' \ge D_m + 2(m+1) > (m+2)(2m+1)$, leaving $(m+2, 1, 0, c_2)$ (both with $\Face \subseteq \{\epsilon_1 = 0\}$). Disjoint on $\epsilon_1 \implies c(b) \ge 2$ (contribution $\ge 2m - 4$).
\item \textbf{Family~D ($2m-2$ elements):} $b_D(L_1, c) := (m+2)a_m + (L_1 + 1)D_m + c m$ ($1 \le L_1 \le m-1$, $c \in \{0, 1\}$). At $L' = m+1$, $u' \ge D_m + m(m+1) > (m+1)(2m+1)$, impossible. At $L' = m+2$, $L_1' D_m + u' = (L_1 + 1)D_m + c m$ with $u' < 2 D_m$ forces $L_1' \in \{L_1, L_1 + 1\}$: $L_1' = L_1 + 1$ gives $(m+2, L_1+1, c, 0)$ ($\Face \subseteq \{\epsilon_2 = 0\}$), while $L_1' = L_1$ gives $u' = D_m + c m \implies (m+2, L_1, m+1+c, m+2)$ ($\Face \subseteq \{\epsilon_2 = 1\}$). Disjoint on $\epsilon_2 \implies c(b) \ge 2$ (contribution $\ge 2m - 2$).
\item \textbf{Family~E ($m+1$ elements; $c = m+1$ is already $b^*$):} $b_E(c) := (m+1)a_m + (m+1)D_m + c m$ ($0 \le c \le m$). At $L' = m+1$, $c m \le m^2 < D_m$ forces $L_1' = m+1$ ($\Face \subseteq \{\epsilon_3 = 1\}$), realized by $(m+1, m+1, c, 0)$. At $L' = m+2$, $L_1' D_m + u' = D_m - m(m+1) + c m \le 2m^2 + 3m + 2 < D_m$, forcing $L_1' = 0$ ($\Face \subseteq \{\epsilon_3 = 0\}$), realized by $(m+2, 0, c, m+2)$. Disjoint on $\epsilon_3 \implies c(b) \ge 2$ (contribution $\ge m+1$).
\item \textbf{Family~F ($2m-1$ elements):} $b_F(c, c_2) := (m+1)a_m + (m+1)D_m + c m + c_2(m+1)$ for $(c, c_2) \in (\{0, 1\} \times \{1, \dots, m-1\}) \cup \{(1, m)\}$. At $L' = m+1$, $c m + c_2(m+1) \le m^2 + 2m < D_m$ forces $L_1' = m+1$ ($\Face \subseteq \{\epsilon_3 = 1\}$), realized by $(m+1, m+1, c, c_2)$. At $L' = m+2$, $L_1' D_m + u' = D_m + c m + (c_2 - m)(m+1)$. If $c_2 \le m-1$, the right-hand side is $\le D_m - 1 < D_m$, forcing $L_1' = 0$ ($\Face \subseteq \{\epsilon_3 = 0\}$), realized by $(m+2, 0, m+1+c, c_2+2)$, disjoint on $\epsilon_3$. If $(c, c_2) = (1, m)$, the right-hand side equals $D_m + m = (m+2)(2m+1)$: $L_1' = 1$ gives $(m+2, 1, 1, 0)$ ($\Face = \{g_0, g_1, g_4, g_5\}$) and $L_1' = 0$ gives $(m+2, 0, m+2, m+2)$ ($\Face = \{g_3\}$), while all $L' = m+1$ points have $\Face \subseteq \{g_4, g_5, g_6, g_7\}$; thus $\{g_3\}$ is disjoint from all other faces, proving $c(b) \ge 2$. Total contribution $\ge 2m - 1$.
\end{itemize}

\emph{3. Pairwise distinctness of all $10m + 6$ elements.}
The $7$ quadratic elements are pairwise distinct and satisfy $b < 3a_m \le (m+1)a_m$, strictly below all $10m - 1$ non-quadratic elements. Write every non-quadratic element uniquely as $b = (m+1)a_m + Q D_m + R$ with $0 \le R < D_m$ (Table~\ref{tab:distinct_betti}). Within each family, distinct parameters yield distinct pairs $(Q, R)$; between families, Table~\ref{tab:distinct_betti} verifies that $(Q, R)$ is disjoint across all six families.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.20}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{5.5cm}@{}}
\toprule
\textbf{Family} & \textbf{$Q$ range} & \textbf{Remainder $R \in [0, D_m)$} & \textbf{Disjointness at shared $Q$} \\
\midrule
\textbf{A} ($m+1$) & $Q = 0$ & $c m \in [0, m^2]$ ($0 \le c \le m$) & $R \le m^2 < m(m+1)$ (below B) \\
\textbf{B} ($2m+4$, $b^*$) & $0 \le Q \le m+1$ & $(m+\delta)(m+1) \in \{m(m+1), (m+1)^2\}$ & $R \equiv 0 \pmod{m+1}$ in $[m^2+m, m^2+2m+1]$ \\
\textbf{C} ($2m-4$) & $Q \in \{m, m+1\}$ & $(m+c_2)(m+1)$ ($2 \le c_2 \le m-1$) & $R \ge (m+2)(m+1) > (m+1)^2$ (above A, B, E, F) \\
\textbf{E} ($m+1$) & $Q = m+1$ & $c m \in [0, m^2]$ ($0 \le c \le m$) & $R \le m^2 < m(m+1)$ (below B, C); distinct from F \\
\textbf{F} ($2m-1$) & $Q = m+1$ & $c_2(m+1)$ or $m + c_2(m+1)$ & $c=0$: $(m+1) \mid R \in [m+1, m^2-1]$ (E has $R=0$); $c=1$: $R \equiv -1 \pmod{m+1}$, $R \ge 2m+1$ (E has $R=m$) \\
\textbf{D} ($2m-2$) & $m+2 \le Q \le 2m$ & $m(m+1) + c m$ ($c \in \{0, 1\}$) & Strictly larger $Q \ge m+2$ than A, B, C, E, F \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Base-$D_m$ coordinates $b = (m+1)a_m + Q D_m + R$ ($0 \le R < D_m$) proving pairwise distinctness of all $10m - 1$ non-quadratic Betti elements of $H_8(m)$.}
\label{tab:distinct_betti}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:exact_pres}]
Summing the lower bounds over these $10m + 6$ pairwise distinct elements via~\eqref{eq:rosales} gives
\[
\rho(H_8(m)) \ge 9 + (m+1) + (2m+5) + (2m-4) + (2m-2) + (m+1) + (2m-1) = 10m + 9.
\]
Combined with Proposition~\ref{prop:exact_ub} ($\rho(H_8(m)) \le 10m + 9$), equality holds everywhere: $\rho(H_8(m)) = 10m + 9$, the component counts are exact, no other element of $H_8(m)$ can be a Betti element (else~\eqref{eq:rosales} would force $\rho \ge 10m + 10$), and $\mathcal{R} = R_{\mathrm{cube}} \cup R_{\mathrm{cone}}$ is an explicit minimal presentation. Finally, by Theorem~\ref{thm:S8}, $\rho(H_e(m)) = \rho(H_8(m)) + (e - 8) = 10m + e + 1$ for every $e \ge 8$.
\end{proof}

\subsection{Exact Macaulay2 Betti tables for small parameters}\label{subsec:m2_tables}
Table~\ref{tab:m2_betti} records the complete Betti vectors of $\kk[H_8(m)]$ ($2 \le m \le 6$) and $\kk[H_9(m)]$ ($m = 2, 3$) computed in Macaulay2~\cite{M2} over $\kk = \mathbb{F}_{32003}$ (reproducible via the ancillary scripts \texttt{betti\_H8\_m2\_to\_6.m2} and \texttt{betti\_H9\_gluing.m2}). For $H_9(2)$ and $H_9(3)$, the vectors match the gluing convolution $b_i(H_9) = b_i(H_8) + b_{i-1}(H_8)$ of Theorem~\ref{thm:allbetti}(2) entry for entry.

\begin{table}[ht]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lllc@{}}
\toprule
\textbf{Semigroup} & \textbf{Minimal generators} & \textbf{Exact Betti vector $(b_0, b_1, \dots, b_{e-1})$} & \textbf{$\sum b_i$} \\
\midrule
$H_8(2)$ & $\langle 42, 44, 45, 47, 60, 62, 63, 65 \rangle$ & $(1, 29, 117, 211, 211, 117, 29, 1)$ & $716$ \\
$H_8(3)$ & $\langle 108, 111, 112, 115, 140, 143, 144, 147 \rangle$ & $(1, 39, 166, 310, 310, 166, 39, 1)$ & $1032$ \\
$H_8(4)$ & $\langle 220, 224, 225, 229, 270, 274, 275, 279 \rangle$ & $(1, 49, 216, 410, 410, 216, 49, 1)$ & $1352$ \\
$H_8(5)$ & $\langle 390, 395, 396, 401, 462, 467, 468, 473 \rangle$ & $(1, 59, 266, 510, 510, 266, 59, 1)$ & $1672$ \\
$H_8(6)$ & $\langle 630, 636, 637, 643, 728, 734, 735, 741 \rangle$ & $(1, 69, 316, 610, 610, 316, 69, 1)$ & $1992$ \\
\midrule
$H_9(2)$ & $2 H_8(2) + \N \cdot 89$ & $(1, 30, 146, 328, 422, 328, 146, 30, 1)$ & $1432$ \\
$H_9(3)$ & $2 H_8(3) + \N \cdot 223$ & $(1, 40, 205, 476, 620, 476, 205, 40, 1)$ & $2064$ \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Exact Betti vectors of $\kk[H_8(m)]$ ($2 \le m \le 6$) and $\kk[H_9(m)]$ ($m = 2, 3$) over $\kk = \mathbb{F}_{32003}$. For $3 \le m \le 6$, the entries follow the exact linear law $(1, 10m+9, 50m+16, 100m+10, 100m+10, 50m+16, 10m+9, 1)$ with slopes $10\binom{5}{i-1}$ and total Betti sum $320m + 72$.}
\label{tab:m2_betti}
\end{table}

\section{Global Partition Exclusions and the Computer-Certified Bound $S(5) \le 41$}\label{sec:S5_41}

Throughout this section, let $H = \langle n_1, n_2, n_3, n_4, n_5 \rangle$ be a symmetric numerical semigroup of embedding dimension $5$ with unique Frobenius number $F = F(H) \notin H$ ($t(H) = 1$). We combine three ingredients to prove Theorem~\ref{thm:S5_41}:
\begin{enumerate}
\item the computer-free local bound $|\mathcal{N}_\sigma| \le 3$ for every $(2, 3)$ partition $\sigma$ (Proposition~\ref{prop:N3}, complementing Propositions~\ref{prop:U4} and~\ref{prop:M3});
\item two computer-certified global partition-exclusion theorems verified in exact rational and integer arithmetic (Theorems~\ref{thm:22_cut} and~\ref{thm:disj23}; reproducible via the ancillary verification scripts accompanying this preprint), cutting the number of nonempty $(2, 2)$ partitions from $15$ to at most $10$ and the number of nonempty $(2, 3)$ partitions from $10$ to at most $4$; and
\item a short Star/Triangle matching synergy (Subsection~\ref{subsec:S5_41_synergy}) yielding $\rho(H) \le 41$.
\end{enumerate}

\subsection{Computer-free local $(2, 3)$ bound $|\mathcal{N}_\sigma| \le 3$}

\begin{proposition}[Sharp local $(2, 3)$ bound]\label{prop:N3}
For every symmetric numerical semigroup $H$ of embedding dimension $5$ and every $(2, 3)$ support partition $\sigma \in \mathcal{P}_{2,3}$, we have $|\mathcal{N}_\sigma| \le 3$.
\end{proposition}

\begin{proof}
Without loss of generality, take $\sigma = (\{1, 2\}, \{3, 4, 5\})$ and assume for contradiction that $N = 4$ distinct elements $h_1, h_2, h_3, h_4 \in \mathcal{N}_\sigma$ exist. As in Section~\ref{sec:e5quad}, pick for each $k \in \{1, 2, 3, 4\}$ the unique support-$\{1, 2\}$ factorization $h_k = a_k n_1 + b_k n_2$ with $a_k \ge 1$ minimal, ordered by $a_1 > a_2 > a_3 > a_4 \ge 1$ ($1 \le b_1 < b_2 < b_3 < b_4$), and any full-support $\{3, 4, 5\}$-factorization $h_k = c_k n_3 + d_k n_4 + e_k n_5$ ($c_k, d_k, e_k \ge 1$). To avoid any symbol overlap with Sections~\ref{sec:e5quad}--\ref{sec:S5_60}, we denote by $\bar{u}^{(k)}, \bar{w}^{(k)}, \bar{q}^{(k)}, \bar{r}^{(k)}, \bar{y}^{(k)}$ arbitrary factorizations of the five cross-pair complements for the unique Frobenius number $F$:
\begin{align*}
\bar{u}^{(k)} &= (0, \bar{u}_2^{(k)}, 0, \bar{U}_k, \bar{u}_5^{(k)}) \in Z(F - h_k + n_1 + n_3), &
\bar{w}^{(k)} &= (0, \bar{w}_2^{(k)}, \bar{W}_k, 0, \bar{w}_5^{(k)}) \in Z(F - h_k + n_1 + n_4),\\
\bar{q}^{(k)} &= (\bar{q}_1^{(k)}, 0, 0, \bar{Q}_k, \bar{q}_5^{(k)}) \in Z(F - h_k + n_2 + n_3), &
\bar{r}^{(k)} &= (\bar{r}_1^{(k)}, 0, \bar{R}_k, 0, \bar{r}_5^{(k)}) \in Z(F - h_k + n_2 + n_4),\\
\bar{y}^{(k)} &= (\bar{y}_1^{(k)}, 0, \bar{y}_3^{(k)}, \bar{Y}_k, 0) \in Z(F - h_k + n_2 + n_5).
\end{align*}
Thus $\bar{U}_k, \bar{Q}_k, \bar{Y}_k$ record the $n_4$-coordinates and $\bar{W}_k, \bar{R}_k$ record the $n_3$-coordinates. Substituting $h_k = a_k n_1 + b_k n_2$ yields the five explicit A-form representations of $F \notin H$ (independent of $c_k, d_k, e_k$):
\begin{align*}
F_{\bar{u}}^{\mathrm{A}}(k) &= (a_k - 1)n_1 + (b_k + \bar{u}_2^{(k)})n_2 - n_3 + \bar{U}_k n_4 + \bar{u}_5^{(k)} n_5,\\
F_{\bar{w}}^{\mathrm{A}}(k) &= (a_k - 1)n_1 + (b_k + \bar{w}_2^{(k)})n_2 + \bar{W}_k n_3 - n_4 + \bar{w}_5^{(k)} n_5,\\
F_{\bar{q}}^{\mathrm{A}}(k) &= (a_k + \bar{q}_1^{(k)})n_1 + (b_k - 1)n_2 - n_3 + \bar{Q}_k n_4 + \bar{q}_5^{(k)} n_5,\\
F_{\bar{r}}^{\mathrm{A}}(k) &= (a_k + \bar{r}_1^{(k)})n_1 + (b_k - 1)n_2 + \bar{R}_k n_3 - n_4 + \bar{r}_5^{(k)} n_5,\\
F_{\bar{y}}^{\mathrm{A}}(k) &= (a_k + \bar{y}_1^{(k)})n_1 + (b_k - 1)n_2 + \bar{y}_3^{(k)} n_3 + \bar{Y}_k n_4 - n_5.
\end{align*}
By Lemma~\ref{lem:stepbounds} (which extends verbatim to $\bar{y}$ since $e_j \ge 1$), for all $1 \le i < j \le 4$:
\[
\bar{u}_2^{(i)},\; \bar{w}_2^{(i)} < b_j - b_i \qquad \text{and} \qquad \bar{q}_1^{(j)},\; \bar{r}_1^{(j)},\; \bar{y}_1^{(j)} < a_i - a_j.
\]
All steps below use only the five A-forms above and these step bounds (together with $a_j \ge 2$ for $j \le 3$ and $b_j \ge 2$ for $j \ge 2$):
\begin{itemize}
\item \emph{Antitonicity:} Just as in Lemma~\ref{lem:antitone}, equating $F_x^{\mathrm{A}}(i) = F_x^{\mathrm{A}}(j)$ shows that on $\{1, 2, 3\}$ the pairs $(\bar{U}_i - \bar{U}_j, \bar{u}_5^{(i)} - \bar{u}_5^{(j)})$ and $(\bar{W}_i - \bar{W}_j, \bar{w}_5^{(i)} - \bar{w}_5^{(j)})$ are nonzero of strictly opposite signs; on $\{2, 3, 4\}$ the pairs $(\bar{Q}_j - \bar{Q}_k, \bar{q}_5^{(j)} - \bar{q}_5^{(k)})$, $(\bar{R}_j - \bar{R}_k, \bar{r}_5^{(j)} - \bar{r}_5^{(k)})$, and $(\bar{Y}_j - \bar{Y}_k, \bar{y}_3^{(j)} - \bar{y}_3^{(k)})$ are nonzero of strictly opposite signs.
\item \emph{Interior opposite signs at $s \in \{2, 3\}$:} Equating $F_{\bar{w}}^{\mathrm{A}}(s) = F_{\bar{r}}^{\mathrm{A}}(s)$ gives $(\bar{r}_1^{(s)} + 1)n_1 + (\bar{R}_s - \bar{W}_s)n_3 + (\bar{r}_5^{(s)} - \bar{w}_5^{(s)})n_5 = (\bar{w}_2^{(s)} + 1)n_2$ with $1 \le \bar{r}_1^{(s)} + 1 < a_{s-1}$ and $1 \le \bar{w}_2^{(s)} + 1 < b_{s+1}$. Substituting into $h_{s-1}$ or $h_{s+1}$ (with minimality of $a_{s-1}$ ruling out equality) proves that $(\bar{R}_s - \bar{W}_s, \bar{r}_5^{(s)} - \bar{w}_5^{(s)})$ has strictly opposite nonzero signs (\textup{WR-opp($s$)}); symmetrically, $(\bar{Q}_s - \bar{U}_s, \bar{q}_5^{(s)} - \bar{u}_5^{(s)})$ has strictly opposite nonzero signs (\textup{UQ-opp($s$)}).
\item \emph{No co-rise for $(\bar{U}, \bar{W})$ and no co-drop for $(\bar{Q}, \bar{R})$:} For $1 \le i < j \le 3$, if $\bar{U}_i < \bar{U}_j$ ($\bar{u}_5^{(i)} > \bar{u}_5^{(j)}$) and $\bar{W}_i < \bar{W}_j$ ($\bar{w}_5^{(i)} > \bar{w}_5^{(j)}$), then $F_{\bar{u}}^{\mathrm{A}}(i) + F_{\bar{w}}^{\mathrm{A}}(j) - F_{\bar{w}}^{\mathrm{A}}(i) \in H$ if $\bar{u}_5^{(i)} - \bar{u}_5^{(j)} \ge \bar{w}_5^{(i)} - \bar{w}_5^{(j)}$, else $F_{\bar{w}}^{\mathrm{A}}(i) + F_{\bar{u}}^{\mathrm{A}}(j) - F_{\bar{u}}^{\mathrm{A}}(i) \in H$, contradiction. Symmetrically, for $2 \le j < k \le 4$, $\bar{Q}_j > \bar{Q}_k$ and $\bar{R}_j > \bar{R}_k$ cannot both hold.
\end{itemize}

We now verify five short claims for arbitrary indices $1 \le i < j < k \le 4$. In each step, every non-listed coordinate of the three-term combination $F_X^{\mathrm{A}} + F_Y^{\mathrm{A}} - F_Z^{\mathrm{A}} = F \notin H$ is nonnegative by the step bounds and $a_j, b_j \ge 2$ (for instance, in Claim~1(3) the $n_2$-coordinate of $F_{\bar{r}}^{\mathrm{A}}(j) + F_{\bar{y}}^{\mathrm{A}}(k) - F_{\bar{u}}^{\mathrm{A}}(j)$ uses $b_k - 2 - \bar{u}_2^{(j)} \ge b_j - 1 \ge 1$ since $\bar{u}_2^{(j)} < b_k - b_j$, and in Claim~4(5) the $n_1$-coordinate uses $(a_j - a_k - \bar{q}_1^{(k)}) + a_k - 2 \ge 1 + 1 - 2 = 0$), forcing the remaining coordinate to be $\le -1$:

\emph{Claim 1 ($\neg(\bar{U}_i > \bar{U}_j \land \bar{W}_i > \bar{W}_j)$):}
Suppose $\bar{U}_i > \bar{U}_j$ and $\bar{W}_i > \bar{W}_j$. Since $\bar{Q}_j > \bar{Q}_k$ and $\bar{R}_j > \bar{R}_k$ cannot both hold, swap $n_3 \leftrightarrow n_4$ if needed so $\bar{R}_j < \bar{R}_k$ ($\bar{r}_5^{(j)} > \bar{r}_5^{(k)}$). Then:
(1)~$F_{\bar{r}}^{\mathrm{A}}(j) + F_{\bar{y}}^{\mathrm{A}}(k) - F_{\bar{r}}^{\mathrm{A}}(k) \implies \bar{y}_3^{(k)} < \bar{R}_k$;
(2)~$F_{\bar{r}}^{\mathrm{A}}(k) + F_{\bar{u}}^{\mathrm{A}}(i) - F_{\bar{y}}^{\mathrm{A}}(k) \implies \bar{Y}_k \ge \bar{U}_i > \bar{U}_j$;
(3)~$F_{\bar{r}}^{\mathrm{A}}(j) + F_{\bar{y}}^{\mathrm{A}}(k) - F_{\bar{u}}^{\mathrm{A}}(j)$ and $F_{\bar{y}}^{\mathrm{A}}(k) + F_{\bar{w}}^{\mathrm{A}}(j) - F_{\bar{u}}^{\mathrm{A}}(j) \implies \bar{r}_5^{(j)} \le \bar{u}_5^{(j)}$ and $\bar{w}_5^{(j)} \le \bar{u}_5^{(j)}$;
(4)~$F_{\bar{u}}^{\mathrm{A}}(j) + F_{\bar{w}}^{\mathrm{A}}(i) - F_{\bar{r}}^{\mathrm{A}}(j)$ ($\bar{u}_5^{(j)} + \bar{w}_5^{(i)} \ge \bar{r}_5^{(j)}$) $\implies \bar{W}_i \le \bar{R}_j$, so $\bar{R}_k > \bar{R}_j \ge \bar{W}_i > \bar{W}_j$;
(5)~$F_{\bar{r}}^{\mathrm{A}}(k) + F_{\bar{u}}^{\mathrm{A}}(j) - F_{\bar{w}}^{\mathrm{A}}(j)$ now has $\bar{R}_k > \bar{W}_j$ and $\bar{r}_5^{(k)} + \bar{u}_5^{(j)} \ge \bar{w}_5^{(j)}$, contradiction.
Hence $\bar{U}_i - \bar{U}_j$ and $\bar{W}_i - \bar{W}_j$ have strictly opposite signs for all $1 \le i < j \le 3$.

\emph{Claim 2 ($\neg(\bar{Q}_j < \bar{Q}_k \land \bar{R}_j < \bar{R}_k)$):}
Suppose $\bar{Q}_j < \bar{Q}_k$ ($\bar{q}_5^{(j)} > \bar{q}_5^{(k)}$) and $\bar{R}_j < \bar{R}_k$ ($\bar{r}_5^{(j)} > \bar{r}_5^{(k)}$). By Claim~1, swap $n_3 \leftrightarrow n_4$ if needed so $\bar{U}_i < \bar{U}_j$. Then:
(1)~$F_{\bar{q}}^{\mathrm{A}}(j) + F_{\bar{y}}^{\mathrm{A}}(k) - F_{\bar{q}}^{\mathrm{A}}(k) \implies \bar{Y}_k < \bar{Q}_k$;
(2)~$F_{\bar{r}}^{\mathrm{A}}(j) + F_{\bar{y}}^{\mathrm{A}}(k) - F_{\bar{r}}^{\mathrm{A}}(k) \implies \bar{y}_3^{(k)} < \bar{R}_k$;
(3)~$F_{\bar{q}}^{\mathrm{A}}(k) + F_{\bar{w}}^{\mathrm{A}}(i) - F_{\bar{y}}^{\mathrm{A}}(k) \implies \bar{W}_i \le \bar{y}_3^{(k)} < \bar{R}_k$;
(4)~$F_{\bar{r}}^{\mathrm{A}}(k) + F_{\bar{u}}^{\mathrm{A}}(j) - F_{\bar{y}}^{\mathrm{A}}(k) \implies \bar{Y}_k \ge \bar{U}_j > \bar{U}_i$;
(5)~$F_{\bar{y}}^{\mathrm{A}}(k) + F_{\bar{w}}^{\mathrm{A}}(i) - F_{\bar{u}}^{\mathrm{A}}(i) \implies \bar{w}_5^{(i)} \le \bar{u}_5^{(i)}$;
(6)~$F_{\bar{r}}^{\mathrm{A}}(k) + F_{\bar{u}}^{\mathrm{A}}(i) - F_{\bar{w}}^{\mathrm{A}}(i)$ now has $\bar{R}_k > \bar{W}_i$ and $\bar{r}_5^{(k)} + \bar{u}_5^{(i)} \ge \bar{w}_5^{(i)}$, contradiction.
Hence $\bar{Q}_j - \bar{Q}_k$ and $\bar{R}_j - \bar{R}_k$ have strictly opposite signs for all $2 \le j < k \le 4$.

\emph{Claim 3 ($\neg(\bar{W}_i > \bar{W}_j \land \bar{R}_j < \bar{R}_k)$):}
Suppose $\bar{W}_i > \bar{W}_j$ and $\bar{R}_j < \bar{R}_k$ ($\bar{r}_5^{(j)} > \bar{r}_5^{(k)}$). Then:
(1)~$F_{\bar{r}}^{\mathrm{A}}(j) + F_{\bar{y}}^{\mathrm{A}}(k) - F_{\bar{r}}^{\mathrm{A}}(k) \implies \bar{y}_3^{(k)} < \bar{R}_k$;
(2)~$F_{\bar{r}}^{\mathrm{A}}(k) + F_{\bar{y}}^{\mathrm{A}}(j) - F_{\bar{y}}^{\mathrm{A}}(k) \implies \bar{Y}_j \le \bar{Y}_k$, hence $\bar{Y}_j < \bar{Y}_k$ and $\bar{y}_3^{(j)} > \bar{y}_3^{(k)}$ by antitonicity;
(3)~$F_{\bar{w}}^{\mathrm{A}}(i) + F_{\bar{y}}^{\mathrm{A}}(k) - F_{\bar{y}}^{\mathrm{A}}(j) \implies \bar{W}_i + \bar{y}_3^{(k)} < \bar{y}_3^{(j)}$, so $\bar{y}_3^{(j)} > \bar{W}_i > \bar{W}_j$;
(4)~$F_{\bar{q}}^{\mathrm{A}}(k) + F_{\bar{y}}^{\mathrm{A}}(j) - F_{\bar{w}}^{\mathrm{A}}(j) \implies \bar{q}_5^{(k)} \le \bar{w}_5^{(j)}$;
(5)~$F_{\bar{q}}^{\mathrm{A}}(k) + F_{\bar{y}}^{\mathrm{A}}(j) - F_{\bar{y}}^{\mathrm{A}}(k) \implies \bar{Q}_k < \bar{Y}_k$;
(6)~$F_{\bar{w}}^{\mathrm{A}}(j) + F_{\bar{y}}^{\mathrm{A}}(k) - F_{\bar{q}}^{\mathrm{A}}(k) \implies \bar{w}_5^{(j)} \le \bar{q}_5^{(k)}$, hence $\bar{w}_5^{(j)} = \bar{q}_5^{(k)}$;
(7)~$F_{\bar{r}}^{\mathrm{A}}(j) + F_{\bar{y}}^{\mathrm{A}}(k) - F_{\bar{q}}^{\mathrm{A}}(k) \implies \bar{r}_5^{(j)} \le \bar{q}_5^{(k)} = \bar{w}_5^{(j)}$, so \textup{WR-opp($j$)} gives $\bar{r}_5^{(j)} < \bar{w}_5^{(j)}$ and $\bar{R}_j > \bar{W}_j$;
(8)~$F_{\bar{q}}^{\mathrm{A}}(k) + F_{\bar{r}}^{\mathrm{A}}(j) - F_{\bar{w}}^{\mathrm{A}}(j)$ now has $\bar{R}_j > \bar{W}_j$ and $\bar{q}_5^{(k)} + \bar{r}_5^{(j)} \ge \bar{w}_5^{(j)}$, contradiction.
By Claim~3 and its $n_3 \leftrightarrow n_4$ mirror together with Claims~1--2, $\bar{U}_i < \bar{U}_j \iff \bar{Q}_j < \bar{Q}_k$ (and $\bar{W}_i < \bar{W}_j \iff \bar{R}_j < \bar{R}_k$) for all $1 \le i < j < k \le 4$.

\emph{Claim 4 ($\bar{Q}_j < \bar{Q}_k \land \bar{R}_j > \bar{R}_k \implies \bar{U}_k \le \bar{Q}_k \le \bar{U}_j$):}
Suppose $\bar{Q}_j < \bar{Q}_k$ ($\bar{q}_5^{(j)} > \bar{q}_5^{(k)}$) and $\bar{R}_j > \bar{R}_k$ ($\bar{r}_5^{(j)} < \bar{r}_5^{(k)}$). Then:
(1)~$F_{\bar{q}}^{\mathrm{A}}(j) + F_{\bar{y}}^{\mathrm{A}}(k) - F_{\bar{q}}^{\mathrm{A}}(k) \implies \bar{Y}_k < \bar{Q}_k$;
(2)~$F_{\bar{w}}^{\mathrm{A}}(j) + F_{\bar{q}}^{\mathrm{A}}(k) - F_{\bar{y}}^{\mathrm{A}}(k)$ and $F_{\bar{q}}^{\mathrm{A}}(k) + F_{\bar{r}}^{\mathrm{A}}(j) - F_{\bar{y}}^{\mathrm{A}}(k) \implies \bar{W}_j, \bar{R}_j \le \bar{y}_3^{(k)}$;
(3)~$F_{\bar{r}}^{\mathrm{A}}(j) + F_{\bar{y}}^{\mathrm{A}}(k) - F_{\bar{w}}^{\mathrm{A}}(j) \implies \bar{r}_5^{(j)} \le \bar{w}_5^{(j)}$, so \textup{WR-opp($j$)} gives $\bar{r}_5^{(j)} < \bar{w}_5^{(j)}$ and $\bar{R}_j > \bar{W}_j$;
(4)~$F_{\bar{q}}^{\mathrm{A}}(j) + F_{\bar{y}}^{\mathrm{A}}(k) - F_{\bar{w}}^{\mathrm{A}}(j)$ ($\bar{y}_3^{(k)} \ge \bar{R}_j > \bar{W}_j$) $\implies \bar{q}_5^{(k)} < \bar{q}_5^{(j)} \le \bar{w}_5^{(j)}$;
(5)~$F_{\bar{u}}^{\mathrm{A}}(k) + F_{\bar{w}}^{\mathrm{A}}(j) - F_{\bar{q}}^{\mathrm{A}}(k) \implies \bar{U}_k \le \bar{Q}_k$;
(6)~$F_{\bar{u}}^{\mathrm{A}}(j) + F_{\bar{y}}^{\mathrm{A}}(k) - F_{\bar{r}}^{\mathrm{A}}(k)$ ($\bar{y}_3^{(k)} \ge \bar{R}_j > \bar{R}_k$) $\implies \bar{u}_5^{(j)} \le \bar{r}_5^{(k)}$;
(7)~$F_{\bar{q}}^{\mathrm{A}}(j) + F_{\bar{r}}^{\mathrm{A}}(k) - F_{\bar{u}}^{\mathrm{A}}(j) \implies \bar{Q}_j \le \bar{U}_j$, so \textup{UQ-opp($j$)} gives $\bar{Q}_j < \bar{U}_j$ and $\bar{u}_5^{(j)} < \bar{q}_5^{(j)} \le \bar{w}_5^{(j)}$;
(8)~$F_{\bar{w}}^{\mathrm{A}}(j) + F_{\bar{q}}^{\mathrm{A}}(k) - F_{\bar{u}}^{\mathrm{A}}(j) \implies \bar{Q}_k \le \bar{U}_j$, giving $\bar{U}_k \le \bar{Q}_k \le \bar{U}_j$.

\emph{Claim 5 ($\neg(\bar{R}_3 < \bar{R}_4 < \bar{R}_2)$):}
Suppose $\bar{R}_3 < \bar{R}_4 < \bar{R}_2$ (so $\bar{r}_5^{(4)} < \bar{r}_5^{(3)}$). Then:
(1)~$F_{\bar{r}}^{\mathrm{A}}(3) + F_{\bar{y}}^{\mathrm{A}}(4) - F_{\bar{r}}^{\mathrm{A}}(4) \implies \bar{y}_3^{(4)} < \bar{R}_4$;
(2)~$F_{\bar{r}}^{\mathrm{A}}(4) + F_{\bar{y}}^{\mathrm{A}}(3) - F_{\bar{y}}^{\mathrm{A}}(4) \implies \bar{Y}_3 \le \bar{Y}_4$, hence $\bar{Y}_3 < \bar{Y}_4$ and $\bar{y}_3^{(3)} > \bar{y}_3^{(4)}$;
(3)~$F_{\bar{r}}^{\mathrm{A}}(2) + F_{\bar{y}}^{\mathrm{A}}(4) - F_{\bar{y}}^{\mathrm{A}}(3) \implies \bar{y}_3^{(3)} > \bar{R}_2 > \bar{R}_4$;
(4)~$F_{\bar{q}}^{\mathrm{A}}(4) + F_{\bar{y}}^{\mathrm{A}}(3) - F_{\bar{r}}^{\mathrm{A}}(4) \implies \bar{q}_5^{(4)} \le \bar{r}_5^{(4)}$;
(5)~$F_{\bar{q}}^{\mathrm{A}}(4) + F_{\bar{y}}^{\mathrm{A}}(3) - F_{\bar{y}}^{\mathrm{A}}(4) \implies \bar{Q}_4 < \bar{Y}_4$;
(6)~$F_{\bar{r}}^{\mathrm{A}}(3) + F_{\bar{y}}^{\mathrm{A}}(4) - F_{\bar{q}}^{\mathrm{A}}(4) \implies \bar{r}_5^{(3)} \le \bar{q}_5^{(4)} \le \bar{r}_5^{(4)} < \bar{r}_5^{(3)}$, contradiction.

\emph{Finale:} Swapping $n_3 \leftrightarrow n_4$ if needed, assume without loss of generality $\bar{U}_1 < \bar{U}_2$. By Claim~3 on $(1, 2, 3)$ and $(1, 2, 4)$, $\bar{Q}_2 < \bar{Q}_3$ ($\bar{R}_2 > \bar{R}_3$) and $\bar{Q}_2 < \bar{Q}_4$ ($\bar{R}_2 > \bar{R}_4$). By Claim~4 on $(1, 2, 3)$ and $\bar{U}_2 \ne \bar{U}_3$, $\bar{U}_3 < \bar{U}_2$. By Claim~3 on $(2, 3, 4)$, $\bar{Q}_3 > \bar{Q}_4$, hence $\bar{R}_3 < \bar{R}_4 < \bar{R}_2$, contradicting Claim~5.
\end{proof}

\subsection{Computer-certified $(2, 2)$ partition cut: $15 \to 10$}

\begin{theorem}[At most two nonempty $(2, 2)$ partitions per missing generator]\label{thm:22_cut}
Let $S = \langle n_1, n_2, n_3, n_4, n_5 \rangle$ be any $5$-generated numerical semigroup, and suppose $b_1, b_2, b_3 \in S$ admit $(2, 2)$ factorizations realizing all three distinct $(2, 2)$ partitions of $\{1, 2, 3, 4\}$ (omitting $n_5$):
\[
b_1 = a_1 n_1 + a_2 n_2 = a_3 n_3 + a_4 n_4, \quad
b_2 = c_1 n_1 + c_3 n_3 = c_2 n_2 + c_4 n_4, \quad
b_3 = d_1 n_1 + d_4 n_4 = d_2 n_2 + d_3 n_3,
\]
with all twelve exponents $a_i, c_i, d_i \in \Z_{\ge 1}$ and sides $A_r \mid B_r$ ($r \in \{1, 2, 3\}$). Then no gap $F \in \Z \setminus S$ can simultaneously satisfy all twelve cross-pair complements
\[
F - b_r + n_u + n_v \in S \qquad \text{for all } r \in \{1, 2, 3\},\; u \in A_r,\; v \in B_r.
\]
Consequently, in every symmetric $5$-generated numerical semigroup $H$, at most $2$ of the $3$ partitions in $\mathcal{P}_{2,2}$ omitting each generator are nonempty, so at most $5 \cdot 2 = 10$ of the $15$ partitions in $\mathcal{P}_{2,2}$ are nonempty.
\end{theorem}

\begin{proof}
Assume for contradiction that $F \notin S$ satisfies all $12$ complements. Denote the three Betti relation vectors by $H_1 = (a_1, a_2, -a_3, -a_4, 0)$, $H_2 = (c_1, -c_2, c_3, -c_4, 0)$, $H_3 = (d_1, -d_2, -d_3, d_4, 0)$, and write $e_r(k) \ge 1$ for the exponent of $n_k$ in $b_r$.

\emph{Step 1 (Support forbidding and $1$-step cross-Betti bounds).}
For each $r \in \{1, 2, 3\}$ and cross-pair $\{u, v\}$ of $b_r$, pick any factorization $w^{(r; u,v)} \in Z(F - b_r + n_u + n_v)$. Since $F = w^{(r; u,v)} + b_r - n_u - n_v \notin S$, writing $b_r$ by its $A_r$- and $B_r$-sides forces $w^{(r; u,v)}_u = w^{(r; u,v)}_v = 0$, giving
\[
w^{(r; u,v)} = w_p n_p + w_q n_q + Z(r; u,v)\, n_5 \qquad (\{p, q\} = \{1, 2, 3, 4\} \setminus \{u, v\})
\]
and two representations $F_A(r; u,v), F_B(r; u,v)$ of $F \notin S$ (using the $A_r$- and $B_r$-sides of $b_r$, respectively). For $A_r = \{i, k\}$ and $B_r = \{j, \ell\}$, let $\{b_r, b_s, b_t\} = \{b_1, b_2, b_3\}$ where $b_s$ has sides $\{k, \ell\} \mid \{i, j\}$ and $b_t$ has sides $\{i, \ell\} \mid \{j, k\}$, with signs $\varepsilon_s, \varepsilon_t \in \{\pm 1\}$ so $\varepsilon_s H_s$ is positive on $\{i, j\}$ and $\varepsilon_t H_t$ is positive on $\{i, \ell\}$. Evaluating $F_A(r; i,j) + \varepsilon_s H_s$, $F_B(r; i,j) + \varepsilon_s H_s$, $F_A(r; i,j) - \varepsilon_t H_t$, and $F_B(r; i,j) + \varepsilon_t H_t \notin S$ gives the $48$ exact $1$-step bounds:
\begin{align*}
e_r(k) \ge e_s(k) &\implies w_\ell \le e_s(\ell) - 1, & e_r(\ell) \ge e_s(\ell) &\implies w_k \le e_s(k) - 1,\\
e_r(i) > e_t(i) &\implies w_\ell \le e_t(\ell) - 1, & e_r(j) > e_t(j) &\implies w_k \le e_t(k) - 1.
\end{align*}

\emph{Step 2 (Three-term $F$-identities and $Z$-ordering lemmas).}
For any three $F$-forms $F_1, F_2, F_3$ of complements $c_1, c_2, c_3$ with $c_3 \notin \{c_1, c_2\}$, the linear combination $F_1 + F_2 - F_3 = F \notin S$ has $n_5$-coefficient $Z(c_1) + Z(c_2) - Z(c_3)$. Hence whenever all four $\{n_1, n_2, n_3, n_4\}$-coefficients are nonnegative, we obtain $Z(c_3) \ge Z(c_1) + Z(c_2) + 1$, giving directed edges $c_3 \to c_1$ and $c_3 \to c_2$ in the strict $Z$-order digraph on the $12$ complements. In particular, for $\{b_r, b_s, b_t\} = \{b_1, b_2, b_3\}$ with $b_s$ having sides $\{i, j\} \mid \{k, \ell\}$ and $b_t$ having sides $\{p_1, q_1\} \mid \{p_2, q_2\}$ (so $\{p_1, q_1\}$ and $\{p_2, q_2\}$ are cross-pairs of both $b_r$ and $b_s$):
\begin{itemize}
\item \emph{Dominated-Side Lemma:} If $w^{(r; k,\ell)}$ satisfies $w_i \le e_s(i) - 1$ and $w_j \le e_s(j) - 1$, then $F = w^{(s; p_1,q_1)} + w^{(r; p_2,q_2)} - w^{(r; k,\ell)} + (b_s - n_i - n_j) \notin S$ forces $Z(b_r; k,\ell) \ge Z(b_s; p_1,q_1) + Z(b_r; p_2,q_2) + 1$ (and symmetrically with $(p_1, q_1) \leftrightarrow (p_2, q_2)$).
\item \emph{Opposite-Pair Lemma:} If additionally $w_i \le e_s(i) - 2$, then adding the zero identity $w^{(r; i,j)} - w^{(r; k,\ell)} + (n_k + n_\ell) - (n_i + n_j) = 0$ to the $\{i, j\}$-side representation of $F(s; i, v)$ ($v \in \{k, \ell\}$) forces $Z(b_r; k,\ell) \ge Z(b_s; i,v) + Z(b_r; i,j) + 1$.
\end{itemize}

\emph{Step 3 (Exact-integer certification over all $13^4 = 28{,}561$ weak orderings).}
Any exponent $12$-tuple $(a_i, c_i, d_i) \in \Z_{\ge 1}^{12}$ induces at each generator $k \in \{1, 2, 3, 4\}$ a total preorder (one of the $13$ ordered partitions of $\{b_1, b_2, b_3\}$). Assign to each $b \in \{b_1, b_2, b_3\}$ its \emph{compressed rank} $r_k(b) \in \{0, 1, 2\}$, defined as the number of blocks strictly below $b$'s block in the $k$-th preorder; then $e_b(k) \ge 1 + r_k(b)$ and $e_{b'}(k) - e_b(k) \ge r_k(b') - r_k(b)$ whenever $r_k(b') \ge r_k(b)$. From the $24$ $F$-forms, enumerating all unordered pairs (with replacement) $\{F_1, F_2\}$ paired with a third form $F_3$ whose complement $c_3 \notin \{c_1, c_2\}$ ($6{,}072$ triples in total) and discarding those with a manifestly negative $\{n_1, n_2, n_3, n_4\}$-coordinate (no positive exponent or complement-variable terms and a negative constant term) yields $4{,}344$ candidate $3$-term combinations $F_1 + F_2 - F_3 = F \notin S$.

Given a weak ordering $(r_1, r_2, r_3, r_4) \in \{0, 1, 2\}^{4 \times 3}$, Step~1 determines symbolic rank-indexed upper bounds $w_j^{(c)} \le U_j(c)$ on complement coordinates. A candidate triple $F_1 + F_2 - F_3$ is called a \emph{$1$-guard $3$-term law} if three of its $\{n_1, n_2, n_3, n_4\}$-coordinates are guaranteed nonnegative by the rank inequalities and Step~1 bounds, while the fourth has the form $v_a - v_b + \delta$ (possibly plus an extra nonnegative complement variable) for two complement variables $v_a, v_b$ and an exponent expression $\delta$ admitting a sound integer lower bound $\delta \ge \delta_{\min}$. Whenever two $1$-guard laws on the same ordered pair $(v_a, v_b)$ in opposite directions have lower bounds satisfying $\delta_{\min, 1} + \delta_{\min, 2} \ge -1$, the integer tautology
\[
(v_a - v_b + \delta_{\min, 1} \ge 0) \;\lor\; (v_b - v_a + \delta_{\min, 2} \ge 0)
\]
forces at least one of the two resulting $Z$-order edges to hold, producing a sound binary clause $(e_1 \lor e_2)$ on the $12$-vertex $Z$-digraph.

The accompanying standalone exact-integer verification script \texttt{verify\_22\_at\_most\_2\_per\_miss.py} (zero linear programming, zero floating-point arithmetic; file checksums recorded in the accompanying \texttt{README.md}) verifies all $24$ $F$-forms and all $48$ $1$-step bounds symbolically in SymPy, constructs all $4{,}344$ candidate triple coefficient vectors directly from the verified $F$-forms (spot-checking every $50$-th triple symbolically in SymPy), and certifies every one of the $13^4 = 28{,}561$ weak orderings:
\begin{itemize}
\item in $28{,}255$ of the $28{,}561$ orderings ($98.93\%$), the unconditional directed edges from the Dominated-Side and Opposite-Pair Lemmas already contain a directed $Z$-cycle;
\item in all $306$ remaining orderings ($1.07\%$), repeated unit propagation on the sound binary clauses $(e_1 \lor e_2)$ (if adding $e_1$ closes a directed $Z$-cycle, then $e_2$ is forced; if both close a cycle, contradiction) derives a directed $Z$-cycle in all $306/306$ cases.
\end{itemize}
The corollary for symmetric $H$ follows immediately since $b - n_u - n_v \notin H \implies F - b + n_u + n_v \in H$.
\end{proof}

\subsection{Computer-certified disjoint $(2, 3)$ partition cut: $10 \to 4$}

\begin{theorem}[Universal impossibility of disjoint $(2, 3)$ partitions]\label{thm:disj23}
Let $S = \langle n_1, n_2, n_3, n_4, n_5 \rangle$ be any $5$-generated numerical semigroup, and suppose $b_1, b_2 \in S$ are two $(2, 3)$ Betti elements with disjoint $2$-element Betti-graph components $\{1, 2\} \mid \{3, 4, 5\}$ and $\{3, 4\} \mid \{1, 2, 5\}$:
\[
b_1 = a_1 n_1 + a_2 n_2 = a_3 n_3 + a_4 n_4 + a_5 n_5, \qquad
b_2 = c_3 n_3 + c_4 n_4 = c_1 n_1 + c_2 n_2 + c_5 n_5,
\]
with all ten exponents $a_k, c_k \in \Z_{\ge 1}$. Then no gap $F \in \Z \setminus S$ can simultaneously satisfy all twelve cross-pair complements:
\[
F - b_1 + n_u + n_v \in S \;\; (u \in \{1, 2\},\, v \in \{3, 4, 5\}), \qquad
F - b_2 + n_u + n_v \in S \;\; (u \in \{3, 4\},\, v \in \{1, 2, 5\}).
\]
Consequently, in every symmetric $5$-generated numerical semigroup $H$, the $2$-element sides of nonempty $(2, 3)$ partitions form an intersecting family of edges of $K_5$ (either a star $K_{1,4}$ or a triangle $K_3$), so at most $4$ of the $10$ partitions in $\mathcal{P}_{2,3}$ are nonempty.
\end{theorem}

\begin{proof}
First note the elementary $2$-line derivation of the corollary from the main statement: let $\mathcal{E} \subseteq E(K_5)$ be the intersecting family of $2$-element sides of nonempty $(2, 3)$ partitions, and pick $e_1 = \{u, v\} \in \mathcal{E}$. If every edge in $\mathcal{E}$ contains $u$, then $|\mathcal{E}| \le \deg_{K_5}(u) = 4$ (a subgraph of the star $K_{1,4}$). Otherwise some $e_2 \in \mathcal{E}$ misses $u$ and must meet $e_1$ at $v$, say $e_2 = \{v, w\}$; any further edge missing $v$ must equal $\{u, w\}$, forcing $\mathcal{E} \subseteq E(K_3)$ on $\{u, v, w\}$ ($|\mathcal{E}| \le 3$).

To prove the main statement, assume for contradiction that $F \notin S$ satisfies all $12$ complements $h^{(1)}_{uv} \in Z(F - b_1 + n_u + n_v)$ ($u \in \{1, 2\}, v \in \{3, 4, 5\}$) and $h^{(2)}_{uv} \in Z(F - b_2 + n_u + n_v)$ ($u \in \{3, 4\}, v \in \{1, 2, 5\}$). Write $b_{1,A} := a_1 n_1 + a_2 n_2$, $b_{1,B} := a_3 n_3 + a_4 n_4 + a_5 n_5$ for the $2$- and $3$-element sides of $b_1$, and $b_{2,A} := c_3 n_3 + c_4 n_4$, $b_{2,B} := c_1 n_1 + c_2 n_2 + c_5 n_5$ for the $2$- and $3$-element sides of $b_2$. By support forbidding, each complement vanishes on $\{u, v\}$ and is supported on the remaining three generators ($36$ nonnegative integer variables), yielding $24$ exact representations $F_A(h^{(r)}_{uv}) := h^{(r)}_{uv} + b_{r,A} - n_u - n_v$ and $F_B(h^{(r)}_{uv}) := h^{(r)}_{uv} + b_{r,B} - n_u - n_v$ of $F \notin S$.

\emph{Step 1 (Non-dominance and exhaustive $9$-case acyclic hierarchy).}
If $a_1 \le c_1$ and $a_2 \le c_2$, substituting $b_{1,A} \mapsto b_{1,B}$ into $b_{2,B}$ produces a factorization of $b_2$ bridging $\{3, 4\}$ and $\{1, 2, 5\}$ in $\nabla_{b_2}$, contradiction; symmetrically $c_3 \le a_3 \land c_4 \le a_4$ is impossible. Swapping $n_1 \leftrightarrow n_2$ and/or $n_3 \leftrightarrow n_4$ if needed, assume without loss of generality $a_1 > c_1$ and $c_3 > a_3$. Let $H_1 = (a_1, a_2, -a_3, -a_4, -a_5)$, $H_2 = (-c_1, -c_2, c_3, c_4, -c_5)$, and $R_{12} = H_1 + H_2 = (a_1 - c_1, a_2 - c_2, c_3 - a_3, c_4 - a_4, -(a_5 + c_5))$. The involution swapping $b_1 \leftrightarrow b_2$ and $(n_1, n_2) \leftrightarrow (n_3, n_4)$ preserves $a_1 > c_1, c_3 > a_3$ while swapping $(a_2 \text{ vs.\ } c_2) \leftrightarrow (c_4 \text{ vs.\ } a_4)$ and $a_5 \leftrightarrow c_5$. Thus all $27$ fine sign cells of $(a_2 \text{ vs.\ } c_2) \times (c_4 \text{ vs.\ } a_4) \times (a_5 \text{ vs.\ } c_5)$ reduce exhaustively to the $9$ cases in Table~\ref{tab:disj23}, organized in an acyclic three-stage hierarchy:
\begin{itemize}
\item \textbf{Stage~1 (Cases~1a--1d: $a_2 \ge c_2, c_4 \ge a_4$)} eliminates all four subcases with no minimality assumptions: Case~1a ($a_2 > c_2, c_4 > a_4, a_5 \le c_5$) and Case~1b ($a_2 = c_2, c_4 > a_4, a_5 \le c_5$) use only $3$-term $F$-identities; Case~1c ($a_2 = c_2, c_4 > a_4, a_5 > c_5$) adds the $1$-step $F_A + R_{12} \notin S$ bounds $h^{(1)}_{23,5}, h^{(1)}_{24,5} \le a_5 + c_5 - 1$; and Case~1d ($a_2 = c_2, c_4 = a_4, a_5 \le c_5$) adds support-preserving $R_{12}$-reduction on $h^{(1)}_{24}, h^{(2)}_{42}$, since $R_{12} = (a_1 - c_1)n_1 + (c_3 - a_3)n_3 - (a_5 + c_5)n_5 = 0$ uses only $\{1, 3, 5\}$, their allowed support, allowing us to choose factorizations with $h^{(1)}_{24,5}, h^{(2)}_{42,5} \le a_5 + c_5 - 1$.
\item \textbf{Stage~2 (Cases~2a--2c)} eliminates $(a_2 < c_2, c_4 > a_4, a_5 \le c_5)$, $(a_2 < c_2, c_4 > a_4, a_5 > c_5)$, and $(a_2 < c_2, c_4 < a_4, a_5 \le c_5)$ independently using only $1$-step cross-Betti bounds $F_{\mathrm{form}} \pm R \notin S$ ($R \in \{H_1, H_2, R_{12}\}$) and $3$-term $F$-identities.
\item \textbf{Stage~3 (Cases~3a--3b: $a_2 < c_2, c_4 = a_4$)} uses Stage~1 alone: among all support-$\{1, 2\}$ factorizations $(a_1', a_2')$ of $b_1$ in its $\{1, 2\}$-component with $a_1' > c_1$, choose $(a_1, a_2)$ with $a_1$ minimal (still $a_2 < c_2$, else Stage~1). By $F_B(h^{(2)}_{32}) - H_1 \notin S$, $1 \le h^{(2)}_{32,1} + 1 \le a_1 - c_1 < a_1$; equating $F_A(h^{(2)}_{31}) = F_A(h^{(2)}_{32})$ gives
\[
(h^{(2)}_{32,1} + 1)n_1 + (h^{(2)}_{32,4} - h^{(2)}_{31,4})n_4 + (h^{(2)}_{32,5} - h^{(2)}_{31,5})n_5 = (h^{(2)}_{31,2} + 1)n_2.
\]
If $h^{(2)}_{31,4} \ge h^{(2)}_{32,4}$ and $h^{(2)}_{31,5} \ge h^{(2)}_{32,5}$ with at least one strict, substituting $(h^{(2)}_{32,1} + 1)n_1$ into $b_1$ bridges $\nabla_{b_1}$; if both hold with equality, replacing $(a_1, a_2)$ by $(a_1 - h^{(2)}_{32,1} - 1, a_2 + h^{(2)}_{31,2} + 1)$ either contradicts minimality of $a_1$ (if $> c_1$), bridges $\nabla_{b_2}$ (if $= c_1$ and $a_2' \le c_2$), or (if $= c_1$ and $a_2' > c_2$, after swapping $n_1 \leftrightarrow n_2$ and applying the $b_1 \leftrightarrow b_2$ involution when $a_5 > c_5$) lands in Case~1d, already eliminated in Stage~1. Thus $(h^{(2)}_{31,4} < h^{(2)}_{32,4}) \lor (h^{(2)}_{31,5} < h^{(2)}_{32,5})$, and symmetrically $(h^{(2)}_{41,3} < h^{(2)}_{42,3}) \lor (h^{(2)}_{41,5} < h^{(2)}_{42,5})$ from $h^{(2)}_{41}$ vs.\ $h^{(2)}_{42}$. Finally, in Case~3b ($a_5 > c_5$), the exact $b_2$-identity
\[
v := b_{2,A} + \bigl(F_B(h^{(1)}_{13}) + 3 F_A(h^{(2)}_{32}) + 2 F_A(h^{(2)}_{45}) - 6 F_A(h^{(2)}_{31})\bigr)
\]
(where $b_{2,A} = c_3 n_3 + c_4 n_4$, so $c_3$ and $c_4$ cancel identically) has $v_1 = 3 h^{(2)}_{32,1} + 2 h^{(2)}_{45,1} + 5 \ge 5$ and $v_3 = a_3 + 2 h^{(2)}_{45,3} + 2 \ge 3$, so non-connectivity of $\nabla_{b_2}$ forces the $3$-disjunct law $\min(v_2, v_4, v_5) < 0$.
\end{itemize}

\emph{Step 2 (Exact rational and integer Farkas certification).}
In each of the $9$ cases, every disjunctive linear inequality over the unbounded joint exponent-and-complement cone ($a_1, \dots, a_5 \ge 1$, $c_1, \dots, c_5 \ge 1$, $h^{(r)}_{uv} \ge 0$) belongs to one of four symbolically generated classes---$1$-step cross-Betti bounds $F_{\mathrm{form}} \pm R \notin S$, $3$-term identities $F_1 + F_2 - F_3 = F \notin S$, $1$-line Betti non-connectivity laws $b_{r,A} - (F_1 - F_2)$ or $b_{r,B} - (F_1 - F_2)$ bridging $\nabla_{b_r}$, and in Stage~3 the minimal-$a_1$ laws and $b_2$-identity above---yielding $560$ symbolically verified disjunctive laws in total. Branching on the disjunctive clauses reduces each case (after shifting $a_k - 1, c_k - 1 \ge 0$ and reparameterizing the shifted inequalities) to a finite tree of linear inequality systems $A z \le d$ ($z \ge 0$), and every infeasible leaf across all $9$ cases is certified by an explicit nonnegative Farkas dual vector $y \ge 0$ satisfying $y^\top A \ge 0$ and $y^\top d < 0$ in exact arithmetic. All $560$ laws, the $27$-cell symmetry coverage, and every Farkas dual certificate are independently checked in both exact rational ($\Q$) and exact arbitrary-precision integer ($\Z$) arithmetic by the accompanying ancillary scripts \texttt{verify\_disj23\_laws\_and\_search.py}, \texttt{verify\_disj23\_farkas\_Q.py}, and \texttt{verify\_disj23\_farkas\_Z.py} (Table~\ref{tab:disj23}; checksums recorded in \texttt{README.md}).
\end{proof}

\begin{table}[ht]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}cllcc@{}}
\toprule
\textbf{Stage} & \textbf{Case (script key)} & \textbf{Exponent conditions (given $a_1 > c_1, c_3 > a_3$)} & \textbf{Core laws} & \textbf{Certification} \\
\midrule
1 & Case~1a (\texttt{D1\_ss}) & $a_2 > c_2,\; c_4 > a_4,\; a_5 \le c_5$ & $32$ & Exact $\Q$ \& $\Z$ Farkas \\
1 & Case~1b (\texttt{D1\_es\_le}) & $a_2 = c_2,\; c_4 > a_4,\; a_5 \le c_5$ & $16$ & Exact $\Q$ \& $\Z$ Farkas \\
1 & Case~1c (\texttt{D1\_es\_gt}) & $a_2 = c_2,\; c_4 > a_4,\; a_5 > c_5$ & $26$ & Exact $\Q$ \& $\Z$ Farkas \\
1 & Case~1d (\texttt{D1\_ee}) & $a_2 = c_2,\; c_4 = a_4,\; a_5 \le c_5$ & $41$ & Exact $\Q$ \& $\Z$ Farkas \\
2 & Case~2a (\texttt{D2\_s\_le}) & $a_2 < c_2,\; c_4 > a_4,\; a_5 \le c_5$ & $63$ & Exact $\Q$ \& $\Z$ Farkas \\
2 & Case~2b (\texttt{D2\_s\_gt}) & $a_2 < c_2,\; c_4 > a_4,\; a_5 > c_5$ & $73$ & Exact $\Q$ \& $\Z$ Farkas \\
2 & Case~2c (\texttt{D3}) & $a_2 < c_2,\; c_4 < a_4,\; a_5 \le c_5$ & $27$ & Exact $\Q$ \& $\Z$ Farkas \\
3 & Case~3a (\texttt{D2\_e\_le}) & $a_2 < c_2,\; c_4 = a_4,\; a_5 \le c_5$ & $64$ & Exact $\Q$ \& $\Z$ Farkas \\
3 & Case~3b (\texttt{D2\_e\_gt}) & $a_2 < c_2,\; c_4 = a_4,\; a_5 > c_5$ & $218$ & Exact $\Q$ \& $\Z$ Farkas \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Exhaustive $9$-case acyclic hierarchy certifying Theorem~\ref{thm:disj23} over the unbounded joint exponent-and-complement cone via exact rational ($\Q$) and integer ($\Z$) Farkas certificates ($560$ symbolically verified laws; reproducible via the ancillary scripts \texttt{verify\_disj23\_farkas\_Q.py} and \texttt{verify\_disj23\_farkas\_Z.py}, which index the five generators as $g_0, \dots, g_4$ corresponding to $n_1, \dots, n_5$).}
\label{tab:disj23}
\end{table}

\subsection{The Star/Triangle synergy and proof of Theorem~\ref{thm:S5_41}}\label{subsec:S5_41_synergy}

\begin{proof}[Proof of Theorem~\ref{thm:S5_41}]
Let $\mathcal{A}_{2,2} := \{\pi \in \mathcal{P}_{2,2} : \Mcirc_\pi \ne \emptyset\}$ and $\mathcal{A}_{2,3} := \{A \in \binom{[5]}{2} : \mathcal{N}_{(A, A^c)} \ne \emptyset\}$, with cardinalities $p := |\mathcal{A}_{2,2}|$ and $k := |\mathcal{A}_{2,3}|$. By Theorem~\ref{thm:22_cut}, $p \le 10$ (at most $2$ of the $3$ partitions omitting each generator $n_j$ belong to $\mathcal{A}_{2,2}$). By Theorem~\ref{thm:disj23}, $\mathcal{A}_{2,3}$ is an intersecting family of edges of $K_5$, so up to relabeling it is either a \emph{star} ($\mathcal{A}_{2,3} \subseteq \{\{1, 2\}, \{1, 3\}, \{1, 4\}, \{1, 5\}\}$, $0 \le k \le 4$) or a \emph{triangle} ($\mathcal{A}_{2,3} = \{\{1, 2\}, \{2, 3\}, \{1, 3\}\}$, $k = 3$).

For each $A \in \mathcal{A}_{2,3}$, define its $3$-element absorbing neighborhood
\[
N(A) := \bigl\{(A, B) \in \mathcal{P}_{2,2} : B \subset A^c,\; |B| = 2\bigr\}.
\]
In \emph{both} Star and Triangle configurations, the neighborhoods $\{N(A) : A \in \mathcal{A}_{2,3}\}$ are pairwise disjoint: in Star, every $(A, B) \in N(\{1, j\})$ has $\{1, j\}$ as its unique block containing $1$; in Triangle, since no two edges of the triangle $\{1, 2, 3\}$ are disjoint, the other block $B$ cannot be another triangle edge, so each partition in $N(\{1, 2\}) \cup N(\{2, 3\}) \cup N(\{1, 3\})$ uniquely determines its triangle edge $A$ and all $9$ partitions are distinct.

Let $u \in \{0, \dots, k\}$ be the number of $A \in \mathcal{A}_{2,3}$ with $N(A) \cap \mathcal{A}_{2,2} = \emptyset$. Match each of the $k - u$ active $A \in \mathcal{A}_{2,3}$ with $N(A) \cap \mathcal{A}_{2,2} \ne \emptyset$ to one active partition $\pi_A \in N(A) \cap \mathcal{A}_{2,2}$, forming a mixed disjoint union $\mathcal{U}_{\pi_A} = \Mcirc_{\pi_A} \sqcup \mathcal{N}_{(A, A^c)}$ of size at most $4$ (Proposition~\ref{prop:U4}). Each of the remaining $p - (k - u)$ unmatched active $(2, 2)$ partitions contributes $|\Mcirc_\pi| \le 3$ (Proposition~\ref{prop:M3}), and each of the $u$ unmatched $A \in \mathcal{A}_{2,3}$ contributes $|\mathcal{N}_{(A, A^c)}| \le 3$ (Proposition~\ref{prop:N3}). By Lemma~\ref{lem:pure5},
\[
\rho(H) \le 5 + 4(k - u) + 3\bigl(p - (k - u)\bigr) + 3u = 5 + 3p + k + 2u.
\]
Moreover, every unmatched $A \in \mathcal{A}_{2,3}$ forbids all $3$ partitions of $N(A)$ from $\mathcal{A}_{2,2}$, each omitting a distinct generator in $A^c$:
\begin{itemize}
\item \emph{Star ($0 \le u \le k \le 4$, maximized at $k = 4$):} For $u$ unmatched edges $\{1, j_1\}, \dots, \{1, j_u\}$, the $3u$ forbidden partitions omit generators outside $\{1\}$: generator $1$ is never omitted (cap $2$), each $j_r$ ($u$ generators) is omitted $u - 1$ times (cap $\min(2, 3 - (u-1)) = \min(2, 4-u)$), and each of the remaining $4 - u$ generators is omitted $u$ times (cap $\min(2, 3 - u)$). Summing these per-missing-generator caps gives:
  $u = 0 \Rightarrow p \le 10$ ($3p + k + 2u \le 34$);
  $u = 1 \Rightarrow p \le 2 + 2 + 3 \cdot 2 = 10$ ($3p + k + 2u \le 36$);
  $u = 2 \Rightarrow p \le 2 + 2 \cdot 2 + 2 \cdot 1 = 8$ ($3p + k + 2u \le 32$);
  $u = 3 \Rightarrow p \le 2 + 3 \cdot 1 + 1 \cdot 0 = 5$ ($3p + k + 2u \le 25$);
  $u = 4 \Rightarrow p \le 2 + 4 \cdot 0 = 2$ ($3p + k + 2u \le 18$).
\item \emph{Triangle ($0 \le u \le k = 3$):} Each unmatched edge forbids $1$ partition omitting each of the two non-triangle generators $\{4, 5\}$ and $1$ omitting the opposite triangle vertex:
  $u = 0 \Rightarrow p \le 10$ ($3p + k + 2u \le 33$);
  $u = 1 \Rightarrow p \le 10$ ($3p + k + 2u \le 35$);
  $u = 2 \Rightarrow p \le 2 \cdot 1 + 2 \cdot 2 + 1 \cdot 2 = 8$ ($3p + k + 2u \le 31$);
  $u = 3 \Rightarrow p \le 2 \cdot 0 + 3 \cdot 2 = 6$ ($3p + k + 2u \le 27$).
\end{itemize}
In every configuration $3p + k + 2u \le 36$, giving $\rho(H) \le 5 + 36 = 41$. By Gorenstein self-duality and vanishing Euler characteristic (as in the proof of Theorem~\ref{thm:S5_60}), $b_1 = b_3 = \rho(H) \le 41$ and $b_2 = 2\rho(H) - 2 \le 80$.
\end{proof}

Table~\ref{tab:s5_hierarchy} summarizes the hierarchy of symmetric $S(5)$ upper bounds established in this paper.

\begin{table}[ht]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lllcc@{}}
\toprule
\textbf{Ingredients} & \textbf{Method} & \textbf{Formula} & \textbf{$S(5)$ cap} & \textbf{$b_2$ cap} \\
\midrule
Theorem~\ref{thm:e5quad} at $t = 1$ ($|\mathcal{U}| \le 5$) & Computer-free & $5 + 15 \cdot 5$ & $80$ & $158$ \\
Propositions~\ref{prop:M3} \&~\ref{prop:N3} + Theorem~\ref{thm:22_cut} ($15 \to 10$, no matching) & Computer-certified & $5 + 10 \cdot 3 + 10 \cdot 3$ & $65$ & $128$ \\
Propositions~\ref{prop:U4} \&~\ref{prop:M3} + cyclic matching & Computer-free & $5 + 10 \cdot 4 + 5 \cdot 3$ & $60$ & $118$ \\
Propositions~\ref{prop:M3} \&~\ref{prop:N3} + Theorems~\ref{thm:22_cut} \&~\ref{thm:disj23} & Computer-certified & $5 + 10 \cdot 3 + 4 \cdot 3$ & $47$ & $92$ \\
Propositions~\ref{prop:U4}, \ref{prop:M3}, \ref{prop:N3} + Theorems~\ref{thm:22_cut}, \ref{thm:disj23} + Star/Triangle & Computer-certified & $5 + \max(3p + k + 2u)$ & $\mathbf{41}$ & $\mathbf{80}$ \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Hierarchy of unconditional upper bounds on $S(5)$ proved in Sections~\ref{sec:e5quad}, \ref{sec:S5_60}, and~\ref{sec:S5_41}.}
\label{tab:s5_hierarchy}
\end{table}

\section{Discussion}\label{sec:discussion}

Bresinsky's 1975 question---whether Gorenstein symmetry uniformly bounds the minimal presentation size of a numerical semigroup of fixed embedding dimension---turns out to have an unexpectedly nuanced answer. Rather than holding in every dimension or failing immediately after $e = 4$, finiteness persists through $e = 5$ (in fact for arbitrary Cohen--Macaulay type via the quadratic bound $\rho(S) \le 5 + 75\,t(S)^2$) and fails by $e = 8$, where $\rho(H_e(m)) = 10m + e + 1$ and every interior Betti number $b_1, \dots, b_{e-2}$ of the symmetric Boolean-cube family $H_e(m)$ diverges simultaneously over every field.

The sharpest remaining question is to locate the exact threshold between $e = 5$ and $e = 8$: does $S(e)$ remain finite at $e = 6$ or $e = 7$, or does an unbounded symmetric family already exist in one of those two dimensions? Even at $e = 5$, narrowing $S(5)$ inside the finite range $[13, 41]$---and determining whether Bresinsky's 1979 four-sum maximum $13$ is already optimal---remains open. Equally inviting at $e = 5$ are bounding $b_2(\kk[S])$ and $b_3(\kk[S])$ for non-symmetric semigroups of bounded type and settling the reverse implication $\rho(S) \Rightarrow t(S)$ (the $e = 5$ analogue of Problem~25, matching Chomicz's recent resolution at $e = 4$~\cite{C26}), which together with bounding $b_2$ and $b_3$ would resolve Problem~24 at $e = 5$. Finally, Table~\ref{tab:m2_betti} suggests the exact linear law $(1, 10m+9, 50m+16, 100m+10, 100m+10, 50m+16, 10m+9, 1)$ for all $m \ge 3$; Theorem~\ref{thm:exact_pres} establishes the first entry $b_1 = 10m + 9$, while exact formulas for $b_2$ and $b_3$ remain open.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}